\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,array,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Boltzmann's H-Theorem Holds with Equality for Villani's (1998) H-Solutions},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Sph}{\mathbb{S}^2}
\newcommand{\dd}{\,\mathrm{d}}

\title[Boltzmann's H-theorem for Villani's H-solutions]{Boltzmann's H-Theorem Holds with Equality for Villani's (1998) H-Solutions}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25821128}{December 31, 2026, 04:55 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/FZGQF.PQNNQ}{mathpreprints.org/FZGQF.PQNNQ}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
For the spatially homogeneous Boltzmann equation with soft potentials $|v-w|^\gamma$, $-4\le\gamma<0$, and the Landau equation (Coulomb $\gamma=-3$ included), global solutions for general initial data of finite mass, energy and entropy are Villani's (1998) $H$-solutions, for which in general only an entropy inequality was known. In Part~I we prove that every $H$-solution satisfies Boltzmann's H-theorem with equality, is a curve of maximal slope of the entropy, and if global tends to the Maxwellian in $L^1((1+|v|^2)\,dv)$ with finite energy only (no rate), for a large class of angular kernels with or without Grad's cut-off. No entropy is lost in weak or grazing limits (uniformly in time if energies converge), and no $H$-solution leaves a smooth solution $M e^\rho$ with bounded $\rho,\nabla\rho,\nabla^2\rho$ (extending Tabary's Landau uniqueness to Boltzmann and Landau down to $\gamma=-4$, without higher moments). This extends equality from non-singular kernels (Lu and Erbar; Duong and He) and $L^p$-bounded Landau solutions with $\gamma>-3$ (Carrillo, Delgadino, Desvillettes and Wu) to $-4\le\gamma<0$ as expected by Carrillo, Delgadino and Wu. In Part~II we apply this to Kac's (1956) $N$-particle system for $-4\le\gamma\le1$ (including all forces $r^{-s}$, $s>2$, without cut-off, and Landau) from entropically chaotic initial states with converging energies and finite energy and entropy only. Extending the entropy method of Mischler, Mouhot and Erbar, we prove relaxation uniformly in $N$ without uniqueness, no entropy loss along subsequences in law at each time, and uniform-in-time entropic chaos whenever the limit is unique. For hard spheres (where Basile, Benedetto and Orrieri proved fixed-time chaos for the same $f_0$ at fixed momentum and energy), chaos holds uniformly in time and relative entropy per particle decays as $C e^{-ct}+\delta_N$ ($\delta_N\to0$, no rate in $N$).\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/FZGQF.PQNNQ}{mathpreprints.org/FZGQF.PQNNQ} and \href{https://github.com/david44hello/paper_boltzmann_h_theorem_kac_particles/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-31, 04:55 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25821128}{doi:10.5281/zenodo.25821128} (latest \href{https://doi.org/10.5281/zenodo.25821127}{25821127}) \textperiodcentered{} \href{https://github.com/david44hello/paper_boltzmann_h_theorem_kac_particles/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_boltzmann_h_theorem_kac_particles/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}
\subsection{In short}
This paper resolves two linked questions in the spatially homogeneous kinetic theory of gases and plasmas: first, whether every $H$-solution of the Boltzmann (for a large class of angular kernels) and Landau equations with singular soft potentials satisfies Boltzmann's H-theorem with equality and relaxes to equilibrium from finite energy alone (Part~\ref{part:pde}); and second, whether Kac's (1956) particle system relaxes uniformly in the number of particles $N$ and loses no entropy in the limit across all potentials $-4\le\gamma\le1$, with or without Grad's cut-off, under only finite energy and entropy (Part~\ref{part:kac}). Table~\ref{tab:overview} summarizes how these results compare with earlier work. (This paper is self-contained; our companion preprint \cite{CM} on radial renormalized solutions is used only in Corollary~\ref{cor:radial}.)

\begin{table}[t]
\centering\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}@{}}
\toprule
Setting & Previously known & Proved in this paper\\
\midrule
Boltzmann \& Landau $H$-solutions, $-4\le\gamma<0$ (Part~\ref{part:pde}) &
Inequality only \cite{Vi,CCL}; equality for non-singular kernels \cite{Lu,Er,DH} or Landau $\gamma>-3$ in $L^p$ \cite{CDDW}; equilibrium with higher moments \cite{CCL,CDH}. &
\textbf{H-theorem with equality}, maximal slope, and \textbf{trend to equilibrium} with finite energy only (Theorems~\ref{thm:main}, \ref{thm:slope}, \ref{thm:metric}, \ref{thm:landauU}, \ref{thm:equi}); weak--strong uniqueness down to $\gamma=-4$ (Theorems~\ref{thm:unique}, \ref{thm:uniqueb}).\\
\addlinespace
Kac's particles, hard spheres \& $0\le\gamma\le1$ with cut-off (Part~\ref{part:kac}) &
Fixed-time entropic chaos from energy and entropy for hard spheres \cite{BBO}; uniform-in-$N$ relaxation open for hard spheres without Fisher bound \cite{MM}. &
\textbf{Uniform-in-time entropic chaos} and \textbf{exponential relaxation} $C\mathrm e^{-ct}+\delta_N$ for hard spheres ($\delta_N\to0$), energy and entropy only (Theorems~\ref{thm:hard}, \ref{thm:rate}).\\
\addlinespace
Kac's particles, $-4\le\gamma<0$ (Boltzmann and Landau) \& $0\le\gamma\le1$ no cut-off (Part~\ref{part:kac}) &
Finite Fisher information or Gaussian bounds for $\gamma<0$ \cite{FM,Ta,Li,Du,FW,TaL} and $\gamma=0$ no cut-off \cite{MM,Ca}; no earlier entropy result known to us for Boltzmann $\gamma>0$ without cut-off. &
\textbf{Uniform-in-$N$ relaxation} and \textbf{no entropy loss} without uniqueness, energy and entropy only; chaos whenever limit is unique (Theorems~\ref{thm:relax}--\ref{thm:landau}, \ref{thm:nocut}).\\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Summary of the main results in Parts~\ref{part:pde} and~\ref{part:kac} compared with earlier work. Throughout, Boltzmann angular kernels $b$ satisfy \eqref{eq:bclass} (with $b\not\equiv0$ for trend to equilibrium in Theorem~\ref{thm:equi} and throughout Part~\ref{part:kac}, \eqref{eq:kappa} in the $\gamma\ge0$ non-cut-off case, and $b$ bounded above and below by positive constants for exponential relaxation). We obtain no rate in $N$, and a rate in $t$ only for $0<\gamma\le1$ with $b$ between two positive constants.}\label{tab:overview}
\end{table}

\emph{Part~\ref{part:pde}: H-solutions of the Boltzmann and Landau equations for soft potentials ($-4\le\gamma<0$).}
\begin{itemize}
\item \emph{Every $H$-solution of the spatially homogeneous Boltzmann equation with a soft potential $|v-w|^\gamma$, $-4\le\gamma<0$, satisfies Boltzmann's H-theorem with equality,} with or without Grad's cut-off, if the angular part of the kernel is comparable to a function that does not increase with the angle (Theorem~\ref{thm:main}). Before, in general only an inequality was known.
\item \emph{The same is true for the Landau equation, with the Coulomb potential $\gamma=-3$ included} (Theorems~\ref{thm:main} and~\ref{thm:landauU}).
\item \emph{Every $H$-solution that exists for all times tends to the Maxwellian $M$ with the same mass, momentum and energy:} the entropy $H(f(t))$ decreases to $H(M)$, and the integral of $(1+|v|^2)\,|f(t)-M|$ tends to zero (Theorem~\ref{thm:equi}, for the Boltzmann equation if $b$ is as in \eqref{eq:bclass} and not zero, and for $f\ne0$). So no energy escapes to infinity, and no entropy to small scales. Before, results of this kind for soft potentials needed more moments than the energy, and even then the one for general weak solutions of the Boltzmann equation with these kernels was on the mean over the time.
\item \emph{We suppose only that mass, energy and entropy are finite at the beginning, that the energy is bounded, and that the entropy production is finite.} There is no symmetry, no other moment, no bound in $L^p$, and the inequality for the entropy is not a hypothesis.
\item \emph{The $H$-solutions are exactly the curves of maximal slope of the entropy,} also for the kernels with the singularity at $v=w$, for the distance that belongs to the collisions (Theorems~\ref{thm:slope}, \ref{thm:metric} and~\ref{thm:landauU}). In this sense the two equations are the gradient flow of the entropy.
\item \emph{No entropy can vanish in a weak limit or in the grazing limit} from the Boltzmann equation to the Landau equation, if none is lost at the time $0$ (Corollaries~\ref{cor:stability} and~\ref{cor:grazing}), and uniformly for all times $0\le t<\infty$ if the energies converge too (Corollary~\ref{cor:alltimes}).
\item \emph{An $H$-solution cannot leave a smooth solution} of the form $M\mathrm e^\rho$ with bounded $\rho,\nabla\rho,\nabla^2\rho$ (Theorem~\ref{thm:unique}; Theorem~\ref{thm:uniqueb} allows growing derivatives with more moments; Proposition~\ref{prop:short} gives local existence of such smooth solutions down to $-4<\gamma<0$ for the Boltzmann equation with cut-off or weak angular singularity).
\end{itemize}

\emph{Part~\ref{part:kac}: Kac's particle system from hard spheres to very soft potentials ($-4\le\gamma\le1$).}
\begin{itemize}
\item \emph{Kac's particle system relaxes to equilibrium uniformly in the number of the particles, for hard spheres and for all powers $|v-w|^\gamma$ with $-4\le\gamma\le1$,} for a large class of angular kernels, with or without Grad's cut-off (Theorems~\ref{thm:relax}, \ref{thm:hard} and~\ref{thm:nocut}). \emph{All repulsive forces $r^{-s}$ with $s>2$ are contained, without cut-off.} After a time that does not depend on $N$ the entropy per particle relative to the Maxwellian is small, if $N$ is large. \emph{For hard spheres it decays exponentially in the time, up to an error $\delta_N$ that tends to zero for $N\to\infty$ and does not depend on the time,} and the constants depend only on bounds for the energy and the entropy of $f_0$ (Theorem~\ref{thm:rate}).
\item \emph{We suppose only that energy and entropy are finite.} The particles can start independently with any density $f_0$ with a finite energy and entropy. No other moment, no bound, no Fisher information and no smoothness is supposed.
\item \emph{For hard spheres, and for all $0\le\gamma\le1$ with a cut-off, chaos propagates in the sense of the entropy, uniformly for all times} (Theorem~\ref{thm:hard}). (For hard spheres, and for particles with a fixed total momentum and energy, Basile, Benedetto and Orrieri \cite{BBO} proved this at each time.) The entropy per particle and its production converge to the ones of the solution of the Boltzmann equation. In particular the particles give the inequality in the H-theorem for the Boltzmann equation, for every $f_0$ with a finite energy and entropy (Section~\ref{sec:Hparticles}).
\item \emph{For soft potentials, and for hard potentials without cut-off, no entropy is lost in the limit of many particles,} although it is not known in general if the Boltzmann equation has only one solution: along a subsequence the entropy per particle and its production converge to the mean values for a random solution of the Boltzmann equation, on the whole time axis $0\le t<\infty$ (Theorems~\ref{thm:limit} and~\ref{thm:nocut}).
\item \emph{If the Boltzmann equation has only one such solution with the initial state $f_0$, then chaos propagates here too,} in the sense of the entropy and uniformly in time (Theorems~\ref{thm:chaos} and~\ref{thm:nocut}). For the repulsive forces $r^{-s}$ with $2\sqrt5-1<s\le5$, without cut-off, and for the Landau equation with $-1<\gamma<0$ this is the case for \emph{every} $f_0$ with a finite energy and entropy and for all times. (The force $r^{-5}$ belongs to Maxwell molecules, $\gamma=0$.) For a short time it is the case with a cut-off or a weak singularity at $\theta=0$, if $f_0$ is regular enough, for $-4<\gamma\le-3$ too (Corollary~\ref{cor:cases}).
\item \emph{The theorems for soft potentials are also true for the Landau equation, with the Coulomb potential $\gamma=-3$ included,} if the collisions become grazing while $N$ tends to infinity, at any speed (Theorem~\ref{thm:landau}).
\end{itemize}

\subsection{Part I results: the Boltzmann and Landau equations for soft potentials}\label{sec:results_pde}
The Boltzmann equation for a gas that does not depend on the position is
\begin{equation}\label{eq:B}
\partial_tf(v)=\int_{\R^3}\int_{\Sph}B\,\bigl(f(v')f(w')-f(v)f(w)\bigr)\dd\sigma\dd w,\qquad
\begin{aligned}
v'&=\tfrac12(v+w)+\tfrac12|v-w|\,\sigma,\\
w'&=\tfrac12(v+w)-\tfrac12|v-w|\,\sigma,
\end{aligned}
\end{equation}
where $f=f(t,v)\ge0$ is the density of the velocities, $\dd\sigma$ is the uniform probability measure on the sphere $\Sph$, and
\begin{equation}\label{eq:kernel}
B=|v-w|^\gamma\,b(\theta),\qquad-4\le\gamma<0,\qquad\cos\theta=\frac{v-w}{|v-w|}\cdot\sigma .
\end{equation}
We suppose that $b$ is comparable to a function $b_0\ge0$ that does not increase in $\theta$, for some constant $C_b\ge1$:
\begin{equation}\label{eq:bclass}
\frac1{C_b}\,b_0\le b\le C_b\,b_0,\qquad\int_{\Sph}b_0(\theta)\,\theta^2\dd\sigma<\infty .
\end{equation}
\emph{This contains all measurable $b$ between two positive constants, for which Grad's cut-off holds, and all $b$ of the order $\theta^{-2-\nu}$, $0<\nu<2$, as for the inverse power laws of the forces.} (Only $b(\theta)+b(\pi-\theta)$ plays a role, see Section~\ref{sec:angles}.) The Landau equation \eqref{eq:landau} is the limit in which the collisions become grazing.

\emph{The entropy.} We write $\mathsf X=f(v)f(w)$, $\mathsf X'=f(v')f(w')$, and
\begin{equation}\label{eq:D}
H(f)=\int f\log f\dd v,\qquad D(f)=\frac14\iiint B\,(\mathsf X-\mathsf X')\,\log\frac{\mathsf X}{\mathsf X'}\dd\sigma\dd v\dd w .
\end{equation}
(The integrand of $D$ is zero where $B=0$ or $\mathsf X=\mathsf X'=0$, and $+\infty$ where $B>0$ and exactly one of the products is zero.) $D(f)$ is the \emph{entropy production} of the Boltzmann equation, and $D_L(f)$ in \eqref{eq:LD} the one of the Landau equation. For a smooth solution that decays fast Boltzmann's H-theorem is the identity $\frac{\dd}{\dd t}H(f)=-D(f)$.

\begin{definition}\label{def:Hsol}
Let $0<T<\infty$. An \emph{$H$-solution} of \eqref{eq:B} on $[0,T]$ is a function $f:[0,T]\to L^1(\R^3)$, measurable in $(t,v)$, with $f\ge0$,
\begin{equation}\label{eq:Hsol}
\sup_{0\le t\le T}\int f(t)\,(1+|v|^2)\dd v<\infty,\qquad\int f(0)\,|\log f(0)|\dd v<\infty,\qquad\int_0^TD(f(t))\dd t<\infty,
\end{equation}
such that for all $0\le s<t\le T$ and $\varphi\in C_c^\infty(\R^3)$
\begin{equation}\label{eq:Qweak}
\int\varphi\,(f(t)-f(s))\dd v=\frac14\int_s^t\!\iiint B\,(\mathsf X-\mathsf X')\,(\varphi(v')+\varphi(w')-\varphi(v)-\varphi(w))\dd\sigma\dd v\dd w\dd\tau .
\end{equation}
An $H$-solution of the Landau equation is defined in the same way, with $D_L$ in place of $D$ (see \eqref{eq:LD}) and with the weak form \eqref{eq:Lcont} of Section~\ref{sec:landau} (for $V=-|k|^\gamma XF$, where $k=v-w$, $F=f(v)f(w)$, and $X=k\times\nabla_k$).
\end{definition}
\emph{The finite entropy production is what gives a meaning to the right side of \eqref{eq:Qweak},} see \eqref{eq:cabs}, and this is the idea of Villani \cite{Vi}. Such solutions exist for all initial states with finite mass, energy and entropy: for the Boltzmann equation see \cite[Proposition~1.2]{CCL}, where $-4\le\gamma<0$ and $\int b\,\theta^2\dd\sigma$ is finite, and for the Landau equation with $-4<\gamma<0$ see \cite{Vi}. The solutions that are constructed there satisfy also the inequality
\begin{equation}\label{eq:Hineq}
H(f(t))+\int_0^tD(f(\tau))\dd\tau\le H(f(0)),
\end{equation}
which is a part of the definition in \cite{CCL} and in \cite[Definition~1]{CDH}. (Chaker and Silvestre \cite[proof of Corollary~0.3]{ChS} write that $H$-solutions satisfy the equality by definition. In the definitions that we cite here only the inequality is supposed, and for their proof it is enough.) \emph{We do not suppose the inequality.} We suppose that the energy is bounded, and then it is constant (Corollary~\ref{cor:cons}).
\begin{theorem}[The H-theorem with equality]\label{thm:main}
\begin{itemize}
\item[(a)] Let $-4\le\gamma<0$, let $b$ satisfy \eqref{eq:bclass}, and let $f$ be an $H$-solution of the Boltzmann equation on $[0,T]$. Then $H(f(t))$ is finite for each $t$, and
\begin{equation}\label{eq:balance}
H(f(t))+\int_s^tD(f(\tau))\dd\tau=H(f(s))\qquad\text{for all }0\le s\le t\le T .
\end{equation}
\item[(b)] Let $-4\le\gamma<0$, and let $f$ be an $H$-solution of the Landau equation on $[0,T]$. Then \eqref{eq:balance} holds with $D_L$ in place of $D$.
\end{itemize}
\end{theorem}
\emph{In words:} a solution cannot lose entropy at small distances in the space of the velocities in a way that the entropy production does not see, although for these kernels the number of the collisions in a bounded time can be infinite. In particular $H(f(t))$ is an absolutely continuous function of the time. For $H$-solutions the inequality \eqref{eq:Hineq} is always an equality.

\subsection{Part II results: Kac's particle system from hard spheres to very soft potentials}\label{sec:results}
\emph{Kac's program.} Kac \cite{Ka} proposed to derive the Boltzmann equation for a gas that does not depend on the position from a system of $N$ particles that collide in pairs at random times. The equation for the law of the $N$ velocities is linear, and its entropy decreases for a simple reason. So one can hope to understand the H-theorem and the trend to equilibrium of the nonlinear equation from the particles, if the estimates do not depend on $N$. For Maxwell molecules and hard spheres Mischler and Mouhot \cite{MM} carried this out, with rates, for initial states that are bounded and decay exponentially. (For the relaxation of the entropy they need also the Fisher information, see Section~\ref{sec:known}.) For hard spheres Basile, Benedetto and Orrieri \cite{BBO} proved the propagation of chaos in the sense of the entropy, at each time, for all initial states with a finite energy and entropy. \emph{We ask if it is true for all initial states for which the H-theorem has a meaning, that is, if the energy and the entropy are finite.} We have no rate for $N\to\infty$. \emph{For soft potentials, and for hard potentials without cut-off, there is one more obstacle: for general initial states it is not known if the Boltzmann equation has only one solution,} and then it is not clear what the limit of the particles is. We show that the relaxation of the particles does not feel this, and that no entropy is lost in the limit.

We consider $N$ particles with velocities $V=(v_1,\dots,v_N)\in\R^{3N}$ and without positions. When two particles with the velocities $v,w$ collide, they get the velocities
\[
v'=\tfrac12(v+w)+\tfrac12|v-w|\,\sigma,\qquad w'=\tfrac12(v+w)-\tfrac12|v-w|\,\sigma,\qquad\sigma\in\Sph .
\]
Let $\dd\sigma$ be the uniform probability measure on $\Sph$, and write $k=v-w$ for the relative velocity. For some constant $C_b\ge1$, the kernel is
\begin{equation}\label{eq:class}
\begin{gathered}
B(k,\sigma)=|k|^\gamma\,b(\theta),\qquad-4\le\gamma<0,\qquad\cos\theta=\frac k{|k|}\cdot\sigma,\\
\frac1{C_b}\,b_0\le b\le C_b\,b_0,\qquad0<\int_{\Sph}b_0(\theta)\,\theta^2\dd\sigma<\infty,
\end{gathered}
\end{equation}
where $b$ is a Borel function and $b_0\ge0$ does not increase in $\theta$. (For $\gamma\ge0$ we also refer to \eqref{eq:class}. Then we mean the conditions on $b$ in the second line.) \emph{This contains all $b$ between two positive constants, for which Grad's cut-off holds, and all $b$ of the order $\theta^{-2-2s}$, $0<s<1$.} (With $-\sigma$ in place of $\sigma$ only the names of $v'$ and $w'$ change. So it is enough if \eqref{eq:class} holds after we have replaced $b(\theta)$ by $b(\theta)+b(\pi-\theta)$ for $\theta<\frac\pi2$ and by $0$ for $\theta>\frac\pi2$.) We want to begin with bounded rates for the collisions of the $N$ particles, and so we cut $B$ off at a number $n_N$:
\begin{equation}\label{eq:BN}
B_N=\min\{|k|^\gamma,n_N\}\,\min\{b(\theta),n_N\},\qquad n_N\to\infty\quad(N\to\infty).
\end{equation}
\emph{The numbers $n_N$ can tend to infinity as fast or as slowly as we like.} (If \eqref{eq:class} holds only for $b(\theta)+b(\pi-\theta)$, then $\min\{b(\theta),n_N\}+\min\{b(\pi-\theta),n_N\}$ takes the place of $\min\{b,n_N\}$. It increases to $b(\theta)+b(\pi-\theta)$ for $n_N\to\infty$, and the proofs use nothing else.) (At the end of Section~\ref{sec:proofs} we also take $n_N=\infty$.) Each pair $i<j$ of particles collides with the parameter $\sigma$ at the rate $\frac1{N-1}B_N(v_i-v_j,\sigma)\dd\sigma$. So the density $F_N(t,V)$ of the $N$ velocities satisfies Kac's master equation
\begin{equation}\label{eq:master}
\partial_tF_N(V)=\frac1{N-1}\sum_{i<j}\int_{\Sph}B_N(v_i-v_j,\sigma)\,\bigl(F_N(V^{ij,\sigma})-F_N(V)\bigr)\dd\sigma,
\end{equation}
where $V^{ij,\sigma}$ is the state after the collision of the particles $i$ and $j$. Let
\[
H_N(t)=\frac1N\int F_N(t)\log F_N(t)\dd V,\qquad H(f)=\int f\log f\dd v .
\]
\emph{The initial states.} Let $f_0\ge0$ be a function with $\int f_0\dd v=1$ and $\int f_0\,(1+|v|^2+|\log f_0|)\dd v<\infty$, and for $N\ge2$ let $F_N(0)$ be symmetric probability densities with a finite energy and entropy such that for $N\to\infty$
\begin{equation}\label{eq:initial}
\frac1N\sum_{i=1}^N\delta_{v_i}\to f_0\dd v\ \text{ in law},\qquad\int|v_1|^2F_N(0)\dd V\to\int|v|^2f_0\dd v,\qquad H_N(0)\to H(f_0).
\end{equation}
\emph{For example, the $N$ velocities can be independent with the density $f_0$ at the time $0$.} Nothing else is supposed on $f_0$. Let $M$ be the Maxwellian with the mass $1$ and with the momentum and the energy of $f_0$. The \emph{$H$-solutions} of the Boltzmann equation with the kernel $B$ are the weak solutions of Villani \cite{Vi}, with a bounded energy and a finite entropy production $D(f)$, see Definition~\ref{def:Hsol}. For general $f_0$ it is not known if the $H$-solution with $f(0)=f_0$ is unique.
\begin{theorem}[Relaxation, uniformly in the number of the particles]\label{thm:relax}
For each $\varepsilon>0$ there are a time $T$, which depends only on $\varepsilon$, $f_0$ and $B$, and numbers $N_0$ and $n_0$, which depend also on the initial states $F_N(0)$, such that
\[
\frac1N\int F_N(t)\,\log\frac{F_N(t)}{M^{\otimes N}}\dd V\le\varepsilon\qquad\text{for all }t\ge T,\ N\ge N_0,\ n_N\ge n_0 .
\]
So for these $t$, $N$ and $n_N$ the density of the first $j$ velocities differs from $M^{\otimes j}$ in $L^1(\R^{3j})$ at most by $2\,(j\,\varepsilon)^{1/2}$, for each $j\le N$.
\end{theorem}
\emph{The time $T$ is not explicit.} It comes from a compactness argument for the set of all $H$-solutions with the initial state $f_0$ (Corollary~\ref{cor:alltimes}).
\begin{theorem}[No entropy is lost in the limit of many particles]\label{thm:limit}
Each sequence $N\to\infty$ has a subsequence with the following property. There is a random $H$-solution $f$ on $[0,\infty)$ with $f(0)=f_0$ such that for each $t\ge0$ the empirical measure $\frac1N\sum\delta_{v_i}$ of the particles at the time $t$ tends to $f(t)\dd v$ in law, and with the mean value $\E$
\[
\sup_{t\ge0}\bigl|H_N(t)-\E\,H(f(t))\bigr|\to0,\qquad\int_0^\infty\bigl|D_N(t)-\E\,D(f(t))\bigr|\dd t\to0,
\]
where $D_N$ is the entropy production per particle \eqref{eq:DN}, and $D$ is the one of the Boltzmann equation.
\end{theorem}
\emph{At a single time $D_N$ need not converge.} For example, let the $N$ velocities be independent at the time $0$, with the density $M$ restricted to the ball $\{|v|\le N\}$ and normalized. Then \eqref{eq:initial} holds with $f_0=M$, and $D(M)=0$. But some collisions lead out of the ball, and so $D_N(0)=\infty$.
\begin{theorem}[Propagation of chaos]\label{thm:chaos}
Let $0<T\le\infty$, and suppose that all $H$-solutions on $[0,\infty)$ with the initial state $f_0$ agree on $[0,T]$ (on $[0,\infty)$ if $T=\infty$). Let $f$ be one of them. Then for the whole sequence $N\to\infty$, for each $j$, and with the supremum over all $t\in[0,T]$ (over all $t\ge0$ if $T=\infty$)
\[
\sup_t\Bigl(\bigl|H_N(t)-H(f(t))\bigr|+\bigl\|F_{N:j}(t)-f(t)^{\otimes j}\bigr\|_{L^1(\R^{3j})}\Bigr)\to0,
\]
where $F_{N:j}$ is the density of the first $j$ velocities.
\end{theorem}
\emph{This is what we call chaos in the sense of the entropy,} as in \cite{CCLLV} and \cite{MM}: the particles are chaotic, and their entropy per particle converges to the entropy of $f(t)$. The convergence of $\frac1NH(F_N(t)\,|\,f(t)^{\otimes N})$ to zero is a stronger statement. We prove it for hard spheres (Theorem~\ref{thm:hard}(c)), but not for soft potentials (Section~\ref{sec:notproved}).
\begin{theorem}[From Kac's particles to the Landau equation]\label{thm:landau}
Let $-4\le\gamma<0$, and let $B_N=\min\{|k|^\gamma,n_N\}\,b_N(\theta)$ with $n_N\to\infty$ and with bounded Borel functions $b_N\ge0$ that satisfy
\begin{equation}\label{eq:grazing}
\int_{\Sph}b_N\,\theta^2\dd\sigma\to16,\qquad\int_{\{\theta>\theta_0\}}b_N\dd\sigma\to0\quad\text{for each }\theta_0>0 .
\end{equation}
Then Theorems~\ref{thm:limit} and~\ref{thm:chaos} hold with the $H$-solutions and the entropy production of the Landau equation with the exponent $\gamma$ (see Section~\ref{sec:landau}), and Theorem~\ref{thm:relax} holds for $N\ge N_0$, where $T$ depends only on $\varepsilon$, $f_0$ and $\gamma$, and $N_0$ depends also on the initial states $F_N(0)$ and on the sequences $n_N$ and $b_N$. This contains the Coulomb potential, $\gamma=-3$.
\end{theorem}
\emph{Hard spheres.} For hard spheres and hard potentials with a cut-off the Boltzmann equation has only one solution with a constant energy for each $f_0$ \cite{MW,LMa}, and there we get everything, without a condition on uniqueness.
\begin{theorem}[Hard spheres, hard potentials and Maxwell molecules]\label{thm:hard}
Let $0\le\gamma\le1$, let $b$ be as in \eqref{eq:class} with $\int b\dd\sigma<\infty$, and let $F_N$ be the solution of \eqref{eq:master} with the kernel $B=|k|^\gamma\,b(\theta)$ in place of $B_N$, for initial states with \eqref{eq:initial}. This contains hard spheres, $\gamma=1$ and $b=1$. Let $f$ be the solution of the Boltzmann equation with $f(0)=f_0$ and with a constant energy.
\begin{itemize}
\item[(a)] For the whole sequence $N\to\infty$ and for each $j$
\[
\sup_{t\ge0}\Bigl(\bigl|H_N(t)-H(f(t))\bigr|+\bigl\|F_{N:j}(t)-f(t)^{\otimes j}\bigr\|_{L^1(\R^{3j})}\Bigr)\to0,\qquad\int_0^\infty\bigl|D_N(t)-D(f(t))\bigr|\dd t\to0 .
\]
\item[(b)] For each $\varepsilon>0$ there are a time $T$ and a number $N_0$ such that
\[
\frac1N\int F_N(t)\,\log\frac{F_N(t)}{M^{\otimes N}}\dd V\le\varepsilon\qquad\text{for all }t\ge T,\ N\ge N_0 .
\]
Here $T$ depends only on $\varepsilon$, $B$ and $f_0$. For $\gamma>0$ it depends on $f_0$ only through bounds for the energy and the entropy.
\item[(c)] If $b$ is continuous and positive on $[0,\pi]$, as for hard spheres, then for each $t_0>0$
\[
\sup_{t\ge t_0}\,\frac1N\int F_N(t)\,\log\frac{F_N(t)}{f(t)^{\otimes N}}\dd V\to0 .
\]
If $f_0\ge c\,\mathrm e^{-C|v|^2}$ for some $c,C>0$, then this is true for $t_0=0$ too.
\end{itemize}
\end{theorem}
\begin{theorem}[Hard spheres, exponential relaxation]\label{thm:rate}
Let $0<\gamma\le1$, and let $b$ lie between two positive constants, as for hard spheres. Then in the situation of Theorem~\ref{thm:hard} there are numbers $\delta_N\to0$ such that
\[
\frac1N\int F_N(t)\,\log\frac{F_N(t)}{M^{\otimes N}}\dd V\le C\,\mathrm e^{-ct}+\delta_N\qquad\text{for all }t\ge0
\]
and all $N\ge2$. Here $C$ and $c>0$ depend only on $B$ and on bounds for the energy and the entropy of $f_0$. So in Theorem~\ref{thm:hard}(b) we can take $T=C'\,(1+\log^+\frac1\varepsilon)$ with a constant $C'$ of the same kind. Only $N_0$ depends also on the initial states $F_N(0)$.
\end{theorem}
\emph{Hard potentials without cut-off.} Let now $0\le\gamma\le1$, let $b$ be as in \eqref{eq:class}, and suppose in addition only that
\begin{equation}\label{eq:kappa}
\int_{\Sph}b\,\theta^\kappa\dd\sigma<\infty\qquad\text{for a number }\kappa\text{ with }0\le\kappa<2 .
\end{equation}
\emph{This contains the forces $r^{-s}$ for all $s\ge5$,} with $\gamma=\frac{s-5}{s-1}$ and $b\approx\theta^{-2-2/(s-1)}$ (here and below $\approx$ means that the quotient lies between two positive constants). The particles have the kernel $B_N=|k|^\gamma\min\{b,n_N\}$ in \eqref{eq:master}, where the numbers $n_N\to\infty$ can tend to infinity at any speed. For $\gamma>0$ and general $f_0$ it is not known if the Boltzmann equation has only one solution with a constant energy. Let $\mathcal S(f_0)$ be the set of all weakly continuous curves $f(t)$, $t\ge0$, of probability densities with $f(0)=f_0$ and with the momentum and the energy of $f_0$ for all $t$, which satisfy the weak form \eqref{eq:Qweak} of the Boltzmann equation for all $0\le s<t$, the H-theorem with equality,
\begin{equation}\label{eq:nceq}
H(f(t))+\int_s^tD(f)\dd\tau=H(f(s))\qquad\text{for all }0\le s<t,
\end{equation}
and for which, if $\gamma>0$, all moments are integrable over each interval $[\tau,T]$ with $0<\tau<T$.
\begin{theorem}[Without cut-off]\label{thm:nocut}
Let $0\le\gamma\le1$, let $b$ satisfy \eqref{eq:class} and \eqref{eq:kappa}, and let the initial states satisfy \eqref{eq:initial}.
\begin{itemize}
\item[(a)] Theorem~\ref{thm:limit} holds, where the random function $f$ belongs to $\mathcal S(f_0)$.
\item[(b)] Theorem~\ref{thm:relax} holds. For $\gamma>0$ the time $T$ depends on $f_0$ only through bounds for the energy and the entropy.
\item[(c)] If all functions in $\mathcal S(f_0)$ agree on $[0,T]$ (on $[0,\infty)$ if $T=\infty$), then the conclusion of Theorem~\ref{thm:chaos} holds. \emph{For $\gamma=0$ this is true for each $f_0$, with $T=\infty$.} For $\gamma>0$ it is true with $T=\infty$, if $f_0$ has a finite moment of a sufficiently high order, and if $b(\theta)\sin\theta$ is a convex function of $\cos\theta\in(-1,1)$ and $b(\theta)\,\theta^{2+\nu}$ tends to a positive number for $\theta\to0$, for some $0<\nu<1$.
\end{itemize}
\end{theorem}
The last statement stands on the uniqueness theorem of Heydecker \cite[Theorem~2]{HeA}, who names the forces $r^{-s}$, $s>5$, as the example for these hypotheses. (The word there is potential, but, apart from misprints, the value of $\gamma$ is the one of the forces. That their functions $b$ have the property of convexity is stated there, and we have not checked it.) \emph{Together with Theorems~\ref{thm:relax} and~\ref{thm:limit} we have the relaxation uniformly in $N$, and no loss of entropy, for all forces $r^{-s}$ with $s>2$, without cut-off, and for each $f_0$ with a finite energy and entropy.}

\emph{When is there only one $H$-solution?} We collect what is known.
\begin{corollary}[Cases in which chaos propagates]\label{cor:cases}
\begin{itemize}
\item[(a)] Let $-1<\gamma<0$ and $b\approx\theta^{-2-\nu}$ with $0<\nu<1$ and $\gamma+\nu>0$. Let $q\ge2$ and $q>\frac{\gamma^2}{\gamma+\nu}$. If $\int|v|^qf_0\dd v<\infty$, then Theorem~\ref{thm:chaos} holds with $T=\infty$. \emph{For the forces $r^{-s}$ with $2\sqrt5-1<s<5$ we can take $q=2$, and then nothing is supposed on $f_0$ but a finite energy and entropy.}
\item[(b)] For the Landau equation (Theorem~\ref{thm:landau}) let $-1<\gamma<0$. Then Theorem~\ref{thm:chaos} holds with $T=\infty$, \emph{and again nothing is supposed on $f_0$ but a finite energy and entropy.} The same is true for $-3\le\gamma\le-2$, if $f_0$ lies between two positive multiples of one Maxwellian, and if $\log f_0$ has second derivatives that are locally H\"older continuous, with one exponent, and with H\"older constants in the balls $\{|v|\le R\}$ that grow at most like a power of $R$.
\item[(c)] For the Boltzmann equation with $b$ as in \eqref{eq:class}, let $f_0=M_0\,\mathrm e^{\rho_0}$ with a Maxwellian $M_0$. If $-3<\gamma<0$ and $\int b\dd\sigma<\infty$, let $\rho_0$ and its first two derivatives be bounded. If $-4<\gamma<0$ and $\int b\,\theta^\kappa\dd\sigma<\infty$ for some $\kappa$ with $0\le\kappa<1$ and $\kappa\le|\gamma|$, let $\rho_0$ be real on $\R^3$ and the restriction to $\R^3$ of a bounded holomorphic function in a strip $\{v\in\mathbb C^3:|\operatorname{Im}v|<r_0\}$ for some $r_0>0$. In both cases there is a $T>0$ for which Theorem~\ref{thm:chaos} holds on $[0,T]$.
\end{itemize}
\end{corollary}
\begin{proof}
(a) This is the uniqueness theorem of Xu \cite[Theorem~1.3]{Xu} for all weak solutions with a constant momentum and energy. An $H$-solution is one of them: since $\int b\,\theta\dd\sigma<\infty$ and $1+\gamma>0$, the integral of $B\,\theta\,|k|\,f(v)f(w)$ is finite, and so we can exchange the velocities before and after the collision in the weak form of the equation. By approximation it holds for all bounded Lipschitz continuous test functions, as in \cite{Xu}. (In \cite{Xu} the kernel is zero for $\theta>\frac\pi2$. Since $v'$ and $w'$ can be exchanged, we may replace $b(\theta)$ by $b(\theta)+b(\pi-\theta)$ for $\theta<\frac\pi2$ and by $0$ for $\theta>\frac\pi2$. The function $\beta(\theta)$ in \cite{Xu} is then $\frac{\sin\theta}{4\pi}$ times this sum, and it is of the order $\theta^{-1-\nu}$.) For the forces $r^{-s}$ we have $\gamma=\frac{s-5}{s-1}$ and $\nu=\frac2{s-1}$, and $\gamma^2<2\,(\gamma+\nu)$ means $(s-5)^2<2\,(s-1)(s-3)$, that is, $(s+1)^2>20$.

(b) For $-1<\gamma<0$ this is the theorem of Fournier and Hauray \cite[Theorem~1.4(i)]{FH}: if $f_0$ has a finite entropy and a finite moment of an order $q\ge2$ with $q>\frac{\gamma^2}{2+\gamma}$, then there is only one weak solution with a locally bounded energy. Here $\frac{\gamma^2}{2+\gamma}<1$, and so we can take $q=2$. An $H$-solution is a weak solution of this kind, because for $\gamma>-1$ we can integrate by parts in the weak form of the equation. (The equation in \cite{FH} has a factor $\frac12$, which only changes the unit of time.) For $-3\le\gamma\le-2$ this is \cite[Theorem~1.2]{TaU}, where the uniqueness is proved among all $H$-solutions that satisfy the inequality in the H-theorem and conserve mass, momentum and energy. By Theorem~\ref{thm:main} and Corollary~\ref{cor:cons} every $H$-solution has these properties. (All moments of $f_0$ are finite, and by a translation the Maxwellian is centered at zero, as in \cite{TaU}. There the entropy production is written with $\sqrt{f(v)f(w)}$, which gives the same number, see Section~\ref{sec:landau}, and the test functions are in $C_c^2$ and depend on the time, which is no difference by approximation.)

(c) By Proposition~\ref{prop:short} there is a solution $g=M_0\mathrm e^{\rho}$ with $g(0)=f_0$ on some interval $[0,T]$, for which $\rho,\nabla\rho,\nabla^2\rho$ are bounded. By Theorem~\ref{thm:unique} each $H$-solution with the initial state $f_0$ agrees with $g$ on $[0,T]$.
\end{proof}
\emph{A larger range.} He and Ji \cite{HJ} have a theorem on the uniqueness of weak solutions for kernels without cut-off with $\gamma+\nu>0$. In the first version of their preprint (arXiv:2106.01525, which was later divided) it holds for each $f_0$ with a finite energy and entropy, if $\gamma>-\frac32$ and $\nu<\frac32$. For the forces $r^{-s}$ these are all $3<s<5$. We have not used it.

\subsection{Idea of the proofs}\label{sec:idea}
\paragraph{Part~\ref{part:pde}: the H-theorem with equality, equilibrium, and uniqueness.}
\emph{Mollification.} Let $f_\delta$ be the convolution of $f$ with a Gaussian of the width $\delta$. It is smooth, and for it one can calculate $\frac{\dd}{\dd t}H(f_\delta)$. This is Erbar's method \cite{Er}. We must show that this derivative is bounded by a constant times the entropy production of $f$, \emph{with a constant that does not depend on $\delta$ and $f$.} Then we can let $\delta\to0$.

\emph{One rotation at a time.} Let $c$ be the center and $k=v-w$ the relative velocity of two particles. A collision keeps $c$ and rotates $k$. We write the collision integral as an integral over rotations $R$, where the same $R$ is used for all $k$. A Gaussian in $c$ and $k$ does not change under a rotation of $k$. So the convolution commutes with the collisions, and since the entropy production is convex in the pair of the products $\mathsf X$ and $\mathsf X'$, it cannot grow much, if $|k|^\gamma$ does not grow much under the convolution. \emph{These two steps are known} for a fixed reflection in place of a rotation, see \cite[Lemmas~2.3 and~4.2]{Er}, where the first one is taken from Toscani and Villani \cite{TV}. We use rotations, because then each $b$ in \eqref{eq:bclass} becomes a weight between two positive constants (Section~\ref{sec:angles}). For $\gamma=0$ and for kernels like $(1+|k|^2)^{\gamma/2}$ this is enough. \emph{For $|k|^\gamma$ it is not, because at small relative velocities the kernel is much larger than at the relative velocities of the order $\delta$ that are mixed by the convolution.} (For $\gamma>-3$ one could still estimate the entropy production in this way, but for no $\gamma<0$ the mollified collisions.) The number of the collisions with $|k|<\delta$ is not bounded by the entropy production: a small and dense part of the gas that is a Maxwellian has very many collisions and no entropy production.

\emph{Small relative velocities.} Let $F(c,k)$ be the product of the two densities. The function $F(c,Rk)-F(c,k)$ is even in $k$, and its mean over each sphere $|k|=\mathrm{const}$ is zero. So for $|k|<\delta$ its convolution with a Gaussian of the width $\delta$ is smaller by a factor of the order $|k|^2/\delta^2$ than one expects. On the other hand the mollified product is large where the dense part of the gas is: it is at least a Gaussian times the mass $N$ of $F$ at small $|k|$. In the estimate $N$ stands in the numerator, because of the Cauchy--Schwarz inequality for the collisions of all these pairs, and also in the denominator, because of the logarithm of the mollified function. \emph{It cancels, and the factor $|k|^2/\delta^2$ is just enough for $\gamma\ge-4$} (Proposition~\ref{prop:one}).

For the Landau equation the derivative of $F$ along the rotations takes the place of $F(c,Rk)-F(c,k)$. Duong and He \cite{DH} showed that this derivative, $k\times\nabla_k$, commutes with the convolution, and they used it for kernels without the singularity.

\emph{Equilibrium and uniqueness.} For the trend to equilibrium (Section~\ref{sec:equi}) we exclude both ways a solution could miss the Maxwellian: a test function counting energy above a slowly descending level $R(s)$ prevents energy from escaping to $|v|\to\infty$ (using $\gamma\ge-4$), while the uniform-in-$\delta$ bound from Section~\ref{sec:chain} keeps $H(f(t))-H(f_\delta(t))$ uniformly small for all time so no entropy escapes to small scales. For weak--strong uniqueness beside a smooth solution $g=M\mathrm e^\rho$ (Section~\ref{sec:unique}), the relative entropy grows at most exponentially because the dangerous product of dense parts at small $|k|$ is controlled by the entropy production.

\paragraph{Part~\ref{part:kac}: Kac's particle system.}
\emph{The method of Mischler, Mouhot and Erbar.} Kac's master equation does not change the centered isotropic Gaussians on $\R^{3N}$, and so the entropy of the particles decreases: $H_N(t)+\int_0^tD_N\dd\tau\le H_N(0)$. Let us suppose that chaos is known, and that the limit $f$ satisfies the H-theorem with equality. Both terms on the left are lower semicontinuous for $N\to\infty$, and the initial entropies converge. So both terms must converge to the ones of $f$. This argument is due to Mischler and Mouhot \cite[Section~7.2]{MM}, for hard spheres and for Maxwell molecules with a cut-off, and Feng and Wang \cite[Section~5]{FW} have it for the Landau equation. \emph{Erbar} \cite[Section~5]{Er} passed to the limit in this balance without supposing chaos, for kernels without the singularity at $v=w$ and following Sandier and Serfaty \cite{SS}. Erbar writes it with one half of the entropy production and one half of the \emph{action}, a functional that measures the speed of a curve and is equal to the entropy production for solutions. The entropy, its production and the action are lower semicontinuous for $N\to\infty$, also if the limit is random, and the initial entropies converge. For each curve in the limit the change of the entropy plus these two halves is at least zero, and it is zero only for solutions of the Boltzmann equation. So nothing can be lost, everything converges, and almost every curve in the limit is a solution. Only at the end the uniqueness for the Boltzmann equation shows that there is just one curve. (Erbar's particles have a fixed total momentum and energy, and moments of an order larger than $2+\max\{\gamma,0\}$ are supposed.) \emph{We do not need the action.} We first pass to the limit in the equation itself. So we know that the curves in the limit are solutions before we compare the entropies, and then the equality in the H-theorem for solutions is enough. (This order of the steps is also in \cite{MM} and \cite{FW}, where the limit is not random, and for hard spheres in \cite{BBO}.)

\emph{The equality for the singular kernels.} By compactness the laws of the empirical measures converge along a subsequence, at each time $t$. By a superposition theorem of Ambrosio and Trevisan the limits are the laws of $f(t)$ for a random curve $f$ of densities, and we show that almost every curve is an $H$-solution (Section~\ref{sec:random}). \emph{We prove nothing on the paths of the empirical measures, only on their laws at each time.} \emph{Every $H$-solution satisfies the H-theorem with equality} (Theorem~\ref{thm:main}). So, with the mean value $\E$ over the curves,
\[
H(f_0)=\E\Bigl(H(f(t))+\int_0^tD(f)\dd\tau\Bigr)\le\liminf_{N\to\infty}\Bigl(H_N(t)+\int_0^tD_N\dd\tau\Bigr)\le\lim_{N\to\infty}H_N(0)=H(f_0).
\]
It does not matter which $H$-solutions occur in the limit, or whether there is only one. But if solutions that lose entropy without producing it occurred in the limit with a positive probability, then the first equality sign would be wrong, and the argument would break down.

\emph{Many particles must be kept.} For the lower semicontinuity of the entropy production one keeps $j$ of the $N$ particles. With $j=2$ one would only see the mean of $f\otimes f$ over the random densities $f$, and its entropy production can be smaller than the mean of $D(f)$. But the velocities $z_3,\dots,z_j$ of the other particles contain more and more information on $f$, and the mean value of $f\otimes f$ under the condition that they are known is a martingale that tends to $f\otimes f$ for $j\to\infty$ (Proposition~\ref{prop:lsc}). \emph{Then the entropy production of the pair tends to $D(f)$ from below, in the mean.}

\emph{Relaxation.} All $H$-solutions with the initial state $f_0$ tend to the same Maxwellian $M$ (Theorem~\ref{thm:equi}), and by the equality the set of these solutions is compact, uniformly for all times (Corollary~\ref{cor:alltimes}). So there is one time $T$ after which the entropy of each of them is close to $H(M)$. At the time $T$ the entropy per particle is close to a mean value of the entropies of these solutions, and after $T$ it can only decrease. \emph{So the relaxation time does not depend on $N$, although we do not know which solutions occur.}

\emph{Hard spheres.} For $0\le\gamma\le1$ and with a cut-off the collision operator is bounded on the states with a bounded energy, and so the equation for the law of the empirical measure is simpler. \emph{But for $\gamma>0$ the Boltzmann equation has solutions whose energy increases} \cite{LW}, and uniqueness is known only for the solutions with a constant energy \cite{MW,LMa}. The energy of a solution cannot decrease, as we show after Lemma~\ref{lem:facts}. The law of the energy $\frac1N\sum|v_i|^2$ of the particles does not depend on the time, and by \eqref{eq:initial} it tends to a point mass. So the energy of the limit is never larger than the one of $f_0$, and the limit is not random. (For hard spheres this argument is also in \cite{BBO}.) For the relaxation we need that the entropy of this solution tends to $H(M)$, although $f_0$ has only a finite energy and entropy. For hard spheres this can be shown with the regularity of the gain term. We show it for all $0\le\gamma\le1$ in the same way as for soft potentials, with an estimate for the convolution with Gaussians that does not depend on their width (Proposition~\ref{prop:onehard}). \emph{For hard spheres there is even an exponential rate.} In the distance of $L^1$ it is due to Mouhot \cite{Mo}, see also Lu and Mouhot \cite{LM}, for all initial states with a finite energy. For the entropy we show in addition that the entropy production is at least a constant times the entropy of the part of $f$ with $f>K$ (Lemma~\ref{lem:large}). Here is the reason: a velocity $v$ at which $f$ is large collides mostly with ordinary velocities $w$, and gives ordinary velocities $v'$ and $w'$. So $f(v)f(w)$ is much larger than $f(v')f(w')$.

\emph{Hard potentials without cut-off.} Here both difficulties come together: for general $f_0$ it is not known if there is only one solution, and the grazing collisions are infinitely many, with rates that grow like $|k|^\gamma$, so that the energy alone does not control them. \emph{Two observations help.} First, let $E_1$ be larger than the energy of $f_0$. The states $V$ with $|V|^2\le NE_1$ have a probability that tends to $1$, and the collisions do not leave this set. \emph{On it the particles gain all moments at once, uniformly in $N$,} although no moment of an order larger than $2$ is supposed to be finite at the beginning. For a particle with a large velocity $v_1$ the mean of $|v_1-v_j|^\gamma$ over its partners is almost $|v_1|^\gamma$, for each of these $V$, and no independence is needed (Lemma~\ref{lem:pmom}). (Without the restriction to this set it is false: the collisions do not change the energy per particle, and so for independent particles with an infinite third moment the third moment is infinite at all times.) For hard spheres this is due to Norris \cite[Proposition~3.1]{No}. Second, for the scheme above we do not need the equality in the H-theorem from the time $0$ on. It is enough that the entropy of a solution does not decrease by more than the entropy production. For $0<s<t$ we show the equality, and for $s\to0$ this inequality follows because the entropy is lower semicontinuous \eqref{eq:right}. \emph{At the end the particles give the equality from the time $0$ on, for almost every solution that occurs.}

\emph{Where $\gamma\ge-4$ is used.} The collisions of two particles with a small relative velocity $k$ change a test function only by $C\theta|k|^2$. With the entropy production they are controlled by the integral of $|k|^{4+\gamma}$ over the pairs of particles \eqref{eq:CS}. For $\gamma\ge-4$ this is small, uniformly in $N$, because the density of a pair is uniformly integrable by the entropy. \emph{No Fisher information is needed.}

\subsection{Earlier work}\label{sec:known}
\paragraph{Boltzmann and Landau equations for soft potentials (Part~\ref{part:pde}).}
\emph{The identity.} For hard spheres and other kernels with a cut-off that are not soft the identity is due to Lu \cite{Lu}, for all solutions with a bounded energy. For bounded kernels it is well known, see \cite[Theorem~2.2]{Er} and \cite[proof of Theorem~3]{CCL}, which both refer to Lu. (So for these kernels the identity for the solutions is due to Lu, and Erbar's result \cite[Proposition~4.1 and Theorem~4.3]{Er} is the chain rule for all curves for which $\mathcal A^{1/2}$ and $(D\mathcal A)^{1/2}$ are integrable in time, where $\mathcal A$ is the action, if the entropy is finite at one time and the moment of the order $2+\max\{\gamma,0\}$ is integrable in time. For hard spheres Basile, Benedetto, Bertini and Heydecker \cite[Proposition~3.1]{BBBH} proved the chain rule for all curves with a bounded energy and a finite cost, in the sense of the large deviations of Kac's particles.) For $|v-w|^\gamma$ with a cut-off it holds for all renormalized solutions with a bounded energy and with finitely many collisions in $[0,T]$ \cite[version~1]{CM}. \emph{But an $H$-solution can have infinitely many collisions,} for example each Maxwellian, if $b=1$ and $-4\le\gamma\le-3$. For soft potentials without this condition the following is known.
\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{llll}
\hline
Work & Equation & Kernel & Result\\
\hline
Lu \cite{Lu}, Erbar \cite{Er} & Boltzmann & like $(1+|k|^2)^{\gamma/2}$, cut-off & equality\\
Duong, He \cite{DH} & Landau & like $(1+|k|^2)^{\gamma/2}|k|^2$ & equality\\
Carrillo and others \cite{CDDW} & Landau & power law, $-3<\gamma\le0$ & equality, if in $L^p$\\
Villani \cite{Vi}, Carlen and others \cite{CCL} & both & power law & inequality\\
Theorem~\ref{thm:main} & both & power law, $-4\le\gamma<0$, $b$ as in \eqref{eq:bclass} & equality\\
\hline
\end{tabular}
\end{center}
The table gives only the main hypotheses. Here $k=v-w$, ``like'' means that the quotient lies between two positive constants (in \cite{Er} for the coordinates $v'=v-((v-w)\cdot\omega)\,\omega$, $\omega\in\Sph$), and ``if in $L^p$'' means that $(1+|v|^2)^{(2-\gamma)/2}f$ is bounded in $L^1\cap L^p$ for some $p>\frac3{3+\gamma}$ (for $\gamma=0$ in $L^1$). In the last row nothing is supposed on the solution beside the definition of an $H$-solution. Erbar writes that the assumption on the kernel contains ``a regularization near $k=0$ removing the singularity for $\gamma<0$'', and Duong and He write that their method ``does not apply to the kernels'' $|v-w|^\gamma$ with $\gamma\in(-4,1]$, in the place of the factor that is like $(1+|k|^2)^{\gamma/2}$. (For $\gamma=0$ the two factors are the same.) Carrillo, Delgadino and Wu \cite{CDW} write: ``We expect Erbar's result for the Boltzmann equation can be extended to soft potentials (at least down to $\gamma>-3$ \dots) although this is left for future work.'' They name the missing lower bound for the entropy production as the difficulty, and they believe that the theory of the gradient flow can be proved for all $-4\le\gamma<0$, for both equations, with ``a significant improvement of the technical estimates''. We do not need a lower bound of this kind. For $-3<\gamma<-2$ the hypothesis in \cite{CDDW} ``is not known to hold for global weak solutions with large initial data'', and the range of $\gamma$ for which curves of maximal slope exist is called an open problem there. By Theorem~\ref{thm:landauU} and the existence of $H$-solutions (\cite{Vi} and Corollary~\ref{cor:grazing}) they exist for all $-4\le\gamma<0$. Erbar and He \cite{EH} study the fuzzy Boltzmann equation, in which the particles have a position too and collide at a distance. In their introduction they state the identity for this equation. For kernels with the singularity at $v=w$ they construct solutions with the inequality, with a cut-off for $\gamma\ge-2$, and without one for $\gamma>-\min\{2+2s,3\}$ if $b$ is of the order $\theta^{-2-2s}$ \cite[Lemma~B.3]{EH}. For bounded kernels and other collision rules, which leave a product measure invariant, see \cite{BB}.

\emph{Smooth solutions of the Landau equation.} For the Coulomb potential Guillen and Silvestre \cite{GS} proved that for each initial state that is bounded by a Maxwellian there is a unique global classical solution. Global smooth solutions exist also for much more general data with some more moments than the energy \cite{GGL,Ji}, but there the uniqueness is another question \cite{Ji}. (In \cite{GGL} the solutions are unique in a class of smooth solutions, if the initial state is in $L^p$ with a weight, $p>\frac32$.) For a smooth solution the identity can be calculated directly for $t>0$. \emph{But a priori an $H$-solution need not be the smooth one.} There are theorems on the uniqueness of $H$-solutions beside a strong solution, see \cite{TaU}. They need more moments of the data, and bounds for the derivatives of the logarithm of the strong solution. Theorem~\ref{thm:main} needs neither moments nor uniqueness.

\emph{The trend to equilibrium.} For soft potentials Carlen, Carvalho and Lu \cite{CCL} proved for all $-4\le\gamma<0$ that the mean over the time of the distance of $f(t)$ to its Maxwellian in $L^1$ tends to zero, if $b>0$ almost everywhere and the initial state has more than $2+|\gamma|$ moments, and for $-1\le\gamma<0$ with a cut-off, a lower bound for the kernel and more than ten moments of $f(0)$ and of $f(0)\,|\log f(0)|$ they found solutions with a rate. They also showed that for initial states with a finite energy only the convergence can be arbitrarily slow. For the Landau equation with the Coulomb potential Carrapatoso, Desvillettes and He \cite{CDH} found explicit rates, for initial states with higher moments. In Section~\ref{sec:equi} we show the convergence for all $H$-solutions and all large times. \emph{There are two ways to miss the equilibrium, and we exclude both.} A part of the energy could go to larger and larger velocities. Here we use a test function that counts the energy at the velocities $|v|\ge R(s)$, with a level $R(s)$ that comes down slowly from infinity, so that the fast particles have enough time to slow down. Again $\gamma\ge-4$ is just enough. And a part of the entropy could go to smaller and smaller scales. But by the estimate in Section~\ref{sec:idea} the entropy of $f_\delta$ changes after the time $s$ at most by a constant times $\int_s^\infty D(f)\dd t$, \emph{for all $\delta$.} So the entropies of $f$ and $f_\delta$ remain close to each other for ever, if $\delta$ is small, and for a fixed $\delta$ the limit $t\to\infty$ is simple.

\paragraph{Kac's particle system (Part~\ref{part:kac}).}
\emph{Hard spheres and Maxwell molecules.} For bounded kernels, Maxwell molecules and hard spheres the propagation of chaos is known since Kac \cite{Ka} and Sznitman \cite{Sz}, and Mischler and Mouhot \cite{MM} found rates that are uniform in time. For Maxwell molecules Cortez and Fontbona \cite{CoF} improved the rate in the Wasserstein distance. In this distance not much is needed for $f_0$: for hard spheres Norris \cite{No} proved a rate, and Heydecker \cite{He} a rate that is uniform in time, as soon as $f_0$ has a moment of an order larger than $2$. \emph{For the entropy more was needed at first.} Mischler and Mouhot \cite[Theorem~7.1]{MM} proved chaos in the sense of the entropy, at each time, for hard spheres and for Maxwell molecules with a cut-off, if $f_0$ is bounded and has an exponential moment. (There the particles live on the sphere on which the total momentum and energy are fixed.) For Maxwell molecules with or without cut-off, and if also the Fisher information of $f_0$ is finite, they proved that the relative entropy per particle tends to zero uniformly in $N$, with a rate and for all $N$. They remark that for hard spheres this follows from a bound for the Fisher information of the particles that is uniform in $N$ and $t$ \cite[Remark~7.2]{MM}. With weaker hypotheses see Carrapatoso \cite[Theorem~8]{Ca}: for Maxwell molecules with a cut-off six moments and a bound in $L^p$ for some $p>1$ are enough for the chaos in the sense of the entropy. \emph{For Maxwell molecules with or without cut-off the entropy per particle converges uniformly for $t\ge0$, with a rate in $N$,} if $f_0$ has six moments and a finite Fisher information, and if the particles begin with the product $f_0^{\otimes N}$ conditioned to the sphere \cite[Theorem~8(ii)]{Ca}. (Without cut-off the singularity of $b$ is not stronger than $\theta^{-5/2}$ in these two results, as for the forces $r^{-5}$, see \cite[(8)]{Ca}.) If $f_0$ is bounded, has six moments and a Gaussian lower bound, then for Maxwell molecules with a cut-off, and by a remark after the theorem for hard spheres too, the relative entropy per particle with respect to the product $f(t)^{\otimes N}$, conditioned to the sphere, tends to zero at each time, if it does so at the time $0$. (For the Boltzmann equation itself Imbert, Silvestre and Villani \cite{ISV} have proved since then that the Fisher information does not increase, for hard spheres too.) \emph{Basile, Benedetto and Orrieri \cite[Theorem~3.1]{BBO} need only a finite energy and entropy.} They consider hard spheres and particles on the sphere on which the total momentum and energy are fixed. If the particles are chaotic in the sense of the entropy at the beginning, then they are so at each time, and the paths of the empirical measures converge to the solution with a constant energy. Their proof uses a variational form of the equation, in which the flux of the collisions is an unknown too, and the uniqueness of this solution. For Kac's model, where the velocities are real numbers and the rates are constant, Zheng \cite{Zh} has a result with the same hypotheses as ours: if the initial states are chaotic in the sense of the entropy, with a finite energy and entropy, then the entropy per particle converges uniformly for $t\ge0$, and its production uniformly for $t\ge t_0>0$. Mischler and Mouhot \cite[Remark~7.2(2)]{MM} ask if the convergence of $\frac1NH(F_N(t)\,|\,f(t)^{\otimes N})$ to zero propagates too (there the product is conditioned to the sphere). The result of Carrapatoso on it supposes a Gaussian lower bound for $f_0$. Carrapatoso also showed that it follows from the convergence of the entropy, if $f(t)$ is bounded and has six moments and a Gaussian lower bound \cite[Theorem~25]{Ca}. \emph{By Theorem~\ref{thm:hard}(c) the analogous statement for particles with densities on $\R^{3N}$, and for the product without conditioning, is true for $t\ge t_0>0$ and each $f_0$ with a finite energy and entropy,} and nothing of this kind is supposed at the time $0$. The reason is that only the lower bound is needed, and that the solution has it for $t>0$. \emph{What we add for hard spheres} is also that the convergence of the entropy is uniform for all times, with the convergence of its production in $L^1(0,\infty)$, and the relaxation: it is uniform in $N$, and exponential up to the error $\delta_N$, with constants that depend only on bounds for the energy and the entropy of $f_0$. The total energy need not be fixed, so that the particles can be independent at the beginning, and all powers $0\le\gamma\le1$ with a cut-off are contained. \emph{For Maxwell molecules, with or without cut-off, we add} that a finite energy and entropy are enough for the chaos in the sense of the entropy, uniformly for all times. We have no rate for $N\to\infty$.

\emph{Hard potentials without cut-off.} Here the propagation of chaos was known in Wasserstein distances, on bounded intervals of time and for $b\approx\theta^{-2-\nu}$ with $\nu<1$. Heydecker \cite{HeA} proved a rate, if $f_0$ has a finite moment of a sufficiently high order, and Liu, Xu and Zhang \cite{LXZh} proved a better rate, if $f_0$ has an exponential moment. In these cases the solution is unique, see also Fournier and Mouhot \cite{FMo}. For $\gamma>0$ and general $f_0$ with a finite energy and entropy we know no theorem on the uniqueness. So in Theorem~\ref{thm:nocut} we allow a random limit, as for soft potentials. \emph{For the Boltzmann equation with $\gamma>0$ without cut-off we know no earlier result on the entropy of the particles.}

\emph{Relaxation in $L^2$, and why one looks at the entropy.} Kac conjectured that the spectral gap of the master equation has a lower bound that does not depend on $N$. For Kac's model, in which the velocities are real numbers, this was proved by Janvresse \cite{Ja}, and Carlen, Carvalho and Loss \cite{CCLa} computed the gap. They also treated collisions in $\R^3$ that conserve momentum and energy, and later hard spheres \cite{CCLb}. But the norm of $F_N$ in $L^2$, relative to the equilibrium, in general grows exponentially with $N$. So the gap alone does not give a time of relaxation that does not depend on $N$, if the particles are independent at the beginning. The entropy grows only like $N$. Carlen, Carvalho, Le Roux, Loss and Villani \cite{CCLLV} introduced the chaos in the sense of the entropy, and studied its relation to the relaxation.

\emph{Soft potentials.} Here there has been much progress in the last year, since Imbert, Silvestre and Villani \cite{ISV} proved that the Fisher information does not increase, which for $-2<\gamma<0$ is true for smooth densities of the particles too \cite[Proposition~2.2]{FM}. The following table shows in short under which hypotheses the results hold (not each condition), those for $\gamma\ge0$ included, for Kac's system and for similar systems for the Landau equation.
\begin{center}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{llll}
\hline
Work & Kernel & Initial state & Result\\
\hline
Mischler, Mouhot \cite{MM} & $\gamma\in\{0,1\}$, cut-off & bounded, exp.\ moment & chaos with entropy\\
the same & $\gamma=0$, both & also Fisher info. & relaxation for all $N$\\
Carrapatoso \cite{Ca} & $\gamma\in\{0,1\}$, cut-off & bounded, Gaussian below & chaos with entropy\\
the same & $\gamma=0$, both & Fisher info., 6 moments & rate, uniform in time\\
Basile et al.\ \cite{BBO} & hard spheres & energy, entropy & chaos with entropy\\
Erbar \cite{Er} & like $(1+|k|^2)^{\gamma/2}$, cut-off & entropy, moment $>2+\gamma^+$ & chaos with entropy\\
Heydecker \cite{HeA} & $0\le\gamma\le1$, no cut-off & high moments & rate (Wasserstein)\\
Liu, Xu, Zhang \cite{LXZh} & $0<\gamma<1$, no cut-off & exponential moment & rate (Wasserstein)\\
Fournier, Mischler \cite{FM} & $-2<\gamma<0$, no cut-off & Fisher info. & chaos with entropy\\
Tabary \cite{Ta} & $-3<\gamma\le-2$, no cut-off & Fisher info., moments & chaos with entropy\\
Liu, Xu, Zhang \cite{LXZ} & $-1<\gamma<0$, no cut-off & Fisher info., moments & rate (Wasserstein)\\
Liu \cite{Li} & $-3<\gamma<0$, no cut-off & Fisher info., Gaussian bound & rate, uniform in time\\
Du \cite{Du} & $-1\le\gamma+2s\le0$, $\frac12\le s\le1$ & smooth, Gaussian bounds & rate for the entropy\\
Feng, Wang \cite{FW} & Landau, $-3\le\gamma\le1$ & $L^\infty$, Fisher info., mom. & chaos with entropy\\
Miot et al.\ \cite{MPS} & Landau, $\gamma=-3$, cut off at $k=0$ & energy, entropy & limits: hierarchy\\
Carrillo, Guo \cite{CG} & Landau, $\gamma=-3$ & Fisher info. & limits: hierarchy\\
Nguyen \cite{Ng} & $-\frac72<\gamma\le1$, cut-off & condition on $f(t)$, see below & chaos in $L^1$\\
Here & $0\le\gamma\le1$, cut-off & energy, entropy & chaos with entropy\\
Here & $0\le\gamma\le1$, no cut-off & energy, entropy & limit can be random\\
Here & $-4\le\gamma<0$, both, and Landau & energy, entropy & limit can be random\\
\hline
\end{tabular}
\end{center}
Here $k=v-w$, ``no cut-off'' means $b\approx\theta^{-2-2s}$ with some $s$ that can depend on $\gamma$, and $s=1$ is the Landau equation. A rate is always a rate in $N$. Our result for $0\le\gamma\le1$ with a cut-off holds uniformly for all times, but without a rate. In the last two lines the limit can be random. Then no entropy is lost, and the relaxation is uniform in $N$, but we have chaos only if there is just one solution, and no rate. For $\gamma>0$ Erbar supposes also a finite fourth moment of $f_0$. In \cite{FW} the Fisher information has a weight that grows with $|v|$. In \cite{Du} the particles may be correlated at the beginning, if their entropy relative to $f_0^{\otimes N}$ is small compared to $N$. In \cite{CG} the convergence is strong in $L^1_{\mathrm{loc}}$ on a dense set of times. \emph{Chaos in the sense of the entropy, uniformly for all times,} was known for $\gamma=0$ (see above), and also for $-3<\gamma<0$ and a class of kernels without cut-off, if $f_0$ lies between two Gaussians and has a finite Fisher information: Liu \cite[Theorem~1.4]{Li} proved a rate for the relative entropy per particle. \emph{In this class the relaxation uniformly in $N$ was known too:} by Step~1 of the proof there the entropy per particle relative to $M$ converges to the one of $f(t)$, uniformly for $t\ge0$ and with a rate, and by \cite[Lemma~7.4]{Li} the latter tends to zero. For this the Gaussian upper bound and the Fisher information are enough. \emph{In the results on chaos and on rates the limit is one distinguished solution of the equation:} either it is the only one in a class to which all possible limits belong, or the particles are compared with it directly. Du \cite{Du} also has a limit $N\to\infty$ together with $s\to1$, for smooth initial states and with a rate. For the Landau equation with very soft potentials, the Coulomb potential included, see also Tabary \cite{TaL} (chaos), Du \cite{DuL} (a rate for the relative entropy on bounded intervals of time, in one limit with grazing collisions), and Feng and Wang \cite{FWq} (rates for the relative entropy with the Coulomb potential, also uniformly in time). 

\emph{General initial states, cut-off, and $\gamma\le-3$.} For the kernels $|v-w|^\gamma$, $\gamma<0$, with a cut-off, or with $\gamma\le-3$, we know only the following results, for regular solutions of the Boltzmann equation. Nguyen \cite[Theorem~1.5]{Ng} proved chaos in $L^1$ on bounded intervals of time, with a cut-off, as long as the solution satisfies an integral condition. For $\gamma>-\frac72$ two Gaussian bounds, with exponents that differ by a factor less than $2$, are sufficient for it, if for $\gamma\le-\frac32$ also the second derivatives of $\log f$ are bounded \cite[Lemma~1.6]{Ng} (and for the Landau equation with $\gamma>-\frac72$ in a similar way). \emph{For initial states with a finite energy and entropy only we know no earlier result on Kac's particles and the Boltzmann equation with $\gamma<0$, with or without cut-off.}

\emph{Without uniqueness} the following was known. For the Boltzmann equation without cut-off, and for initial states with a finite Fisher information, Fournier and Mischler \cite[Theorem~6.1]{FM} ($-2<\gamma<0$, and by \cite[Remark~1.2]{FM}, without a written proof, for $-3<\gamma\le-2$ too) and Tabary \cite[Proposition~4.15]{Ta} ($-3<\gamma\le-2$) proved that the limit points of the empirical measures are almost surely solutions of the equation, which a priori can be random. The uniqueness is used only after that. For the Landau equation with $-3\le\gamma\le-2$ see \cite[Proposition~7.3]{TaL}. There the full entropy production is finite in the mean \cite[Proposition~6.7]{TaL}, but it remained open at this point if each of the random solutions satisfies the H-theorem \cite[Remark~8.13]{TaL}. Tabary \cite[Section~4.6]{Ta} remarks that for the random solution of the Boltzmann equation an estimate for the entropy is known only in the mean, and with the smaller entropy production that has $(\sqrt x-\sqrt y)^2$ in place of $(x-y)\log\frac xy$ \cite[Proposition~4.12]{Ta}. \emph{Here this is no obstacle.} By Proposition~\ref{prop:lsc} the full entropy production is finite in the mean, and by Theorem~\ref{thm:main} each solution with a finite entropy production satisfies the H-theorem, with equality, for the Landau equation too. For the Landau equation with the Coulomb potential Miot, Pulvirenti and Saffirio \cite[Theorem~1.1]{MPS} considered $N$ particles with a diffusion of Kac's type, which is cut off for small $|v_i-v_j|$ and to which $\frac1N\Delta$ is added, and supposed only bounds for the energy and the entropy per particle. They proved that the densities of $j$ particles converge weakly, along a subsequence, to a weak solution of the infinite system of equations for these densities, the Landau hierarchy. They also remark that the hierarchy alone does not give chaos, if the Landau equation has two solutions $f$ and $g$ with the same initial state, because then $\lambda f^{\otimes j}+(1-\lambda)g^{\otimes j}$ solves it for $0<\lambda<1$ too. (This does not say that the particles have such a limit.) Carrillo and Guo \cite[Theorem~1.5]{CG} removed the cut-off, for initial states with a finite Fisher information. \emph{What we add:} for the Boltzmann equation too, only a finite energy and entropy are supposed, for all $-4\le\gamma<0$, with or without cut-off. No entropy is lost in the limit, also if it is random. And the relaxation is proved under the same hypotheses, without uniqueness.

\emph{Other systems of particles.} In Nanbu's system only one of the two particles changes its velocity in a collision. For it Fournier and Mischler \cite{FMN} proved a rate in the Wasserstein distance for hard potentials and Maxwell molecules without cut-off. Xu \cite[Theorem~1.4]{Xu} proved a rate for the Boltzmann equation without cut-off and $-1<\gamma<0$ (the collisions of the particles are cut off, and the cut-off disappears for $N\to\infty$), if $f_0$ has a finite entropy and a finite moment of a sufficiently high order, and remarked that with the uniqueness theorem that we use in Corollary~\ref{cor:cases}(a) the convergence without a rate would be almost immediate. For $-2<\gamma<-1$ Salem \cite{Sal} has the convergence without a rate for a perturbed system of this kind. For the Landau equation with $-2<\gamma<0$ Fournier and Hauray \cite{FH} proved chaos for a system of this kind, if $f_0$ has a finite entropy and a moment of an order $q\ge2$ with $q>\frac{\gamma^2}{2+\gamma}$, and a rate for $-1<\gamma<0$ and $q\ge8$. \emph{So in the cases (a) and (b) of Corollary~\ref{cor:cases} with $\gamma>-1$ the new statements are the ones on the entropy, on all times, and on Kac's collisions.}

\emph{Parts of the proof that are known.} The scheme with the entropy and its production is due to Mischler and Mouhot \cite[Section~7.2]{MM}, for a limit that is not random, see also \cite[Section~5]{FW} for the Landau equation. With a random limit, and with the superposition theorem of Ambrosio and Trevisan \cite{AT}, it is due to Erbar \cite[Section~5]{Er}. That the entropy per particle is lower semicontinuous, and that in the limit it is an affine function of the law, is well known, see \cite{HM}. \emph{The lower semicontinuity of the entropy production} towards a limit that is not random is \cite[Lemma~7.3]{MM}. The proof there, with Jensen's inequality for the density of a pair, is our first step. Towards a random limit, integrated over the time, it is \cite[Proposition~5.6]{Er}, for kernels like $(1+|k|^2)^{\gamma/2}$ and with moments of an order larger than $2+\max\{\gamma,0\}$. \emph{For hard spheres, and with a finite energy and entropy only, it is contained in \cite[Lemma~3.5]{BBO}.} Tabary \cite[Proposition~3.8]{Ta} proved it at each time, for singular kernels and for the version of the entropy production with $(\sqrt x-\sqrt y)^2$ in place of $(x-y)\log\frac xy$. There a finite mean Fisher information is used at one place, to see that in the limit of many particles this functional is affine. \emph{For the Landau equation Tabary had proved this before for the full entropy production,} with its singular coefficient, with a cut-off that disappears for $N\to\infty$, and also with a finite mean Fisher information \cite[Theorem~1.6, Propositions~6.4 and~6.6]{TaL}. We give another proof, with the conditional densities of a pair. It is for the full entropy production of the Boltzmann equation, also if the collisions become grazing for $N\to\infty$, it allows the singular kernels with a cut-off that disappears at any speed, and it needs only the energy and the entropy. The argument for the set of all $H$-solutions is established in Part~\ref{part:pde}.

\subsection{What we do not prove}\label{sec:notproved}
\paragraph{Equation level (Part~\ref{part:pde}).}
We do not know if $H$-solutions are unique or smooth in general, and we say nothing about solutions that depend on the position. We give no rate for the trend to equilibrium. The entropy production has to be finite. For renormalized solutions that do not depend on the position we use the conservation of the mass, and we know it only in a special case, see Corollary~\ref{cor:radial}. If for example $b(\theta)+b(\pi-\theta)$ vanishes for all small $\theta$ but not for all $\theta$, or tends to zero for $\theta\to0$, then \eqref{eq:bclass} is not satisfied, and we do not know if Theorem~\ref{thm:main} is true. For $0\le\gamma\le1$ see \cite{Lu,Er} and Sections~\ref{sec:hard} and~\ref{sec:nocut} of Part~\ref{part:kac}.

\paragraph{Particle level (Part~\ref{part:kac}).}
\emph{We have no rate for $N\to\infty$,} also for hard spheres. \emph{For soft potentials, and without cut-off, we do not prove for general $f_0$ that $\frac1NH(F_N(t)\,|\,f(t)^{\otimes N})\to0$.} This is stronger than the convergence of the entropies $H_N(t)\to H(f(t))$, and it is the quantity in \cite{Li,Du}. Our proof of Theorem~\ref{thm:hard}(c) needs a Gaussian lower bound for $f(t)$, and for general $f_0$ we know such a bound only with a cut-off and for $\gamma\ge0$. If there is a $C$ with $\log f(t,v)\ge-C\,(1+|v|^2)$ for all $t\in[0,T]$ and $v$, then the same proof works in Theorem~\ref{thm:chaos}, uniformly for $t\in[0,T]$. This is so in Corollary~\ref{cor:cases}(c). For $t\to\infty$ we have a rate only for $0<\gamma\le1$ and $b$ between two positive constants. \emph{For $\gamma>0$ without cut-off we prove chaos only if there is just one solution,} and for general $f_0$ this is not known. For soft potentials the convergence of the solutions of the Boltzmann equation to the equilibrium in $L^1$ with the weight $1+|v|^2$ can be arbitrarily slow, if only the energy is finite \cite[Theorem~2]{CCL}. \emph{In Theorem~\ref{thm:relax} there is no time $T$ that is good for all $f_0$ with the same bounds for the energy and the entropy.} For example, let $f_0$ be the sum of (nearly) a Maxwellian $M'$ and of a function with the mass $\frac e{R^2}$ that is constant in a unit ball at the distance $R$ from the origin, with a fixed $e>0$. For $R\to\infty$ its entropy tends to $H(M')$ and its energy to the one of $M'$ plus $e$. By Corollary~\ref{cor:stability} the $H$-solutions tend to the one that begins with $M'$, that is, to $M'$ itself (its energy is constant and its entropy cannot fall below $H(M')$, and so $D=0$), uniformly on each bounded interval of time. So at each fixed time their entropy is near $H(M')>H(M)$, if $R$ is large. By Theorem~\ref{thm:limit} each limit of the entropies per particle $H_N(t)$ for a subsequence is a mean value of these entropies, and so this is an example for the particles too. For $\gamma=0$ with a cut-off the example is the same: the collision operator is locally Lipschitz continuous in $L^1(\R^3)$, and so the solutions tend to $M'$ in $L^1$, uniformly on bounded intervals of time, and the entropy is lower semicontinuous. \emph{For $0<\gamma\le1$ bounds for the energy and the entropy are enough} (Proposition~\ref{prop:uniformT} and Theorem~\ref{thm:nocut}), because then the energy at large velocities is bounded by a higher moment, uniformly for $t\ge1$. For a fixed $N$ the entropy per particle relative to $M$ in general does not tend to zero for $t\to\infty$, because the collisions do not change the law of the total momentum and of the total energy. \emph{We do not know if the random solutions in Theorems~\ref{thm:limit} and~\ref{thm:nocut} are really random,} that is, if chaos can be lost for initial states for which the Boltzmann equation has more than one such solution (see the remark on the Landau hierarchy in \cite{MPS}). We do not know such a state.

\part{The H-theorem with equality, trend to equilibrium, and uniqueness for soft potentials}\label{part:pde}

\section{Collisions as mixtures of rotations}\label{sec:angles}
For a rotation $R\in SO(3)$ let $\psi_R\in[0,\pi]$ be its angle. For $0<\psi\le\pi$ let $\mathcal M_\psi$ be the law of the rotation by the angle $\psi$ about a uniformly distributed axis. Let $\dd\sigma$ be the uniform probability measure on $\Sph$, and for a unit vector $e$ let $\theta\in[0,\pi]$ be the angle between $e$ and $\sigma$.
\begin{lemma}\label{lem:angles}
Let $b_0:(0,\pi)\to[0,\infty)$ be a function that does not increase, and let $\int_{\Sph}b_0(\theta)\,\theta^2\dd\sigma<\infty$. Then there is a measure $\nu\ge0$ on $SO(3)\setminus\{1\}$ with
\begin{equation}\label{eq:abelmix}
\int_{\Sph}b_0(\theta)\,\varphi(\sigma)\dd\sigma=\int\varphi(Re)\,\nu(\dd R)\qquad\text{for all unit vectors $e$ and all measurable }\varphi\ge0 .
\end{equation}
It does not change under $R\mapsto R^{-1}$ and under $R\mapsto S^{-1}RS$ for $S\in SO(3)$, and
\begin{equation}\label{eq:abeltwo}
\int\psi_R^2\,\nu(\dd R)\le\frac{3\pi^2}8\int_{\Sph}b_0(\theta)\,\theta^2\dd\sigma .
\end{equation}
\end{lemma}
\begin{proof}
We use $p=\sin^2\frac\theta2$ and $q=\sin^2\frac\psi2$ in place of the angles. For a uniformly distributed $\sigma$ the number $p=\frac12(1-e\cdot\sigma)$ is uniformly distributed on $(0,1)$.

\emph{One angle of rotation.} Let $R$ have the law $\mathcal M_\psi$, and let $u$ be the cosine of the angle between $e$ and the axis. It is uniformly distributed on $[-1,1]$, and $e\cdot Re=\cos\psi+u^2(1-\cos\psi)$, that is, $p=q\,(1-u^2)$ for $\sigma=Re$. So $p\le x$ has the probability $1-(1-\frac xq)^{1/2}$ for $0<x<q$. The law of $Re$ does not change under rotations about $e$. Hence
\begin{equation}\label{eq:abelone}
\int\varphi(Re)\,\mathcal M_\psi(\dd R)=\int_{\Sph}\beta_q(p)\,\varphi(\sigma)\dd\sigma,\qquad\beta_q(p)=\frac{\mathbf 1_{\{p<q\}}}{2\,\bigl(q\,(q-p)\bigr)^{1/2}} .
\end{equation}

\emph{One layer.} Let $0<s\le1$. For $p<s$ we have $\int_p^s\bigl((s-q)(q-p)\bigr)^{-1/2}\dd q=\pi$. In terms of $\beta_q$ this is Abel's formula
\[
\mathbf 1_{\{p<s\}}=\int_0^s\beta_q(p)\,w_s(q)\dd q,\qquad w_s(q)=\frac2\pi\Bigl(\frac q{s-q}\Bigr)^{1/2} .
\]
So for $b_0=\mathbf 1_{\{p<s\}}$ the measure $\nu_s=\int_0^sw_s(q)\,\mathcal M_{\psi(q)}\dd q$ with $\psi(q)=2\arcsin\sqrt q$ satisfies \eqref{eq:abelmix}.

\emph{All layers.} As a function of $p\in(0,1)$ the function $b_0$ does not increase. So for all $p$ outside of a countable set $b_0(p)=\int_{(0,1]}\mathbf 1_{\{p<s\}}\,\lambda(\dd s)$ with a measure $\lambda\ge0$, namely $-\dd b_0$ on $(0,1)$ and the limit of $b_0$ for $p\to1$ as the mass at $s=1$. Then $\nu=\int\nu_s\,\lambda(\dd s)$ satisfies \eqref{eq:abelmix}. The two symmetries hold for each $\mathcal M_\psi$.

\emph{The second moment.} We have
\[
\int_0^sq\,w_s(q)\dd q=\tfrac34s^2=\tfrac32\int_0^1p\,\mathbf 1_{\{p<s\}}\dd p .
\]
We integrate over $\lambda(\dd s)$. Since $\psi\le\pi\sin\frac\psi2=\pi\sqrt q$ and $p\le\frac14\theta^2$, this gives \eqref{eq:abeltwo}.
\end{proof}
\emph{For $b_0=1$ we have $s=1$, and $\nu$ is the uniform probability measure on $SO(3)$.} For $b_0=p^{-1-\epsilon}$ with $0<\epsilon<1$, which is of the order $\theta^{-2-2\epsilon}$ (no cut-off), $\nu$ has a density of the order $\psi^{-1-2\epsilon}\dd\psi$ for small angles.

\emph{The class of the kernels.} In a collision the two particles can be exchanged, and so only the function $b(\theta)+b(\pi-\theta)$ on $(0,\frac\pi2)$ plays a role: if we replace $b$ by this sum for $\theta<\frac\pi2$ and by zero for $\theta>\frac\pi2$, then the equation, the entropy production and the weak form do not change. We suppose that there are a function $b_0\ge0$ on $(0,\pi)$ that does not increase, with $\int b_0\,\theta^2\dd\sigma<\infty$, and a constant $C_b$ with
\begin{equation}\label{eq:abelclass}
b=h\,b_0,\qquad\frac1{C_b}\le h(\theta)\le C_b
\end{equation}
(after this replacement, if one likes). In Section~\ref{sec:chain} there are also currents $V(v,w,\sigma)$. For them we replace $V(\sigma)$ by $V(\sigma)+V(-\sigma)$ for $\theta<\frac\pi2$. Since $(z_1+z_2)^2/(x_1+x_2)\le z_1^2/x_1+z_2^2/x_2$, this does not increase the action, and each new current comes from an old one with the same action. So the distance in Section~\ref{sec:metric} does not change either. This contains all bounded functions $b$ with a positive lower bound, all functions of the order $\theta^{-2-2\epsilon}$, $0<\epsilon<1$, and all functions that do not increase, also if they vanish for large angles (always with a finite integral of $b\,\theta^2$). By Lemma~\ref{lem:angles}
\begin{equation}\label{eq:abelkernel}
\int_{\Sph}b\,\Phi(|k|\sigma)\dd\sigma=\int\Phi(Rk)\,h(k,R)\,\nu(\dd R)\qquad\text{for }k\ne0,\ \Phi\ge0,
\end{equation}
where $h(k,R)$ is the value of $h$ at the angle between $k$ and $Rk$. (At the angles $0$ and $\pi$, and where $b_0=0$, we put $h=1$.) \emph{For each fixed $R$ this weight lies between two constants, it is even in $k$, and it does not change under $k\mapsto Rk$,} because the angle between $Rk$ and $R(Rk)$ is the one between $k$ and $Rk$.

\emph{What is not contained.} Each mixture of rotations has small angles: by \eqref{eq:abelone} $\beta_q(p)\ge\frac1{2q}$ for all $p<q$. So if the function $b$ vanishes for small angles, but not for all angles, then it does not satisfy \eqref{eq:abelclass}. The same is true if $b$ tends to zero for $\theta\to0$, like $b=\theta$, or if it vanishes only on an interval in the middle. (Here $b$ is the function after the replacement above, that is, $b(\theta)+b(\pi-\theta)$ for $\theta<\frac\pi2$.)

\section{The entropy along a curve with a finite action}\label{sec:chain}
Let $0<a\le4$ and
\[
B(v-w,\sigma)=|v-w|^{-a}\,b(\theta),\qquad\cos\theta=\frac{v-w}{|v-w|}\cdot\sigma,\qquad b=h\,b_0,\quad\frac1{C_b}\le h\le C_b,
\]
as in \eqref{eq:abelclass}, and let $\nu$ be the measure on $SO(3)$ in Lemma~\ref{lem:angles} that belongs to $b_0$. So $\int b_0\,\theta^2\dd\sigma$ is finite, but $\int b_0\dd\sigma$ can be infinite. \emph{In this section the constants $C$ depend only on $a$ and $C_b$, and $C_\delta$ also on $\delta$, on $\nu$ and on a bound for mass and energy.}

The plan is the one of Erbar \cite[Section~4]{Er}: we mollify the curve, bound its action and its entropy production, and pass to the limit. \emph{New are the rotations, the definition of the mollified current in \eqref{eq:cUdelta}, and the estimates for $|k|<\delta$ in Proposition~\ref{prop:one}.}

\subsection{Notation}\label{sec:chainnotation}
We use the center $c=\frac{v+w}2$ and the relative velocity $k=v-w$. A collision does not change $c$, and it replaces $k$ by $|k|\sigma$. For $f\ge0$ let
\[
F(c,k)=f(c+\tfrac k2)\,f(c-\tfrac k2),\qquad F'(c,k,\sigma)=F(c,|k|\sigma) .
\]
This function is even in $k$. For $x,y>0$ let
\[
j(x,y)=(x-y)\log\frac xy,\qquad\Lambda(x,y)=\frac{x-y}{\log x-\log y},\quad\Lambda(x,x)=x .
\]
We put $\Lambda=0$ if $x$ or $y$ is zero, $j(0,0)=0$, and $j(x,0)=j(0,x)=\infty$ for $x>0$. The logarithmic mean $\Lambda$ is concave, homogeneous of degree one, and it does not decrease in $x$ and in $y$. We have
\begin{equation}\label{eq:cmean}
\min\{x,y\}\le\Lambda(x,y)\le\tfrac12(x+y),\qquad j=\frac{(x-y)^2}\Lambda=\Lambda\,\log^2\frac xy\quad\text{for }x,y>0 .
\end{equation}
The functions $j(x,y)$ and $z^2/\Lambda(x,y)$ are convex (in all variables together) and homogeneous of degree one, where $z^2/\Lambda$ is $0$ for $z=\Lambda=0$ and $\infty$ for $z\ne0=\Lambda$. The entropy production is
\[
D(f)=\frac14\iiint B\,j(F,F')\dd\sigma\dd c\dd k ,
\]
where $B\,j=0$ if $B=0$.
Let $V(v,w,\sigma)$ be a measurable function, a \emph{current of collisions}. It says how many collisions $(v,w)\to(v',w')$ occur, minus the reversed ones. Its \emph{action} is
\[
\mathcal A(f,V)=\frac14\iiint\frac{V^2}{B\,\Lambda(F,F')}\dd\sigma\dd c\dd k ,
\]
where the quotient is $0$ if $V=0$, and $\infty$ if $V\ne0$ and $B\,\Lambda(F,F')=0$.
\begin{definition}\label{def:curve}
A \emph{curve} is a pair $(f,V)$ of measurable functions on $[0,T]\times\R^3$ and $[0,T]\times\R^3\times\R^3\times\Sph$ with $f\ge0$, $\sup_t\int f(t)(1+|v|^2)\dd v<\infty$ and $\int_0^T\mathcal A(f,V)^{1/2}\dd t<\infty$, such that $f(t)$ is integrable for each $t$ and
\begin{equation}\label{eq:continuity}
\int\varphi f(t)\dd v-\int\varphi f(s)\dd v=\frac14\int_s^t\!\iiint V\,(\varphi(v')+\varphi(w')-\varphi(v)-\varphi(w))\dd\sigma\dd v\dd w\dd\tau
\end{equation}
for all $0\le s<t\le T$ and $\varphi\in C_c^\infty(\R^3)$.
\end{definition}
\emph{The right side converges absolutely.} For $\varphi\in C^2$ let $\Phi(c,k)=\varphi(c+\frac k2)+\varphi(c-\frac k2)$. This function is even in $k$. We go from $k$ to $|k|\sigma$ on a circle with the length $\theta|k|$. Since $\nabla_k\Phi(c,0)=0$, we get
\begin{equation}\label{eq:arc}
|\Phi(c,|k|\sigma)-\Phi(c,k)|\le\theta\,\min\{|k|^2,|k|\}\,\sup\bigl(|\nabla\varphi|+|\nabla^2\varphi|\bigr),
\end{equation}
where the supremum is over the velocities $u$ with $|u|\le|c|+\frac{|k|}2$. By \eqref{eq:cmean} and the Cauchy--Schwarz inequality for each nonnegative function $\varrho(|c|,|k|)$
\begin{equation}\label{eq:cabs}
\begin{split}
&\iiint|V|\,\theta\,\min\{|k|^2,|k|\}\,\varrho\dd\sigma\dd c\dd k\\
&\qquad\le C\,\Bigl(\mathcal A(f,V)\int b_0\,\theta^2\dd\sigma\iint|k|^{-a}\min\{|k|^4,|k|^2\}\,\varrho^2F\dd c\dd k\Bigr)^{1/2}.
\end{split}
\end{equation}
For $\varrho=1+\log(1+|c|^2+|k|^2)$ the last integral is at most $C\iint(1+|c|^2+|k|^2)F\dd c\dd k$, because $0<a\le4$. \emph{So \eqref{eq:continuity} is true for all $\varphi\in C^2(\R^3)$ for which $|\varphi|$, $|\nabla\varphi|$ and $|\nabla^2\varphi|$ are at most $C\,(1+\log(1+|v|^2))$.} (We multiply $\varphi$ by a cut-off function $\chi(v/N)$ and let $N\to\infty$.) In particular the mass of $f(t)$ is constant.
\begin{theorem}[The chain rule]\label{thm:chain}
Let $0<a\le4$, and let $(f,V)$ be a curve for which $\int_0^T(\mathcal A(f,V)\,D(f))^{1/2}\dd t$ is finite, where $0\cdot\infty=0$. Suppose that the entropy $H(f(t))$ is finite for one $t\in[0,T]$. Then it is finite for all $t$, and for $0\le s<t\le T$
\[
H(f(t))-H(f(s))=\frac14\int_s^t\!\iiint V\,\log\frac{F'}F\dd\sigma\dd v\dd w\dd\tau .
\]
\end{theorem}
\emph{The product $V\log(F'/F)$ is integrable} by \eqref{eq:cmean} and the Cauchy--Schwarz inequality. (Where $\Lambda(F,F')=0$, we have $V=0$ almost everywhere, and there the product is zero.) We do not suppose that $V$ is integrable.

\subsection{One rotation at a time}
For $R\in SO(3)$ and a function $u(c,k)$ let $u^R(c,k)=u(c,Rk)$, and let $\psi_R\in[0,\pi]$ be the angle of the rotation $R$. Then $|Rk-k|\le\psi_R|k|$. By \eqref{eq:abelkernel}
\begin{equation}\label{eq:crot}
D(f)=\frac14\int D_R(F)\,\nu(\dd R),\qquad D_R(F)=\iint w_R\,j(F,F^R)\dd c\dd k,\qquad w_R(k)=|k|^{-a}\,h(k,R).
\end{equation}
\emph{Here the same rotation is used for all $k$, and this is important:} it commutes with the convolution with a Gaussian. (For a fixed reflection this is \cite[Lemma~2.3]{Er}, see also \cite{TV}.) Let $U(c,k,R)=V/b_0(\theta)$ for $\sigma=\frac{Rk}{|k|}$. (The $k$ and $R$ for which $b_0(\theta)=0$ have the measure zero, by \eqref{eq:abelmix}.) Then
\begin{equation}\label{eq:cU}
\mathcal A(f,V)=\frac14\int\mathcal A_R(U)\,\nu(\dd R),\qquad\mathcal A_R(U)=\iint\frac{U^2}{w_R\,\Lambda(F,F^R)}\dd c\dd k,
\end{equation}
and the integral of $V(\Phi'-\Phi)$ over $\sigma,c,k$ is the one of $U\,(\Phi^R-\Phi)$ over $c,k$ and $\nu(\dd R)$. All functions $\Phi$ that we use are even in $k$, and so is $F$. So we may replace $U$ by its even part in $k$. This does not increase $\mathcal A_R(U)$, because $z^2/\Lambda$ is convex. \emph{From now on $U$ is even in $k$,} and in \eqref{eq:cU} we have $\ge$ in place of the first equality sign. This is the direction that we need.

For $0<\delta\le1$ let $g_\delta(v)=(2\pi\delta^2)^{-3/2}\mathrm e^{-|v|^2/2\delta^2}$ and $f_\delta=g_\delta*f$. In the variables $c$ and $k$ the function $f_\delta(v)f_\delta(w)$ is
\[
F_\delta=\mathcal GF,\qquad\mathcal Gu=(p\otimes q)*u,\qquad p(c)=(\pi\delta^2)^{-3/2}\mathrm e^{-|c|^2/\delta^2},\quad q(k)=(4\pi\delta^2)^{-3/2}\mathrm e^{-|k|^2/4\delta^2},
\]
because $|v|^2+|w|^2=2|c|^2+\frac12|k|^2$. (So $p$ and $q$ have a new meaning from here on.) We have $(\mathcal Gu)^R=\mathcal G(u^R)$. For a function $u$ that is even in $k$
\begin{equation}\label{eq:cosh}
\mathcal Gu(c,k)=q(k)\iint p(c-c')\,\mathrm e^{-|k'|^2/4\delta^2}\cosh\Bigl(\frac{k\cdot k'}{2\delta^2}\Bigr)\,u(c',k')\dd c'\dd k' .
\end{equation}
\emph{This formula has two consequences.} If $u\ge0$, then we can replace $\cosh$ by $1$ and get a lower bound that does not change if we rotate $k$. If the mean of $u(c',\cdot)$ over almost every sphere $|k'|=\mathrm{const}$ is zero, then we can replace $\cosh$ by $\cosh-1$, and we gain a factor $|k|^2|k'|^2$. For $U$ we get this property for nothing: let $\overline U(c,k)$ be the mean of $U(c,\cdot)$ over the sphere with the radius $|k|$, and let
\begin{equation}\label{eq:cUdelta}
U_1=U\,\mathbf 1_{\{|k|\ge\delta\}},\qquad U_2=(U-\overline U)\,\mathbf 1_{\{|k|<\delta\}},\qquad U_\delta=\mathcal GU_1+\mathcal GU_2 ,
\end{equation}
where $\mathcal GU_2$ is defined by \eqref{eq:cosh} with $\cosh-1$ in place of $\cosh$. (If $\mathcal A_R(U)$ is finite, then by the Cauchy--Schwarz inequality $U$ is integrable over $\{|k|\ge r\}$ for each $r>0$. So $\overline U$ exists for almost all $c$ and $|k|$. Near $k=0$ $U$ need not be integrable, and we do not use the convolution of $\overline U$.) \emph{A function that depends only on $c$ and $|k|$ does not change under the rotation, and so $\overline U$ contributes nothing to the integral of $U\,(\Phi^R-\Phi)$.} In the following proposition we see that these integrals converge.
\begin{proposition}[One rotation]\label{prop:one}
Let $0<a\le4$, $R\in SO(3)$ and $0<\delta\le1$. Let $F\ge0$ be a function on $\R^3\times\R^3$ that is even in $k$, with $\iint(1+|k|^2)F\dd c\dd k<\infty$, and let $F_\delta=\mathcal GF$.
\begin{itemize}
\item[(a)] $D_R(F_\delta)\le C\,D_R(F)$.
\item[(b)] $D_R(F_\delta)\le C\,\delta^{-a-2}\,\psi_R^2\iint(1+|k|^2)\,F\dd c\dd k$.
\item[(c)] If $U$ is even in $k$ and $\mathcal A_R(U)<\infty$, then $\displaystyle\iint\frac{U_\delta^2}{w_R\,\Lambda(F_\delta,F_\delta^R)}\dd c\dd k\le C\,\mathcal A_R(U)$.
\end{itemize}
\end{proposition}
\emph{The constant $C$ depends neither on $\delta$ nor on $R$ nor on $F$.} The rate of the collisions with a small $|k|$ can be infinite, but it does not occur here.
\begin{proof}
We use $C_b^{-1}|k|^{-a}\le w_R\le C_b|k|^{-a}$. Let
\[
N(c)=\iint p(c-c')\,\mathrm e^{-|k'|^2/4\delta^2}F(c',k')\dd c'\dd k' .
\]
By \eqref{eq:cosh}, and since the rotation does not change $N$, both $F_\delta$ and $F_\delta^R$ are at least $q(k)N(c)$. We may suppose that $F$ is not zero. Then $N(c)>0$ for all $c$.

(a) \emph{The part $|k|\ge\delta$.} By Jensen's inequality $j(F_\delta,F_\delta^R)\le\mathcal G\,j(F,F^R)$. So this part of $D_R(F_\delta)$ is at most the integral of $j(F,F^R)$ times the convolution of $C\,|k|^{-a}\mathbf 1_{\{|k|\ge\delta\}}$ with $q$. At the point $k'$ this convolution is at most $C\,|k'|^{-a}$. For $|k'|\le2\delta$ this is clear, because it is at most $C\,\delta^{-a}$. For $|k'|>2\delta$ the $|k|\ge\frac12|k'|$ contribute at most $C\,|k'|^{-a}$, and the other ones at most $C\,\delta^{-a}\,\mathrm e^{-|k'|^2/32\delta^2}\le C\,|k'|^{-a}$.

\emph{The part $|k|<\delta$.} The mean of $F-F^R$ over almost every sphere $|k'|=\mathrm{const}$ is zero. Since $\cosh z-1\le\frac12z^2\mathrm e^{|z|}$, \eqref{eq:cosh} gives
\[
|F_\delta-F_\delta^R|\le C\,q(k)\,\frac{|k|^2}{\delta^2}\iint p(c-c')\,\frac{|k'|^2}{\delta^2}\,\mathrm e^{-|k'|^2/4\delta^2+|k'|/2\delta}\,|F-F^R|(c',k')\dd c'\dd k' .
\]
By \eqref{eq:cmean} $|F-F^R|^2=j(F,F^R)\,\Lambda(F,F^R)$ and $\Lambda(F,F^R)\le\frac12(F+F^R)$. So by the Cauchy--Schwarz inequality the square of the last integral is at most
\[
N(c)\iint p(c-c')\,W(k')\,j(F,F^R)(c',k')\dd c'\dd k',\qquad W(k')=\frac{|k'|^4}{\delta^4}\,\mathrm e^{-|k'|^2/4\delta^2+|k'|/\delta}.
\]
We divide by the lower bound $q(k)N(c)$ of $\Lambda(F_\delta,F_\delta^R)$ and see that $j(F_\delta,F_\delta^R)$ is at most $C\,q(k)\,\frac{|k|^4}{\delta^4}$ times the integral here. \emph{So the number $N(c)$, the mass at small distances, has cancelled.} We have $\int_{\{|k|<\delta\}}|k|^{4-a}\delta^{-4}q(k)\dd k\le C\,\delta^{-a}$, and $\delta^{-a}\,W(k')\le C\,|k'|^{-a}$, because $s^{4+a}\,\mathrm e^{-s^2/4+s}$ is bounded. This gives $C\,D_R(F)$.

(b) \emph{The part $|k|\ge\delta$.} There $w_R\le C\,\delta^{-a}$. By Jensen's inequality for the measure $F(c',k')\dd c'\dd k'$ the integral of $j(F_\delta,F_\delta^R)$ over all $c$ and $k$ is at most
\[
\iint F(c',k')\int j\bigl(q(k-k'),q(Rk-k')\bigr)\dd k\dd c'\dd k'=\iint F(c',k')\,\frac{|k'-R^{-1}k'|^2}{2\delta^2}\dd c'\dd k' .
\]
For, $q(Rk-k')=q(k-R^{-1}k')$, and the logarithm of the quotient is $\frac1{2\delta^2}\,k\cdot(k'-R^{-1}k')$. \emph{This is the symmetric relative entropy of two shifted Gaussians.} It is at most $\frac1{2\delta^2}\psi_R^2|k'|^2$.

\emph{The part $|k|<\delta$.} Now $F_\delta-F_\delta^R$ is given by \eqref{eq:cosh} with $\cosh\frac{k\cdot k'}{2\delta^2}-\cosh\frac{Rk\cdot k'}{2\delta^2}$. By the mean value theorem this is at most $C\,\psi_R\,\frac{|k|^2|k'|^2}{\delta^4}\,\mathrm e^{|k'|/2\delta}$. As in (a), with $F$ in place of $|F-F^R|$, the Cauchy--Schwarz inequality shows that $j(F_\delta,F_\delta^R)\le C\,\psi_R^2\,q(k)\,\frac{|k|^4}{\delta^4}$ times the integral of $p(c-c')\,W(k')\,F(c',k')$. Here $W\le C$. We integrate and get at most $C\,\psi_R^2\,\delta^{-a}\iint F$.

(c) \emph{The part $U_1$.} It is integrable, because $w_R\Lambda(F,F^R)$ is integrable over $\{|k|\ge\delta\}$. By Jensen's inequality $(\mathcal GU_1)^2/\Lambda(F_\delta,F_\delta^R)\le\mathcal G\bigl(U_1^2/\Lambda(F,F^R)\bigr)$. So its integral with the weight $w_R^{-1}\le C\,|k|^a$ is at most the integral of $U_1^2/\Lambda(F,F^R)$ times $C\,(|k|^a*q)(k')\le C\,(|k'|^a+\delta^a)\le C\,|k'|^a$, since $|k'|\ge\delta$ where $U_1\ne0$. This is at most $C\,\mathcal A_R(U)$.

\emph{The part $U_2$.} Let $N_<(c)$ and $A_<(c)$ be the integrals of $p(c-c')\,F(c',k')$ and of $p(c-c')\,\frac{U^2}{w_R\Lambda(F,F^R)}(c',k')$ over $\{|k'|<\delta\}$. If $N_<(c)=0$ for one $c$, then $F=0$ almost everywhere on $\{|k'|<\delta\}$, and so $U_2=0$. Let $N_<>0$. By \eqref{eq:cmean}, the Cauchy--Schwarz inequality and $a\le4$
\begin{equation}\label{eq:csecond}
\begin{split}
\Bigl(\iint_{\{|k'|<\delta\}}p(c-c')\,|k'|^2\,|U|\dd c'\dd k'\Bigr)^2&\le A_<(c)\iint_{\{|k'|<\delta\}}p(c-c')\,|k'|^4\,w_R\,\Lambda(F,F^R)\dd c'\dd k'\\
&\le C\,\delta^{4-a}\,A_<(c)\,N_<(c).
\end{split}
\end{equation}
The same is true for $U_2$ in place of $U$, because $|k'|^2$ is constant on spheres. So the integral that defines $\mathcal GU_2$ converges, and with $\cosh z-1\le\frac12z^2\mathrm e^{|z|}$
\[
|\mathcal GU_2|\le C\,q(k)\,\frac{|k|^2}{\delta^4}\,\mathrm e^{|k|/2\delta}\,\bigl(\delta^{4-a}\,A_<(c)\,N_<(c)\bigr)^{1/2}.
\]
On the other hand $F_\delta$ and $F_\delta^R$ are at least $\mathrm e^{-1/4}q(k)N_<(c)$, and so is $\Lambda(F_\delta,F_\delta^R)$. \emph{Again $N_<$ cancels,} and we get
\[
\iint\frac{(\mathcal GU_2)^2}{w_R\,\Lambda(F_\delta,F_\delta^R)}\dd c\dd k\le C\,\delta^{4-a}\int|k|^a\,q(k)\,\frac{|k|^4}{\delta^8}\,\mathrm e^{|k|/\delta}\dd k\int A_<(c)\dd c\le C\,\mathcal A_R(U),
\]
because the integral over $k$ is $C\,\delta^{a-4}$.
\end{proof}

\subsection{The entropy of the regularized curve}
\begin{lemma}\label{lem:cfixed}
Let $(f,V)$ be a curve and $0<\delta\le1$. For $0\le s<t\le T$
\begin{equation}\label{eq:cfixed}
H(f_\delta(t))-H(f_\delta(s))=\frac14\int_s^t\!\int\!\iint U_\delta\,\log\frac{F_\delta^R}{F_\delta}\dd c\dd k\,\nu(\dd R)\dd\tau,
\end{equation}
and the integral over $c$ and $k$ converges absolutely for almost all $\tau$ and $R$.
\end{lemma}
\begin{proof}
The mass of $f(t)$ is constant. If it is zero, there is nothing to prove, and otherwise $f_\delta>0$. Let $m_0(v)=(1+|v|^2)^{-5}$, $0<\eta\le1$ and $f^\eta=g_\delta*(f+\eta\,m_0)=f_\delta+\eta\,g_\delta*m_0$. This function is positive, bounded by $C_\delta$, and at least $c_\delta\,\eta\,(1+|v|^2)^{-5}$. So $|\log f^\eta|\le C\,(1+\log(1+|v|^2))$, where $C$ depends on $\delta$ and $\eta$, but not on $t$. The function $\varphi=g_\delta*\log f^\eta$ and its derivatives have a bound of the same kind.

\emph{The derivative in time.} We use \eqref{eq:continuity} for the test functions $u\mapsto g_\delta(v-u)$. So $f_\delta(t,v)-f_\delta(s,v)$ is the integral over $[s,t]$ of a function $Z(\tau,v)$. Let $\ell(v)=1+\log(1+|v|^2)$. We have $\int\ell(v)\,|\nabla^ig_\delta(v-u)|\dd v\le C_\delta\,\ell(u)$ for $i=1,2$. So we can write the differences of the values of $g_\delta(v-\cdot)$ as integrals of derivatives along the arc, as in \eqref{eq:arc}, and integrate first over $v$ with the weight $\ell(v)$. This gives at most $C_\delta\,\theta\,\min\{|k|^2,|k|\}\,(1+\log(1+|c|^2+|k|^2))$, and by \eqref{eq:cabs} $|Z|\,\ell$ is integrable over $[0,T]\times\R^3$. Let $\Theta(r)=r\log r-r$ and
\[
\mathcal E^\eta(t)=\int\bigl(\Theta(f^\eta(t))-\Theta(\eta\,g_\delta*m_0)\bigr)\dd v .
\]
For almost every $v$ the function $f^\eta(\cdot,v)$ is absolutely continuous, and so
\[
\mathcal E^\eta(t)-\mathcal E^\eta(s)=\int_s^t\!\int\log f^\eta\;Z\dd v\dd\tau=\frac14\int_s^t\!\int\!\iint U\,(\Phi^R-\Phi)\dd c\dd k\,\nu(\dd R)\dd\tau,
\]
where $\Phi(c,k)=\varphi(c+\frac k2)+\varphi(c-\frac k2)$. This is $\mathcal GL^\eta$ with $L^\eta=\log F^\eta$ and $F^\eta(c,k)=f^\eta(c+\frac k2)f^\eta(c-\frac k2)$.

\emph{We show $\iint U(\Phi^R-\Phi)\dd c\dd k=\iint U_\delta\,(L^{\eta,R}-L^\eta)\dd c\dd k$ for almost all $\tau$ and $R$.} By \eqref{eq:cabs} the left side converges absolutely. For $|k|<\delta$ the function $|\Phi^R-\Phi|$ has the majorant $C\,|k|^2\,(1+\log(1+|c|^2))$, which depends only on $c$ and $|k|$. The integral of this majorant times $|\overline U|$ is at most the one with $|U|$, and so it is finite, and $\overline U$ contributes zero. So we can replace $U$ by $U_1+U_2$. For $U_1$ we use Fubini's theorem: by the Cauchy--Schwarz inequality the integral of $|U_1|\,(1+\log(1+|c|^2+|k|^2))$ is finite, because $w_R$ is bounded on $\{|k|\ge\delta\}$, and $|L^\eta|$ and $\mathcal G|L^\eta|$ are at most $C\,(1+\log(1+|c|^2+|k|^2))$. For $U_2$ let $\Phi_0(c',k')$ be the integral of $p(c-c')\,q(k)\,\mathrm e^{-|k'|^2/4\delta^2}\,L^\eta(c,k)$ over $c$ and $k$. It depends only on $c'$ and $|k'|$, and it is the same for $L^{\eta,R}$. By \eqref{eq:cosh} $\Phi-\Phi_0$ and $\Phi^R-\Phi_0$ are the integrals with $\cosh-1$, so that they are at most $C\,|k'|^2(1+\log(1+|c'|^2))$ for $|k'|<\delta$. Hence Fubini's theorem can be used for $U_2\,(\Phi-\Phi_0)$ and $U_2\,(\Phi^R-\Phi_0)$, and we take the difference. So
\begin{equation}\label{eq:ceta}
\mathcal E^\eta(t)-\mathcal E^\eta(s)=\frac14\int_s^t\!\int\!\iint U_\delta\,(L^{\eta,R}-L^\eta)\dd c\dd k\,\nu(\dd R)\dd\tau .
\end{equation}

\emph{The limit $\eta\to0$.} We have $F^\eta\ge F_\delta$, and $F^\eta=\mathcal GF_0^\eta$, where $F_0^\eta$ belongs to $f+\eta\,m_0$. Since $\Lambda$ does not decrease in its variables, \eqref{eq:cmean} and Proposition~\ref{prop:one}(b) give
\[
\iint w_R\,\Lambda(F_\delta,F_\delta^R)\,\bigl|L^{\eta,R}-L^\eta\bigr|^2\dd c\dd k\le D_R(F^\eta)\le C_\delta\,\psi_R^2
\]
for all $\eta$, $\tau$ and $R$. So the functions $(w_R\Lambda(F_\delta,F_\delta^R))^{1/2}(L^{\eta,R}-L^\eta)$ are bounded in $L^2$. They converge at each point, and so they converge weakly in $L^2$. By Proposition~\ref{prop:one}(c) $U_\delta\,(w_R\Lambda(F_\delta,F_\delta^R))^{-1/2}$ is in $L^2$ for almost all $\tau$ and $R$. So the integral over $c$ and $k$ in \eqref{eq:ceta} converges to the one in \eqref{eq:cfixed}. It is at most $C_\delta\,\psi_R\,\mathcal A_R(U)^{1/2}$, and the integral of this over $\nu(\dd R)\dd\tau$ is at most $C_\delta\int_0^T\mathcal A(f,V)^{1/2}\dd\tau$, because $\int\psi_R^2\,\nu(\dd R)$ is finite. So dominated convergence gives the right side of \eqref{eq:cfixed}. On the left side $\Theta(x+y)-\Theta(y)=\int_0^x\log(y+r)\dd r$ is between $\Theta(x)$ and $x\log(x+y)$. So the integrand of $\mathcal E^\eta(t)$ has the integrable majorant $|\Theta(f_\delta)|+C_\delta f_\delta$, and $\mathcal E^\eta(t)\to\int\Theta(f_\delta(t))\dd v$. The mass is constant, and so this is \eqref{eq:cfixed}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:chain}}
Let $J_\delta(\tau,R)$ be the integral over $c$ and $k$ in \eqref{eq:cfixed}. By \eqref{eq:cmean}, the Cauchy--Schwarz inequality and Proposition~\ref{prop:one}(a),(c)
\begin{equation}\label{eq:cmain}
|J_\delta(\tau,R)|\le C\,\bigl(\mathcal A_R(U)\,D_R(F)\bigr)^{1/2}\qquad\text{for all }0<\delta\le1 .
\end{equation}
By \eqref{eq:crot} and \eqref{eq:cU} the integral of the right side over $\nu(\dd R)$ is at most $C\,(\mathcal A(f,V)\,D(f))^{1/2}$, and this is integrable over $[0,T]$. \emph{So we have a majorant that does not depend on $\delta$, and only the limit $\delta\to0$ for fixed $\tau$ and $R$ is left.} (At the times $\tau$ with $\mathcal A(f,V)=0$ we have $V=0$, and both sides of the following formula are zero. At almost all other times $D(f)$ is finite.) We suppose $\mathcal A_R(U)<\infty$ and $D_R(F)<\infty$ and show
\begin{equation}\label{eq:climit}
J_\delta(\tau,R)\to J(\tau,R)=\iint U\,\log\frac{F^R}F\dd c\dd k\qquad\text{for }\delta\to0 .
\end{equation}
Let $r>0$. The map $U\mapsto U_\delta$ is linear. The function $U\,\mathbf 1_{\{|k|<r\}}$ contributes to $J_\delta$ and to $J$ at most $C\,(\mathcal A_R(U\,\mathbf 1_{\{|k|<r\}})\,D_R(F))^{1/2}$ by \eqref{eq:cmain}, and this tends to zero for $r\to0$, uniformly in $\delta$. So it is enough to prove \eqref{eq:climit} for $U$ with $U=0$ for $|k|<r$. Let $\delta<r$. Then $U_\delta=\mathcal GU$. We write $w=w_R$, $\Lambda=\Lambda(F,F^R)$ and $\Lambda_\delta=\Lambda(F_\delta,F_\delta^R)$.

\emph{The first factor.} $U$ and $F$ are integrable. So for almost all $(c,k)$ with $\Lambda>0$ we have $\mathcal GU\,(w\Lambda_\delta)^{-1/2}\to U\,(w\Lambda)^{-1/2}$. As in the proof of Proposition~\ref{prop:one}(c)
\[
\iint\frac{(\mathcal GU)^2}{w\,\Lambda_\delta}\dd c\dd k\le\iint(q*w^{-1})\,\frac{U^2}\Lambda\dd c\dd k\ \longrightarrow\ \iint\frac{U^2}{w\,\Lambda}\dd c\dd k,
\]
by dominated convergence, because $q*w^{-1}\le C\,|k|^a$ for $|k|\ge r$, and $q*w^{-1}\to w^{-1}$ almost everywhere. With Fatou's lemma it follows that the norms in $L^2(\{\Lambda>0\})$ converge to the norm of the limit, and that the norms in $L^2(\{\Lambda=0\})$ tend to zero. \emph{So the first factor converges strongly in $L^2$.}

\emph{The second factor} $(w\Lambda_\delta)^{1/2}\log(F_\delta^R/F_\delta)$ is bounded in $L^2$ by Proposition~\ref{prop:one}(a), because its square is $w\,j(F_\delta,F_\delta^R)$. On $\{\Lambda>0\}$ it converges almost everywhere to $(w\Lambda)^{1/2}\log(F^R/F)$. So it converges weakly there. This proves \eqref{eq:climit}.

\emph{The end.} By dominated convergence the right side of \eqref{eq:cfixed} tends to the integral of $\frac14J$. On the left side $H(f_\delta(t))\to H(f(t))\in(-\infty,\infty]$ for each $t$: by Jensen's inequality $H(f_\delta)\le H(f)$, and by Fatou's lemma $\liminf H(f_\delta)\ge H(f)$, because $f_\delta\to f$ in $L^1$ and the energies are bounded. (The negative part of $f_\delta\log f_\delta$ is small at large velocities, uniformly in $\delta$, because $x\log\frac1x\le x\,|v|+C\,\mathrm e^{-|v|/2}$ for $0<x\le1$.) So if $H(f(t))$ is finite for one $t$, then it is finite for all $t$, and the theorem is proved.\qed

\subsection{The H-theorem with equality, and the curves of maximal slope}\label{sec:slope}
\begin{proof}[Proof of Theorem~\ref{thm:main}(a)]
Let $f$ be an $H$-solution (Definition~\ref{def:Hsol}), and let $V=B\,(F-F')$. Then the weak equation is \eqref{eq:continuity}, and $\mathcal A(f,V)=D(f)$ by \eqref{eq:cmean}. (Since $D(f)$ is finite, $F=F'=0$ almost everywhere where $B\ne0=\Lambda(F,F')$.) So $(f,V)$ is a curve with $\int_0^T(\mathcal A(f,V)\,D(f))^{1/2}\dd t=\int_0^TD(f)\dd t<\infty$, and Theorem~\ref{thm:chain} can be used. We have $V\log\frac{F'}F=-B\,j(F,F')$, and this is the claim.
\end{proof}
\begin{theorem}[Curves of maximal slope]\label{thm:slope}
Let $0<a\le4$, and let $(f,V)$ be a curve for which $H(f(0))$ is finite. Then
\[
H(f(T))-H(f(0))+\frac12\int_0^TD(f)\dd t+\frac12\int_0^T\mathcal A(f,V)\dd t\ge0 .
\]
Equality holds if and only if $\int_0^TD(f)\dd t$ is finite and $V=B\,(F-F')$ almost everywhere, that is, if and only if $f$ is an $H$-solution of the Boltzmann equation and $V$ is its current.
\end{theorem}
\begin{proof}
If one of the two integrals is infinite, then the left side is $+\infty$, because $H(f(T))>-\infty$. So let both be finite. By \eqref{eq:cmean}
\[
V\,\log\frac F{F'}\le\frac{V^2}{2\,B\,\Lambda(F,F')}+\frac12\,B\,\Lambda(F,F')\,\log^2\frac F{F'}=\frac{V^2}{2\,B\,\Lambda(F,F')}+\frac12\,B\,j(F,F'),
\]
with equality if and only if $V=B\,\Lambda(F,F')\log\frac F{F'}=B\,(F-F')$. We integrate and use Theorem~\ref{thm:chain}. Where $B\,\Lambda(F,F')=0$, we have $V=0$ almost everywhere, because the action is finite. If there $B>0$, then also $F=F'=0$ almost everywhere, because $D(f)$ is finite. So $V=B\,(F-F')$ is true there. If equality holds, then $f$ satisfies \eqref{eq:continuity} with $V=B\,(F-F')$. The other direction is Theorem~\ref{thm:main}, because $\mathcal A(f,V)=D(f)$ for this $V$.
\end{proof}
\emph{In words:} the $H$-solutions are exactly the curves along which the entropy decreases as fast as the action allows. Erbar proved this for kernels without the singularity at $v=w$ \cite{Er}.

\subsection{The distance}\label{sec:metric}
We show now that Theorem~\ref{thm:slope} is a statement on a metric space. Let $E>0$, and let $\mathcal P_E$ be the set of all $f\in L^1(\R^3)$ with $f\ge0$, $\int f\dd v=1$ and $\int|v|^2f\dd v\le E$. For $f_0,f_1\in\mathcal P_E$ let
\[
d(f_0,f_1)=\inf\int_0^1\mathcal A(f,V)^{1/2}\dd t\in[0,\infty],
\]
where the infimum is over all curves $(f,V)$ on $[0,1]$ (Definition~\ref{def:curve}) with $f(0)=f_0$, $f(1)=f_1$ and $f(t)\in\mathcal P_E$ for all $t$. By \eqref{eq:arc} and \eqref{eq:cabs} for $\varphi\in C_c^\infty(\R^3)$
\begin{equation}\label{eq:mweak}
\Bigl|\int\varphi\,(f_1-f_0)\dd v\Bigr|\le C_E\,\sup\bigl(|\nabla\varphi|+|\nabla^2\varphi|\bigr)\,d(f_0,f_1),
\end{equation}
where $C_E$ depends on $E$, $a$, $C_b$ and $\int b_0\,\theta^2\dd\sigma$. We can reverse the time and join two curves. So $d$ is a distance, which can be infinite. A function $f:[0,T]\to\mathcal P_E$ is \emph{absolutely continuous} if $d(f(s),f(t))\le\int_s^tm\dd\tau$ for all $s<t$ with some $m\in L^1(0,T)$. Then its \emph{speed} $|\dot f|(t)=\lim_{h\to0}\frac1{|h|}d(f(t+h),f(t))$ exists for almost all $t$, and it is the smallest such $m$ \cite[Theorem~1.1.2]{AGS}. (The space there is complete, but the proof uses only the distances between the points of the curve, and these are finite.)
\begin{proposition}[The speed]\label{prop:speed}
Let $0<a\le4$.
\begin{itemize}
\item[(a)] If $(f,V)$ is a curve on $[0,T]$ with values in $\mathcal P_E$, then $f$ is absolutely continuous, and $|\dot f|^2\le\mathcal A(f,V)$ for almost all $t$.
\item[(b)] If $f:[0,T]\to\mathcal P_E$ is absolutely continuous and $\int_0^T|\dot f|^2\dd t<\infty$, then there is a current $V$ such that $(f,V)$ is a curve and $|\dot f|^2=\mathcal A(f,V)$ for almost all $t$.
\end{itemize}
\end{proposition}
Erbar proved this for probability measures in place of functions, if the integral of the kernel over the angles, in the coordinates that are used there, is at most $C\,(1+|k|^2)^{\gamma/2}$, and if the kernel has the usual symmetries and is continuous in $k$ for almost all angles \cite[Assumption~A.1 and Proposition~A.9]{Er}. \emph{For the singular kernels we have to exclude that currents are lost at $k=0$ or at $\theta=0$ in a weak limit.}
\begin{proof}
(a) We have $d(f(s),f(t))\le\int_s^t\mathcal A(f,V)^{1/2}\dd\tau$, because $\int\mathcal A^{1/2}\dd t$ does not change under a change of the time parameter.

(b) \emph{Nearly minimal paths.} Let $n\ge1$, $h=\frac Tn$ and $t_i=ih$. For each $i<n$ we choose a curve from $f(t_i)$ to $f(t_{i+1})$ in $\mathcal P_E$ for which $\int\mathcal A^{1/2}$ is smaller than $d(f(t_i),f(t_{i+1}))+n^{-2}$. We choose the time parameter in $[t_i,t_{i+1}]$, up to a constant factor as $\int(\mathcal A^{1/2}+\epsilon)\dd t$ with a small $\epsilon>0$, in such a way that $\mathcal A^{1/2}$ is at most $\frac1h\bigl(d(f(t_i),f(t_{i+1}))+n^{-2}\bigr)$ at almost all times. Together this is a curve $(f_n,V_n)$ on $[0,T]$. Since $d(f(t_i),f(t_{i+1}))^2\le h\int_{t_i}^{t_{i+1}}|\dot f|^2\dd t$, Minkowski's inequality gives
\begin{equation}\label{eq:mspeed}
\Bigl(\int_0^T\mathcal A(f_n,V_n)\dd t\Bigr)^{1/2}\le\Bigl(\int_0^T|\dot f|^2\dd t\Bigr)^{1/2}+n^{-1}\,T^{-1/2} .
\end{equation}

\emph{The limit of $f_n$.} By \eqref{eq:mweak}, on each of the intervals and with $f_n(t_i)=f(t_i)$, we have
\[
\sup_{0\le t\le T}\Bigl|\int\varphi\,(f_n(t)-f(t))\dd v\Bigr|\le\epsilon_n\sup\bigl(|\nabla\varphi|+|\nabla^2\varphi|\bigr),\qquad\epsilon_n\to0,
\]
for all $\varphi\in C_c^\infty(\R^3)$. Since the energies are at most $E$, it follows that $f_n(t)\dd v\to f(t)\dd v$ weakly for each $t$, and so $F_n(t)\dd c\dd k\to F(t)\dd c\dd k$ weakly. We need also
\begin{equation}\label{eq:mconc}
\lim_{r\to0}\,\limsup_{n\to\infty}\,\sup_{0\le t\le T}\iint_{\{|k|<r\}}F_n\dd c\dd k=0 .
\end{equation}
The integral is at most $\sup_v\int_{\{|u-v|<r\}}f_n(t,u)\dd u$. We use the last estimate for the functions $\varphi(u)=\chi(\frac{u-v}r)$, $v\in\R^3$, where $\chi$ is a cut-off function with $\chi(u)=1$ for $|u|\le1$ and $\chi(u)=0$ for $|u|\ge2$. The supremum on the right side is at most $C\,r^{-2}$ for $r\le1$, for all $v$. So it is enough to show that $\int_{\{|u-v|<2r\}}f(t,u)\dd u$ tends to zero for $r\to0$, uniformly in $v$ and $t$. If this were false, then there would be $r_i\to0$, $t_i\to t$ and $v_i$ for which this integral is at least a constant $\kappa>0$. The $v_i$ are bounded, because the energies are bounded, and so we may suppose $v_i\to v$. Since $f(t)\dd v$ is weakly continuous in $t$, each closed ball about $v$ would have at least the mass $\kappa$ for $f(t)$. This is impossible for a function in $L^1$.

\emph{The limit of the currents.} For $j\ge1$ let $\Omega_j$ be the set of all $(c,k,\sigma)$ with $|c|<j$, $\frac1j<|k|<j$ and $\theta>\frac1j$. There $B$ is bounded, because $b_0$ does not increase. By \eqref{eq:cmean} and the Cauchy--Schwarz inequality the integral of $|V_n|$ over $[0,T]\times\Omega_j$ is bounded in $n$. So for a subsequence the measures $V_n\dd\sigma\dd c\dd k\dd t$ converge weakly on each $[0,T]\times\Omega_j$ to a measure $\mathcal V$. The measures $BF_n\dd\sigma\dd c\dd k\dd t$ converge weakly there to $BF\dd\sigma\dd c\dd k\dd t$. For, if $\zeta$ is continuous with a compact support in $\Omega_j$, then $\int b(\theta)\,\zeta(c,k,\sigma)\dd\sigma$ is a continuous function of $(c,k)$. (If $k_n\to k$, then we turn $\sigma$ by rotations that tend to $1$ and take the direction of $k$ to the one of $k_n$. They do not change $\theta$, and so $b$ need not be continuous.) By the exchange of $k$ and $|k|\sigma$ the same is true for $BF_n'$. The function $\frac{z^2}{\Lambda(x,y)}$ is convex, lower semicontinuous and homogeneous of degree one, and $B\,\Lambda(F_n,F_n')=\Lambda(BF_n,BF_n')$. Such a functional of measures is lower semicontinuous under weak convergence (Reshetnyak, see \cite[Theorem~2.38]{AFP}). Since the limit is finite, $\mathcal V$ has no part that is singular with respect to the measure with the density $BF+BF'$. So $\mathcal V=V\dd\sigma\dd c\dd k\dd t$ with a function $V$, and with $j\to\infty$ and \eqref{eq:mspeed}
\begin{equation}\label{eq:mlsc}
\int_0^T\mathcal A(f,V)\dd t\le\liminf_{n\to\infty}\int_0^T\mathcal A(f_n,V_n)\dd t\le\int_0^T|\dot f|^2\dd t .
\end{equation}

\emph{The equation.} Let $\varphi\in C_c^\infty(\R^3)$ with $\varphi(v)=0$ for $|v|\ge R$. We show that \eqref{eq:continuity} for $(f_n,V_n)$ has the limit \eqref{eq:continuity} for $(f,V)$. Let $\zeta_j$ be a continuous function of $(c,k,\sigma)$ with values in $[0,1]$, $\zeta_j=1$ on $\Omega_j$, and with a compact support in $\Omega_{2j}$, that does not change if we exchange $k$ and $|k|\sigma$. We multiply the integrand by $1=\zeta_j+(1-\zeta_j)$. The part with $\zeta_j$ converges by the last step. (The integral of $|V_n|$ over $\Omega_{2j}$ and over a short interval of times is uniformly small, by the Cauchy--Schwarz inequality. So we can use the interval $[s,t]$.) For the part with $1-\zeta_j$ let $j\ge2R$. If $|k|<j$ and $|c|\ge j$, then $\Phi=\Phi'=0$. So by \eqref{eq:arc} and the Cauchy--Schwarz inequality, as in \eqref{eq:cabs}, this part is at most
\[
C_\varphi\Bigl(\int_0^T\mathcal A(f_n,V_n)\dd t\Bigr)^{1/2}\Bigl(\sup_{0\le t\le T}\iint_{\{|k|\le1/j\}}F_n\dd c\dd k+j^{-a}+\int_{\{\theta\le1/j\}}b_0\,\theta^2\dd\sigma\Bigr)^{1/2},
\]
where $C_\varphi$ depends also on $E$ and $T$.
\emph{Here we used $a\le4$ for small $|k|$ and $a>0$ for large $|k|$.} By \eqref{eq:mconc} this tends to zero for $j\to\infty$, uniformly in all large $n$. The same is true for $(f,V)$. Hence $(f,V)$ is a curve. By (a) $|\dot f|^2\le\mathcal A(f,V)$ for almost all $t$, and with \eqref{eq:mlsc} we get equality for almost all $t$.
\end{proof}
\begin{theorem}[Curves of maximal slope in the metric sense]\label{thm:metric}
Let $0<a\le4$, and let $f:[0,T]\to\mathcal P_E$ with $H(f(0))<\infty$.
\begin{itemize}
\item[(a)] If $f$ is absolutely continuous, then $|H(f(t))-H(f(s))|\le\int_s^tD(f)^{1/2}\,|\dot f|\dd\tau$ for all $0\le s<t\le T$ for which the right side is finite and $H(f(s))$ or $H(f(t))$ is finite. In this sense $D^{1/2}$ is a strong upper gradient of $H$. (We say nothing on an interval on which the right side is finite and $H$ is infinite at both ends.)
\item[(b)] The function $f$ is an $H$-solution of the Boltzmann equation if and only if it is a curve of maximal slope, that is, $f$ is absolutely continuous and
\begin{equation}\label{eq:mslope}
H(f(t))-H(f(s))+\frac12\int_s^tD(f)\dd\tau+\frac12\int_s^t|\dot f|^2\dd\tau\le0\qquad\text{for }0\le s<t\le T .
\end{equation}
In this case $|\dot f|^2=D(f)$ for almost all $t$.
\end{itemize}
\end{theorem}
\begin{proof}
(a) \emph{The function $D(f(t))$ is measurable:} by \eqref{eq:mweak} the map $t\mapsto f_\delta(t)\in L^1(\R^3)$ is continuous for each $\delta>0$, for $\delta\to0$ it converges to $f(t)$ in $L^1(\R^3)$ for each $t$, and $D$ is lower semicontinuous on $L^1(\R^3)$ by Fatou's lemma. We consider the interval $[s,t]$. We can reverse the time, and so we may suppose that $H(f(s))$ is finite. We take $\lambda(u)=\int_s^u(1+|\dot f|)\dd\tau$ as the new time. The inverse function of $\lambda$ is Lipschitz continuous, and so neither side changes. In the new time we have $|\dot f|\le1$. Now we take $V$ from Proposition~\ref{prop:speed}(b) and use Theorem~\ref{thm:chain} and the Cauchy--Schwarz inequality.

(b) If $f$ is an $H$-solution and $V=B\,(F-F')$, then $\mathcal A(f,V)=D(f)$, and $f$ is absolutely continuous with $|\dot f|^2\le D(f)$ by Proposition~\ref{prop:speed}(a). So \eqref{eq:mslope} follows from Theorem~\ref{thm:main}. Conversely let \eqref{eq:mslope} hold. Since $H(f(T))>-\infty$, both integrals over $[0,T]$ are finite. For the current $V$ of Proposition~\ref{prop:speed}(b) the left side in Theorem~\ref{thm:slope} is at most $0$. So there is equality, and $f$ is an $H$-solution with $V=B\,(F-F')$ and $|\dot f|^2=\mathcal A(f,V)=D(f)$.
\end{proof}
\emph{In words:} the homogeneous Boltzmann equation is the gradient flow of the entropy, in the sense of curves of maximal slope, for the distance $d$, also if the kernel has the singularity at $v=w$ and no angular cut-off. (The strong upper gradient here is $D^{1/2}$. We do not say that it is the descending slope of the entropy, which is defined with the distance alone.)

\section{The Landau equation}\label{sec:landau}
\emph{The collisions of the Landau equation are infinitely small rotations.} So the proof in Section~\ref{sec:chain} works for it, with the derivative along the rotations in place of $F^R-F$. Such cross products were used by Desvillettes \cite{De} for the entropy production and by Guillen and Silvestre \cite{GS} for the Fisher information. \emph{Duong and He \cite{DH} found that this derivative commutes with the convolution with a Gaussian,} and proved the chain rule in this way for kernels without the singularity at $v=w$. \emph{What we add is the estimate for small relative velocities, and with it the true power laws.} Let $0<a\le4$, that is, $\gamma=-a\in[-4,0)$. The Landau equation without a position is
\begin{equation}\label{eq:landau}
\partial_tf=\nabla\cdot\int_{\R^3}|v-w|^{2-a}\,\Pi(v-w)\,\bigl(f(w)\nabla f(v)-f(v)\nabla f(w)\bigr)\dd w,\qquad\Pi(k)=1-\frac{k\otimes k}{|k|^2} .
\end{equation}
For $a=3$ this is the case of the Coulomb force.

\subsection{Notation and results}
For a function $u(c,k)$ let $Xu=k\times\nabla_ku$. Its component $X_eu=e\cdot Xu$ for a unit vector $e$ is the derivative of $u(c,Rk)$ at $R=1$, if $R$ turns about the axis $e$. We have $(k\times y)\cdot(k\times z)=|k|^2\,\Pi(k)y\cdot z$. With $v=c+\frac k2$ and $w=c-\frac k2$ we have $\nabla_v-\nabla_w=2\nabla_k$. So for smooth and positive $f$ the entropy production is
\begin{equation}\label{eq:LD}
D_L(f)=\frac12\iint|k|^{2-a}\,\bigl|\Pi(k)(\nabla\log f(v)-\nabla\log f(w))\bigr|^2f(v)f(w)\dd v\dd w=2\iint|k|^{-a}\,\frac{|XF|^2}F\dd c\dd k .
\end{equation}
\emph{For general $f$ with finite mass and energy the last formula is the definition:} $D_L(f)$ is finite if the distribution $XF$ on $\{k\ne0\}$ is a function that vanishes almost everywhere where $F=0$, and if the integral is finite. (The quotient is $0$ where $XF=F=0$. The same number is $8\iint|k|^{-a}|X\sqrt F|^2$, as in \cite{Vi}.) Then
\begin{equation}\label{eq:LL1}
\Bigl(\iint|k|^{-a/2}\,|XF|\dd c\dd k\Bigr)^2\le\tfrac12\,D_L(f)\iint F\dd c\dd k .
\end{equation}
\emph{So $XF$ is integrable over each set $\{|k|<r\}$, and it is the derivative of $F$ in the sense of distributions on the whole space,} because $X$ commutes with the multiplication by functions of $|k|$, and we can cut off at $|k|=\epsilon$ and let $\epsilon\to0$. (For large $|k|$ the weight $|k|^{-a/2}$ does no harm, because below $XF$ is multiplied by a Gaussian in $k$.)

A \emph{curve} is now a pair $(f,V)$ with $f$ as in Definition~\ref{def:curve} and with a measurable function $V(t,c,k)\in\R^3$, for which $\int_0^T\mathcal A_L(f,V)^{1/2}\dd t<\infty$, where (with the quotient $0$ for $V=0$, and $\infty$ for $V\ne0=F$)
\begin{equation}\label{eq:LA}
\mathcal A_L(f,V)=2\iint|k|^a\,\frac{|V|^2}F\dd c\dd k,
\end{equation}
and for all $0\le s<t\le T$ and $\varphi\in C_c^\infty(\R^3)$
\begin{equation}\label{eq:Lcont}
\int\varphi f(t)\dd v-\int\varphi f(s)\dd v=2\int_s^t\!\iint V\cdot X\Phi\dd c\dd k\dd\tau,\qquad\Phi(c,k)=\varphi(c+\tfrac k2)+\varphi(c-\tfrac k2).
\end{equation}
For $V=-|k|^{-a}XF$ this is the weak form of \eqref{eq:landau}, and $\mathcal A_L(f,V)=D_L(f)$. Since $\nabla_k\Phi(c,0)=0$, we have
\begin{equation}\label{eq:Larc}
|X\Phi|\le|k|\,|\nabla_k\Phi|\le\min\{|k|^2,|k|\}\,\sup\bigl(|\nabla\varphi|+|\nabla^2\varphi|\bigr),
\end{equation}
and \eqref{eq:cabs} holds with $\mathcal A_L$ and without the factors with $\theta$. So \eqref{eq:Lcont} converges absolutely, and it is true for the same $\varphi\in C^2(\R^3)$ as \eqref{eq:continuity}.
\begin{theorem}[The chain rule and curves of maximal slope for the Landau equation]\label{thm:landauU}
Let $0<a\le4$.
\begin{itemize}
\item[(a)] Let $(f,V)$ be a curve in the sense of \eqref{eq:LA} and \eqref{eq:Lcont} with $\int_0^T(\mathcal A_L(f,V)\,D_L(f))^{1/2}\dd t<\infty$, where $0\cdot\infty=0$, and let $H(f(t))$ be finite for one $t\in[0,T]$. Then it is finite for all $t$, and for $0\le s<t\le T$
\[
H(f(t))-H(f(s))=2\int_s^t\!\iint V\cdot\frac{XF}F\dd c\dd k\dd\tau ,
\]
where the integral over $c$ and $k$ is zero at the times at which $\mathcal A_L(f,V)=0$. (At almost all other times $D_L(f)$ is finite, and so $XF$ is a function.)
\item[(b)] For each curve for which $H(f(0))$ is finite
\[
H(f(T))-H(f(0))+\frac12\int_0^TD_L(f)\dd t+\frac12\int_0^T\mathcal A_L(f,V)\dd t\ge0,
\]
with equality if and only if $\int_0^TD_L(f)\dd t$ is finite and $V=-|k|^{-a}XF$ almost everywhere, that is, if and only if $f$ is an $H$-solution of the Landau equation and $V$ is its current.
\end{itemize}
\end{theorem}
\emph{Part (a) for $V=-|k|^{-a}XF$ is Theorem~\ref{thm:main}(b),} because then the right side is $-\int_s^tD_L(f)\dd\tau$. So every $H$-solution of the Landau equation satisfies the H-theorem with equality and is a curve of maximal slope of the entropy, for all $-4\le\gamma<0$, without a hypothesis on moments or on norms in $L^p$, $p>1$. For $-3<\gamma\le0$ Carrillo, Delgadino, Desvillettes and Wu \cite{CDDW} proved such a theorem for solutions for which $(1+|v|^2)^{(2-\gamma)/2}f$ is bounded in time with values in $L^1\cap L^p$ with some $p>\frac3{3+\gamma}$ (for $\gamma=0$ in $L^1$). For kernels that are comparable to $(1+|v-w|^2)^{\gamma/2}|v-w|^2$ Duong and He \cite{DH} proved it without a hypothesis of this kind.

\emph{The distance.} For the Landau equation Theorem~\ref{thm:landauU} is also a statement on curves in a metric space. For densities with the mass $1$ and a bounded energy a distance $d_L$, which can be infinite, was constructed in \cite[Theorem~7]{CDDW} for all $-4\le\gamma\le0$. There a curve has a current $M(v,w)\in\R^3$ with the action $\frac12\iint|M|^2/F$. With $V=\frac12|k|^{-a/2}\,\frac k{|k|}\times M$ this is a curve in our sense, with $\mathcal A_L(f,V)\le\frac12\iint|M|^2/F$, and with equality if $M$ is orthogonal to $k$. Conversely each $V$ that is orthogonal to $k$ comes from $M=-2\,|k|^{a/2}\,\frac k{|k|}\times V$, and the part of $V$ in the direction of $k$ plays no role in \eqref{eq:Lcont}. (That the two forms of the gradient give the same metric is shown formally in \cite[Section~1.1]{DH}, for general kernels.) (Since the energy is bounded, the Cauchy--Schwarz inequality shows that $\int_0^T\iint(1+|v|+|w|)\,|M|\dd c\dd k\dd t$ is finite, as \cite[Definition~17]{CDDW} demands.) By \cite[Proposition~27]{CDDW} the metric derivative of a curve satisfies $|\dot f|^2\le\mathcal A_L(f,V)$ for each current $V$ of the curve, with equality for one of them. (For $\gamma=-4$ the product of $|k|^{-1}$ and $\nabla\varphi(v)-\nabla\varphi(w)$ is bounded, but it has no limit at $k=0$, and so the weak convergence of currents does not give the equation in the limit. If the limit $f(t)$ is a curve of densities, then the proof of Proposition~\ref{prop:speed}(b) closes this point. The nearly minimal curves may consist of measures that are not densities, as in \cite{CDDW}. But no mass of the measures $F$ gathers at $k=0$, as in \eqref{eq:mconc}, because there only the limit has to be a density. By the Cauchy--Schwarz inequality the pairs with $|k|<r$ contribute to the weak form at most
\[
C_\varphi\Bigl(\int_0^T\mathcal A_L\dd t\Bigr)^{1/2}\Bigl(\int_0^T\iint_{\{|k|<r\}}|k|^{4-a}\,F\dd c\dd k\dd t\Bigr)^{1/2},
\]
and this tends to zero for $r\to0$, uniformly for the nearly minimal curves, also for $a=4$. So no current is lost there. If $|\dot f|$ is only integrable in $t$, then we change the time as in the proof of Theorem~\ref{thm:metric}(a).) So by (a) and the Cauchy--Schwarz inequality
\[
|H(f(t))-H(f(s))|\le\int_s^t\bigl(D_L(f)\,\mathcal A_L(f,V)\bigr)^{1/2}\dd\tau=\int_s^tD_L(f)^{1/2}\,|\dot f|\dd\tau
\]
for the best $V$. \emph{This says that $D_L^{1/2}$ is a strong upper gradient of the entropy,} for curves of densities whose entropy is finite at one time. For an $H$-solution $|\dot f|^2\le D_L(f)$, and so with Theorem~\ref{thm:main}(b) it is a curve of maximal slope in the sense of \cite[Definition~5]{CDDW}. Conversely, if $f$ is such a curve and $H(f(0))$ is finite, then with the best $V$ there is equality in (b), and so $f$ is an $H$-solution.

\subsection{The estimate}
We fix a unit vector $e$ and write
\[
D_e(F)=\iint|k|^{-a}\,\frac{|X_eF|^2}F\dd c\dd k,\qquad\mathcal A_e(U)=\iint|k|^a\,\frac{U^2}F\dd c\dd k
\]
for functions $U(c,k)\in\R$. For an orthonormal basis $e_1,e_2,e_3$ we have $D_L(f)=2\sum_iD_{e_i}(F)$, and $\mathcal A_L(f,V)=2\sum_i\mathcal A_{e_i}(e_i\cdot V)$. As in Section~\ref{sec:chain} we may suppose that $V$ is even in $k$. The Gaussians $p(c)$ and $q(k)$ and the operator $\mathcal G$ are the ones in Section~\ref{sec:chain}. \emph{Since $q$ does not change under rotations, $X_e\mathcal Gu=\mathcal GX_eu$} \cite{DH}. For $U$ we use $U_1$, $U_2$ and $U_\delta=\mathcal GU_1+\mathcal GU_2$ from \eqref{eq:cUdelta}.
\begin{proposition}\label{prop:Lone}
Let $0<a\le4$ and $0<\delta\le1$, let $F$ be as in Proposition~\ref{prop:one}, and $F_\delta=\mathcal GF$. With constants $C$ that depend only on $a$
\begin{itemize}
\item[(a)] $D_e(F_\delta)\le C\,D_e(F)$,
\item[(b)] $D_e(F_\delta)\le C\,\delta^{-a-2}\iint(1+|k|^2)\,F\dd c\dd k$,
\item[(c)] $\displaystyle\iint|k|^a\,\frac{U_\delta^2}{F_\delta}\dd c\dd k\le C\,\mathcal A_e(U)$, if $U$ is even in $k$ and $\mathcal A_e(U)<\infty$.
\end{itemize}
\end{proposition}
\begin{proof}
The function $z^2/x$ is convex in $(z,x)$ and homogeneous of degree one. It takes the place of $z^2/\Lambda(x,y)$.

(a) For $|k|\ge\delta$ Jensen's inequality gives $|X_eF_\delta|^2/F_\delta\le\mathcal G(|X_eF|^2/F)$, and the convolution of $|k|^{-a}\mathbf 1_{\{|k|\ge\delta\}}$ with $q$ is at most $C\,|k'|^{-a}$, as before. Let $|k|<\delta$. The function $X_eF$ is even in $k$, and its integral over $k$ with a weight $\varrho(|k|)$ is zero, because it is a derivative along the rotations about $e$. So we can use \eqref{eq:cosh} with $\cosh-1$, and
\[
|X_eF_\delta|\le C\,q(k)\,\frac{|k|^2}{\delta^2}\iint p(c-c')\,\frac{|k'|^2}{\delta^2}\,\mathrm e^{-|k'|^2/4\delta^2+|k'|/2\delta}\,|X_eF|(c',k')\dd c'\dd k' .
\]
We write $|X_eF|=(|X_eF|^2/F)^{1/2}F^{1/2}$. By the Cauchy--Schwarz inequality the square of the last integral is at most $N(c)$ times the integral of $p(c-c')\,W(k')\,|X_eF|^2/F$. We divide by $F_\delta\ge q(k)N(c)$, and $N(c)$ cancels. The rest is as in the proof of Proposition~\ref{prop:one}(a).

(b) For $|k|\ge\delta$ the weight is at most $\delta^{-a}$, and Jensen's inequality for the measure $F(c',k')\dd c'\dd k'$ gives at most $\delta^{-a}$ times
\[
\iint F(c',k')\int\frac{|(e\times k)\cdot\nabla q(k-k')|^2}{q(k-k')}\dd k\dd c'\dd k'=\iint F(c',k')\,\frac{|e\times k'|^2}{2\delta^2}\dd c'\dd k' .
\]
For, $\nabla q(y)=-\frac y{2\delta^2}q(y)$, and with $y=k-k'$ we have $(e\times k)\cdot y=(e\times k')\cdot y$. For $|k|<\delta$ we apply $X_e$ to \eqref{eq:cosh}. The derivative of $\cosh\frac{k\cdot k'}{2\delta^2}$ is at most $\frac{|k|^2|k'|^2}{4\delta^4}\,\mathrm e^{|k'|/2\delta}$, because $|\sinh z|\le|z|\,\mathrm e^{|z|}$. So as in (a), with $F$ in place of $|X_eF|$, we get $|X_eF_\delta|^2/F_\delta\le C\,q(k)\,\frac{|k|^4}{\delta^4}$ times the integral of $p(c-c')\,W(k')\,F(c',k')$, and at most $C\,\delta^{-a}\iint F$ after the integration.

(c) \emph{The part $U_1$.} By Jensen's inequality $(\mathcal GU_1)^2/F_\delta\le\mathcal G(U_1^2/F)$, and $|k|^a*q\le C\,|k'|^a$ for $|k'|\ge\delta$. \emph{The part $U_2$.} In \eqref{eq:csecond} we use $|U|=(|k'|^aU^2/F)^{1/2}(|k'|^{-a}F)^{1/2}$. So with $N_<$ as before and with $A_<$ for the integrand $|k'|^aU^2/F$ the square of the integral of $p(c-c')\,|k'|^2|U|$ over $\{|k'|<\delta\}$ is at most $\delta^{4-a}A_<(c)N_<(c)$, since $a\le4$. The other steps do not change.
\end{proof}

\subsection{Proof of Theorems~\ref{thm:landauU} and~\ref{thm:main}(b)}
\emph{Step 1: the regularized curve.} As in Lemma~\ref{lem:cfixed} we may suppose that the mass is not zero, and so $f_\delta>0$. We show for $0<\delta\le1$ and $0\le s<t\le T$
\begin{equation}\label{eq:Lfixed}
H(f_\delta(t))-H(f_\delta(s))=2\sum_{i=1}^3\int_s^t\!\iint(V_i)_\delta\,\frac{X_{e_i}F_\delta}{F_\delta}\dd c\dd k\dd\tau,\qquad V_i=e_i\cdot V .
\end{equation}
Let $f^\eta$, $F^\eta$, $L^\eta=\log F^\eta$, $\mathcal E^\eta$ and $\varphi=g_\delta*\log f^\eta$ be as in the proof of Lemma~\ref{lem:cfixed}. As there, with \eqref{eq:Larc} in place of \eqref{eq:arc}, we get
\[
\mathcal E^\eta(t)-\mathcal E^\eta(s)=2\sum_i\int_s^t\!\iint V_i\,X_{e_i}\Phi\dd c\dd k\dd\tau,\qquad X_{e_i}\Phi=X_{e_i}\mathcal GL^\eta=\mathcal GX_{e_i}L^\eta .
\]
(The function $X_{e_i}L^\eta$ is smooth, and it grows at most like a power of $1+|c|+|k|$, because $f^\eta$ is at least $c_{\delta,\eta}(1+|v|^2)^{-5}$.) Let $e=e_i$ and $U=V_i$. For almost every $\tau$ we have $\mathcal A_e(U)<\infty$. \emph{We show $\iint U\,X_e\Phi=\iint U_\delta\,X_eL^\eta$.} For $|k|<\delta$ we may replace $U$ by $U-\overline U$, because the integral of $X_e\Phi$ over each sphere is zero. So the left side is the integral of $(U_1+U_2)\,\mathcal GX_eL^\eta$. For $|k'|<\delta$ we can write $(\mathcal GX_eL^\eta)(c',k')$ with $\cosh-1$ in place of $\cosh$ in \eqref{eq:cosh}, because $X_eL^\eta$ has the integral zero over each sphere too. Now we exchange the integrals. This is allowed: the proof of Proposition~\ref{prop:Lone}(c) also gives the bound with $|U_1|$ and $|U_2|$ under the integrals, so that by the Cauchy--Schwarz inequality and $F^\eta\ge F_\delta$ the integral of the absolute values is at most
\begin{equation}\label{eq:Labs}
C\,\mathcal A_e(U)^{1/2}\Bigl(\iint|k|^{-a}F_\delta\,|X_eL^\eta|^2\dd c\dd k\Bigr)^{1/2}\le C\,\mathcal A_e(U)^{1/2}D_e(F^\eta)^{1/2}\le C_\delta\,\mathcal A_e(U)^{1/2}.
\end{equation}
The last step is Proposition~\ref{prop:Lone}(b) for $f+\eta\,m_0$ in place of $f$, and $C_\delta$ does not depend on $\eta$ and $\tau$.

\emph{The limit $\eta\to0$.} By \eqref{eq:Labs} the functions $(|k|^{-a}F_\delta)^{1/2}X_eL^\eta$ are bounded in $L^2$. They converge at each point to $(|k|^{-a}F_\delta)^{1/2}X_eF_\delta/F_\delta$, because $f^\eta\to f_\delta>0$ together with the derivatives. So they converge weakly in $L^2$, and $U_\delta(|k|^{-a}F_\delta)^{-1/2}$ is in $L^2$ by Proposition~\ref{prop:Lone}(c). The majorant $C_\delta\,\mathcal A_e(U)^{1/2}$ is integrable in $\tau$. This gives the right side of \eqref{eq:Lfixed}, and the left side is as in Lemma~\ref{lem:cfixed}.

\emph{Step 2: the limit $\delta\to0$.} By Proposition~\ref{prop:Lone}(a),(c) and the Cauchy--Schwarz inequality
\begin{equation}\label{eq:Lmain}
\Bigl|\iint U_\delta\,\frac{X_eF_\delta}{F_\delta}\dd c\dd k\Bigr|\le C\,\bigl(\mathcal A_e(U)\,D_e(F)\bigr)^{1/2}\qquad\text{for all }0<\delta\le1,
\end{equation}
and this majorant is integrable in $\tau$. At the times with $\mathcal A_L(f,V)=0$ we have $V=0$, and there is nothing to prove. At almost all other times $D_L(f)$ is finite. So let $\tau$ be fixed, with $\mathcal A_e(U)<\infty$ and $D_e(F)<\infty$. As in the proof of Theorem~\ref{thm:chain} it is enough to consider $U$ with $U=0$ for $|k|<r$, and $\delta<r$. Then $U_\delta=\mathcal GU$, and
\[
\iint|k|^a\,\frac{(\mathcal GU)^2}{F_\delta}\dd c\dd k\le\iint(q*|k|^a)\,\frac{U^2}F\dd c\dd k\longrightarrow\iint|k|^a\,\frac{U^2}F\dd c\dd k .
\]
Since $\mathcal GU\,(|k|^{-a}F_\delta)^{-1/2}\to U\,(|k|^{-a}F)^{-1/2}$ almost everywhere on $\{F>0\}$, this factor converges strongly in $L^2$, and its norm over $\{F=0\}$ tends to zero. The other factor $(|k|^{-a}F_\delta)^{1/2}X_eF_\delta/F_\delta$ is bounded in $L^2$, and it converges almost everywhere on $\{F>0\}$ to $(|k|^{-a}F)^{1/2}X_eF/F$, because $X_eF_\delta=\mathcal GX_eF$ and $|k|^{-a/2}X_eF$ is integrable by \eqref{eq:LL1}. So it converges weakly there. Hence the integrals converge to $\iint U\,\frac{X_eF}F\dd c\dd k$. By dominated convergence and $H(f_\delta(t))\to H(f(t))$, as before, we get (a).

\emph{Step 3: $H$-solutions and slopes.} For $V=-|k|^{-a}XF$ we have $\mathcal A_L(f,V)=D_L(f)$, and (a) is Theorem~\ref{thm:main}(b). For (b) we may suppose that both integrals are finite, because otherwise the left side is $+\infty$. We use
\[
-2\,V\cdot\frac{XF}F\le|k|^a\,\frac{|V|^2}F+|k|^{-a}\,\frac{|XF|^2}F,
\]
with equality if and only if $V=-|k|^{-a}XF$. (Where $F=0$, both $V$ and $XF$ are zero almost everywhere.) We integrate and use (a).\qed

\emph{Remark.} The constants in Proposition~\ref{prop:one} do not depend on the angle of the rotation $R$, and Proposition~\ref{prop:Lone} is the same estimate with the derivative in place of the difference. \emph{So the estimate does not see whether the collisions are grazing.} For the limit from the Boltzmann equation to the Landau equation see Corollary~\ref{cor:grazing}.

\section{Consequences}\label{sec:cons}
We write $a=-\gamma$, and $\Phi(c,k)=\varphi(c+\frac k2)+\varphi(c-\frac k2)$ for a test function $\varphi$, as before. 

\subsection{The conservation laws}
\emph{In this subsection $b\ge0$ is any measurable function with $\int b\,\theta^2\dd\sigma<\infty$.} For $V=B\,(F-F')$ the estimate \eqref{eq:cabs} is true for all these $b$, with $b$ in place of $b_0$ and with a constant that depends only on $a$.

\emph{The mean over the directions.} Let $e=\frac k{|k|}$. For a fixed angle $\theta$ we have $|k|\sigma=Rk$, where $R$ is the rotation by the angle $\theta$ about a unit vector $\omega$ that is uniformly distributed on the circle orthogonal to $e$, and $e\times\sigma=\omega\sin\theta$. We write $\langle\cdot\rangle$ for the mean over $\omega$. For smooth $\Phi$ let
\begin{equation}\label{eq:gK}
K_b\Phi(c,k)=|k|^{-a}\int_{\Sph}b(\theta)\,\langle\Phi(c,|k|\sigma)-\Phi(c,k)\rangle\dd\sigma .
\end{equation}
The derivative of $\Phi(c,Rk)$ in $\theta$ at $\theta=0$ is $\omega\cdot X\Phi$, and its mean is zero. Since $\nabla_k\Phi(c,0)=0$, the second derivative is at most $C\,|k|^2\sup|\nabla^2\varphi|$. So
\begin{equation}\label{eq:gKbound}
|\Phi(c,|k|\sigma)-\Phi(c,k)|\le C\,\theta\,|k|^2\sup|\nabla^2\varphi|,\qquad|K_b\Phi|\le C\,|k|^{2-a}\,\sup|\nabla^2\varphi|\int b\,\theta^2\dd\sigma,
\end{equation}
and in the same way $|X\Phi|+|X\cdot X\Phi|\le C\,|k|^2\sup|\nabla^2\varphi|$. \emph{The weak form with $K_b$.} Let $D(f)<\infty$ and $\varphi\in C_c^\infty(\R^3)$, and let $\varrho(k)\ge0$ be a bounded radial function for which $\iint\varrho\,|k|^{2-a}F\dd c\dd k<\infty$. We exchange $k$ and $|k|\sigma$, first for $\theta>\eta$, and let $\eta\to0$. So
\begin{equation}\label{eq:gweak}
\frac14\iiint\varrho\,B\,(F-F')\,(\Phi'-\Phi)\dd\sigma\dd c\dd k=\frac12\iint\varrho\,F\,K_b\Phi\dd c\dd k .
\end{equation}
For the Landau equation $2\iint\varrho\,V\cdot X\Phi=\frac12\iint\varrho\,F\,K\Phi$ with $V=-|k|^{-a}XF$ and $K\Phi=4\,|k|^{-a}\,X\cdot X\Phi$.
\begin{corollary}[Conservation laws]\label{cor:cons}
Let $-4\le\gamma<0$. For each $H$-solution of the Boltzmann equation or of the Landau equation the mass, the momentum $\int vf\dd v$ and the energy $\int|v|^2f\dd v$ are constant.
\end{corollary}
\begin{proof}
Let $\varphi$ be one of the functions $1$, $v_i$, $|v|^2$, and let $\varphi_N(v)=\varphi(v)\,\chi(\frac vN)$ with $\chi\in C_c^\infty(\R^3)$ and $\chi=1$ near zero. The second derivatives of $\varphi_N$ have a bound that does not depend on $N$. At each point $(c,k,\sigma)$ we have $\Phi_N'-\Phi_N=0$ for large $N$, because $\varphi(v)+\varphi(w)$ does not change in a collision. In the same way $X\Phi_N\to0$, $K_b\Phi_N\to0$ and $K\Phi_N\to0$ at each point. (For $K_b$ we use dominated convergence with the majorant $C\,b\,\theta^2$.) \emph{For $2\le a\le4$} the right side of the weak form has the majorant $C\iiint B\,|F-F'|\,\theta\,|k|^2$, or $C\iint|k|^{2-a}|XF|$ for the Landau equation. By the Cauchy--Schwarz inequality this is at most $C\,\bigl(D(f)\iint|k|^{4-a}F\bigr)^{1/2}$, which is integrable in time, because $0\le4-a\le2$. \emph{For $0<a<2$} we use \eqref{eq:gweak} with $\varrho=1$ and the majorant $C\iint|k|^{2-a}F$. In both cases the right side tends to zero for $N\to\infty$, and the left side tends to $\int\varphi\,(f(t)-f(s))\dd v$.
\end{proof}
For the Boltzmann equation this is contained in \cite[Proposition~1.1]{CCL}, if the inequality \eqref{eq:Hineq} is known. \emph{With Theorem~\ref{thm:main} it follows that each $H$-solution for all times is a weak solution in the sense of \cite{CCL}.} The trend to equilibrium is the subject of Section~\ref{sec:equi}.

\subsection{Weak limits and the grazing limit}\label{sec:grazing}
\begin{corollary}[No entropy is lost in a weak limit]\label{cor:stability}
Let $f_n$ be $H$-solutions on $[0,T]$ for one kernel as in Theorem~\ref{thm:main}(a) or~(b), and let $D$ be its entropy production. Suppose that $f_n(0)\dd v\to f_0\dd v$ weakly, that the energies of the $f_n(0)$ are bounded, and that $H(f_n(0))\to H(f_0)<\infty$. Then there are a subsequence and an $H$-solution $f$ for the same kernel with $f(0)=f_0$ and
\begin{equation}\label{eq:gstrong}
\sup_{0\le t\le T}\Bigl(\|f_n(t)-f(t)\|_{L^1(\R^3)}+|H(f_n(t))-H(f(t))|\Bigr)\to0,\qquad\int_0^T|D(f_n)-D(f)|\dd t\to0 .
\end{equation}
If $f_n(t)\dd v$ converges weakly for each $t$, then we need no subsequence.
\end{corollary}
\begin{corollary}[No entropy is lost in the grazing limit]\label{cor:grazing}
Let $-4\le\gamma<0$, and let $b_n\ge0$ be measurable functions on $(0,\pi)$ with
\begin{equation}\label{eq:grazingU}
\int_{\Sph}b_n(\theta)\,\theta^2\dd\sigma\to16,\qquad\int_{\{\theta>\theta_0\}}b_n(\theta)\dd\sigma\to0\quad\text{for each }\theta_0>0\qquad(n\to\infty).
\end{equation}
Let $f_n$ be $H$-solutions of the Boltzmann equation on $[0,T]$ for the kernels $|v-w|^\gamma\,b_n(\theta)$, with the entropy productions $D_n$, that satisfy the inequality \eqref{eq:Hineq}. Suppose for $f_n(0)$ the same as in Corollary~\ref{cor:stability}. Then there are a subsequence and an $H$-solution $f$ of the Landau equation \eqref{eq:landau} with $f(0)=f_0$, for which \eqref{eq:gstrong} holds with $D_n(f_n)-D_L(f)$ in place of $D(f_n)-D(f)$.
\end{corollary}
\emph{In the second corollary $b_n$ need not satisfy \eqref{eq:bclass}.} If it does, with a constant that may depend on $n$, then \eqref{eq:Hineq} is no hypothesis, by Theorem~\ref{thm:main}. Solutions $f_n$ with $f_n(0)=f_0$ exist for all $f_0$ with finite mass, energy and entropy \cite[Proposition~1.2]{CCL}. An example for $\gamma=-3$ is $b_n=\frac{32}{\log n}\,\theta^{-4}\,\mathbf 1_{\{\theta>1/n\}}$, $n\ge2$, which has the singularity of Rutherford's cross section for the Coulomb force, cut off at the angle $\frac1n$.
\begin{proof}[Proof of both corollaries]
We write $D_n$ for the entropy production of the equation for $f_n$, and $D_*$ for the one of the equation in the limit. The constants $C$ do not depend on $n$ and $t$.

\emph{Bounds and compactness.} By Corollary~\ref{cor:cons} the energies of $f_n(t)$ are bounded. So $H(f_n(t))\ge-C$, and by Theorem~\ref{thm:main} or \eqref{eq:Hineq} $H(f_n(t))\le C$ and $\int_0^TD_n(f_n)\dd t\le C$. In particular the functions $f_n(t)$ are uniformly integrable, and
\begin{equation}\label{eq:gsmall}
\sup_{n,t}\iint_{\{|k|<r\}}F_n\dd c\dd k\le\sup_{n,t}\Bigl(\int f_n\dd v\;\sup_v\int_{\{|w-v|<r\}}f_n(w)\dd w\Bigr)\to0\qquad(r\to0).
\end{equation}
By \eqref{eq:cabs} the right side of the weak form is at most $C_\varphi\int_s^tD_n(f_n)^{1/2}\dd\tau$, and so
\begin{equation}\label{eq:gtime}
\Bigl|\int\varphi\,(f_n(t)-f_n(s))\dd v\Bigr|\le C_\varphi\,|t-s|^{1/2}\qquad\text{for all }\varphi\in C_c^\infty(\R^3).
\end{equation}
Hence there is a subsequence for which $f_n(t)\dd v\to f(t)\dd v$ weakly for each $t\in[0,T]$, with $f(0)=f_0$. By $\iint F_n\log^+F_n\le2\int f_n\dd v\int f_n\log^+f_n\dd v$ the products $F_n(t)$ are uniformly integrable too, and their second moments are bounded. So $F_n(t)\to F(t)$ weakly in $L^1(\R^6)$ for each $t$.

\emph{Lower semicontinuity:} $\liminf D_n(f_n(t))\ge D_*(f(t))$ for each $t$.

\emph{(i) The Boltzmann equation with one kernel.} The exchange of $k$ and $|k|\sigma$ preserves the measure $\dd\sigma\dd c\dd k$. So $F_n'\to F'$ weakly in $L^1(\R^6\times\Sph)$ too. The integral of $B\,j(x,y)$ is a convex functional of the pair $(x,y)$, and by Fatou's lemma it is lower semicontinuous under strong convergence in $L^1$. Hence it is lower semicontinuous under weak convergence.

\emph{(ii) The Landau equation.} We have
\begin{equation}\label{eq:gdual}
D_L(f)=\sup_\Psi\Bigl(-\iint F\,\bigl(4\,X\cdot\Psi+2\,|k|^a\,|\Psi|^2\bigr)\dd c\dd k\Bigr),
\end{equation}
where $\Psi$ runs over all smooth functions of $(c,k)$ with values in $\R^3$ and a compact support in $\{k\ne0\}$, and $X\cdot\Psi$ is the sum of the $X_{e_i}(e_i\cdot\Psi)$. For, if $D_L(f)$ is finite, then this follows from $|z|^2/x=\sup_y(2\,y\cdot z-|y|^2x)$. If the supremum is finite, then $\Psi\mapsto\iint F\,X\cdot\Psi$ is a bounded functional for the norm of $L^2$ with the weight $|k|^aF$. So by the theorem of Riesz $XF$ is a function that vanishes where $F=0$, and $D_L(f)$ is finite. The right side of \eqref{eq:gdual} is a supremum of functionals that are continuous under weak convergence.

\emph{(iii) The grazing limit.} The mean of $\omega_i\omega_j$ is $\frac12(\delta_{ij}-e_ie_j)$, and $e\cdot X=0$. So for a smooth function $\Phi$ and a smooth vector field $Y$
\begin{equation}\label{eq:gmean}
\begin{split}
\langle\Phi(c,Rk)-\Phi(c,k)\rangle&=\tfrac14\theta^2\,X\cdot X\Phi+O(\theta^3),\\
\langle\sin\theta\;\omega\cdot(Y(c,Rk)-Y(c,k))\rangle&=\tfrac12\theta^2\,X\cdot Y+O(\theta^3),
\end{split}
\end{equation}
uniformly on compact sets of $(c,k)$. By \eqref{eq:grazingU} the integral of $b_n\,O(\theta^3)$ over $\sigma$ tends to zero. By \eqref{eq:cmean} for all $x,y>0$ and $\psi\in\R$
\[
j(x,y)\ge\frac{2\,(x-y)^2}{x+y}\ge2\,\psi\,(y-x)-\tfrac12\,\psi^2\,(x+y) .
\]
Let $\Psi$ be as in (ii), and let
\[
\psi(c,k,\sigma)=\tfrac12\,(e\times\sigma)\cdot\bigl(Y(c,k)+Y(c,|k|\sigma)\bigr),\qquad Y=|k|^a\,\Psi .
\]
This function changes its sign if we exchange $k$ and $|k|\sigma$. We use the inequality for $\theta>\eta$, exchange $k$ and $|k|\sigma$ in the terms with $F_n'$, and get
\[
D_n(f_n)\ge-\frac14\iint|k|^{-a}F_n\int_{\{\theta>\eta\}}b_n\,(4\,\psi+\psi^2)\dd\sigma\dd c\dd k .
\]
The mean of $(e\times\sigma)\cdot Y(c,k)$ is zero. So by \eqref{eq:gmean} the mean of $4\,\psi$ is $\theta^2\,X\cdot Y+O(\theta^3)$, and the mean of $\psi^2$ is $\frac12\theta^2\,|\Pi Y|^2+O(\theta^3)$. We let $\eta\to0$. For $n\to\infty$ the integral over $\sigma$ tends to $16\,X\cdot Y+8\,|\Pi Y|^2$, uniformly in $(c,k)$, and all these functions vanish outside of one compact subset of $\{k\ne0\}$. Since $F_n$ converges weakly,
\[
\liminf D_n(f_n)\ge-\iint|k|^{-a}F\,\bigl(4\,X\cdot Y+2\,|\Pi Y|^2\bigr)\dd c\dd k\ge-\iint F\,\bigl(4\,X\cdot\Psi+2\,|k|^a\,|\Psi|^2\bigr)\dd c\dd k,
\]
and with \eqref{eq:gdual} we get the claim.

\emph{The limit is an $H$-solution.} By Fatou's lemma $\int_0^TD_*(f)\dd t\le C$. Let $\varphi\in C_c^\infty(\R^3)$, and let $\varrho_r(|k|)$ be continuous with values in $[0,1]$, $\varrho_r=0$ for $|k|\le r$ and $\varrho_r=1$ for $|k|\ge2r$. We multiply the integrand in the weak form for $f_n$ by $1=\varrho_r+(1-\varrho_r)$. By \eqref{eq:cabs} and \eqref{eq:gsmall} the part with $1-\varrho_r$ tends to zero for $r\to0$, uniformly in $n$. By \eqref{eq:gweak} the part with $\varrho_r$ is $\frac12\int_s^t\iint\varrho_r\,F_n\,K_n\Phi\dd c\dd k\dd\tau$, where $K_n=K_{b_n}$, or $K_n=K$ for the Landau equation. The functions $\varrho_rK_n\Phi$ are continuous, and by \eqref{eq:gKbound} they are at most $C_{\varphi,r}\,(1+|k|)^{2-a}$ if $a<2$, and at most $C_{\varphi,r}$ if $a\ge2$. In the grazing limit they converge to $\varrho_rK\Phi$, uniformly on compact sets, by \eqref{eq:gmean}. Since $a>0$ and the second moments of $F_n$ are bounded, we can go to the limit $n\to\infty$. For $r\to0$ we get the weak form of the equation in the limit, because it converges absolutely, and so $f$ is an $H$-solution.

\emph{The entropy.} By Theorem~\ref{thm:main} for $f$, and by Theorem~\ref{thm:main} or \eqref{eq:Hineq} for $f_n$,
\begin{equation}\label{eq:gend}
H(f_n(t))+\int_0^tD_n(f_n)\dd\tau\le H(f_n(0))\to H(f_0)=H(f(t))+\int_0^tD_*(f)\dd\tau .
\end{equation}
Both terms on the left side are lower semicontinuous, the first one because the energies are bounded, and the second one by Fatou's lemma. So both converge, $H(f_n(t))\to H(f(t))$ and $\int_0^tD_n(f_n)\dd\tau\to\int_0^tD_*(f)\dd\tau$ for each $t$. Since $\liminf D_n(f_n)\ge D_*(f)$ at each time, $\int_0^T(D_*(f)-D_n(f_n))_+\dd t\to0$ by dominated convergence, and so $D_n(f_n)\to D_*(f)$ in $L^1(0,T)$.

\emph{Strong convergence.} Let $g_n\dd v\to g\dd v$ weakly with bounded energies, and let $H(g_n)\to H(g)<\infty$. Then $g_n\to g$ in $L^1(\R^3)$. For, let $h_n=\frac12(g_n+g)$. Then $\liminf H(h_n)\ge H(g)$, and so
\[
\int\Bigl(\tfrac12g_n\log g_n+\tfrac12g\log g-h_n\log h_n\Bigr)\dd v\to0 .
\]
The integrand is not negative, and it is at least $\frac{(g_n-g)^2}{8\max\{g_n,g\}}$. The Cauchy--Schwarz inequality gives the claim.

\emph{The convergence is uniform in $t$.} Let $t_n\to t$. By \eqref{eq:gtime} $f_n(t_n)\dd v\to f(t)\dd v$ weakly, and \eqref{eq:gend} at the time $t_n$ gives $\limsup H(f_n(t_n))\le H(f(t))$. So $H(f_n(t_n))\to H(f(t))$, and $f_n(t_n)\to f(t)$ in $L^1$. The same argument for the constant sequence $f$ shows that $f$ is continuous in $t$ with values in $L^1$, and $H(f(t))$ is continuous by Theorem~\ref{thm:main}. This gives \eqref{eq:gstrong}. If $f_n(t)\dd v$ converges weakly for each $t$, then the limit is the same for all subsequences.
\end{proof}
\emph{Only the limit needs the equality.} With an inequality for $f$ in \eqref{eq:gend} there would be room for a loss of entropy. This way to use the equality is known for gradient flows, see \cite[Corollary~2.10]{CDW}.

\emph{What was known about the grazing limit.} For $H$-solutions the weak convergence is due to Villani \cite{Vi}, for $\gamma\ge-3$ according to \cite{CDW}. Alexandre and Villani \cite[Theorem~3]{AV} treated solutions that can depend on the position, for $\gamma\ge-3$, and proved that the convergence is strong. Their condition on the kernels is satisfied for all $b_n$ with \eqref{eq:grazingU}. Carrillo, Delgadino and Wu \cite{CDW} proved the weak convergence for all $-4\le\gamma<0$ with the method of gradient flows, for functions $b_n$ with a lower bound that is not integrable at small angles. They use this bound for the strong compactness, and the strong compactness for the lower semicontinuity of the entropy production \cite[Proposition~6.1]{CDW}. For the fuzzy equations see \cite{DGH}. \emph{In our proof the weak convergence is enough for the lower semicontinuity, and the strong convergence comes at the end, from the entropy.} (Formulas with a supremum over test functions are in \cite[Remark~2.9 and Proposition~6.2]{CDW} too, where the idea is attributed to Otto. There the expressions are affine in $\sqrt{ff_*}$, and so $\sqrt{ff_*}$ must converge. The one in \eqref{eq:gdual} is linear in $F$ itself, and this is why weak convergence is enough.) The convergence of the entropy at each time and of the entropy productions, in $L^1_{\mathrm{loc}}(0,T)$, is Corollary~2.10 in \cite{CDW}. It has the same hypotheses on $b_n$ and the initial states as their theorem, \emph{and two more:} the solutions $f_n$ satisfy the equality, and $D_L^{1/2}$ is a strong upper gradient for the limit $f$, which they know for $\gamma>-3$ if $f$ is bounded in a space $L^p$ with a weight. By Theorem~\ref{thm:landauU} the second one is always true, and the first one is not needed. Corollary~\ref{cor:grazing} also gives the existence of $H$-solutions of the Landau equation for $\gamma=-4$. For $-4<\gamma<0$ it is due to Villani \cite{Vi}.

\begin{corollary}[Steady solutions]\label{cor:steady}
Let $-4\le\gamma<0$, and in the case of the Boltzmann equation let $b$ satisfy \eqref{eq:bclass} and $\int b\dd\sigma>0$. An $H$-solution that does not depend on the time is zero or a Maxwellian.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:main} $D(f)=0$. Let $f$ be not zero, and let $f_\delta$ and $F_\delta$ be as in Section~\ref{sec:chain}. These functions are smooth and positive. By Proposition~\ref{prop:one}(a) $D_R(F_\delta)=0$, that is, $F_\delta(c,Rk)=F_\delta(c,k)$ for all $c$ and $k$, for $\nu$-almost every rotation $R$. The measure $\nu$ is not zero, and it is a mixture of the laws $\mathcal M_\psi$, $0<\psi\le\pi$ (Section~\ref{sec:angles}). So for some $\psi>0$ this is true for $\mathcal M_\psi$-almost every $R$. The rotations with this property form a closed subgroup of $SO(3)$. Hence it contains all rotations by the angle $\psi$, and with them all rotations, because $SO(3)$ is a simple group. For the Landau equation Proposition~\ref{prop:Lone}(a) gives $XF_\delta=0$, and the same follows. So $\log f_\delta(v)+\log f_\delta(w)$ depends only on $v+w$ and $|v-w|$. By Boltzmann's classical argument for smooth functions $f_\delta$ is a Maxwellian. For $\delta\to0$ we have $f_\delta\to f$ in $L^1$, and so $f$ is a Maxwellian too.
\end{proof}
So a steady state that is neither zero nor a Maxwellian must have an infinite entropy production, or it is not a solution in the sense of \eqref{eq:Qweak}.

\emph{Renormalized solutions.} For a renormalized solution in the sense of DiPerna and Lions even the conservation of the mass is not clear, because the equation is used only after a division by $1+f$. For the kernels $|v-w|^\gamma$, $-2<\gamma<0$, with $b=1$ there are radial renormalized solutions with a constant energy and a bounded entropy whose mass increases \cite{CM}. Their entropy production is infinite: \emph{for a radial renormalized solution that does not depend on the position a finite entropy production implies a constant mass} \cite[version~2]{CM}. With Theorem~\ref{thm:main} we get more.
\begin{corollary}[Radial renormalized solutions]\label{cor:radial}
Let $-2<\gamma<0$, $b=1$, and let $f$ be a radial renormalized solution of \eqref{eq:B} on $[0,T]$ in the sense of \cite{CM}, continuous in $t$ with values in $L^1$, that does not depend on the position, with $\int f(0)(1+|v|^2+|\log f(0)|)\dd v<\infty$ and $\int_0^TD(f)\dd t<\infty$. Then its mass and its energy are constant, and \eqref{eq:balance} holds.
\end{corollary}
\begin{proof}
By the theorem in \cite[version~2]{CM} that a finite entropy production conserves the mass, the mass is constant.

\emph{The weak form.} Since $f$ is radial and $-2<\gamma<0$, the mean of $|v-w|^\gamma$ over the directions of $w$ is at most $C\max\{|v|,|w|\}^\gamma$. If one of the velocities after a collision is larger than $r$, then one of the velocities before it is at least $r/\sqrt2$. So on $\{|v|>r\}$ the gain and the loss are integrable over $[0,T]$, and the equation holds there without a renormalization. Let $\varphi\in C_c^\infty(\R^3)$. Since $f$ is radial, we may suppose that $\varphi$ is radial. Let $\varphi_r=\varphi(0)+(\varphi-\varphi(0))\chi_r$, where $\chi_r(v)=\chi(\frac vr)$ is a smooth radial function with $\chi_r=0$ for $|v|\le r$ and $\chi_r=1$ for $|v|\ge2r$. The function $\varphi_r-\varphi(0)$ is bounded, and it is zero for $|v|\le r$. So \eqref{eq:Qweak} holds for it, and since the mass is constant, also for $\varphi_r$. We have $|\varphi-\varphi(0)|\le C\min\{1,|v|^2\}$, and so $|\varphi_r|+|\nabla\varphi_r|+|\nabla^2\varphi_r|\le C$ with a constant that does not depend on $r$. So the sum of the four values of $\varphi_r$ in \eqref{eq:Qweak} is at most $C\min\{1,|v-w|^2\}$. Since $|k|^\gamma\min\{1,|k|^4\}\le1$, the Cauchy--Schwarz inequality gives as in \eqref{eq:cabs} the majorant $C\,D(f)^{1/2}\int f\dd v$ for the right side of \eqref{eq:Qweak}. \emph{Here the energy is not needed, and we do not know yet that it is bounded.} With $r\to0$ we get \eqref{eq:Qweak} for $\varphi$.

\emph{The energy.} Let $E_K(t)=\int f(t)\min\{|v|^2,K\}\dd v$. The function $\min\{|v|^2,K\}$ is Lipschitz continuous, and it is constant for large $|v|$. By approximation \eqref{eq:Qweak} can be used for it, because $|k|^\gamma\min\{1,|k|^2\}\le1$. (Here we need $\gamma>-2$.) Its change in a collision is zero if all four energies are at most $K$. Otherwise one of the two energies before the collision is at least $\frac K2$, and since $f$ is radial, the mean of $|v-w|^\gamma$ over the directions of $w$ is at most $CK^{\gamma/2}$. So the gain and the loss are integrable over the set of these collisions, and we can write their difference as twice the integral over the loss. This gives $|E_K(t)-E_K(s)|\le C\,K^{\gamma/2}\int_s^tE_K\dd\tau$, because the mass of $f$ in $\{|v|^2\ge\frac K2\}$ is at most $\frac2KE_K$. With Gronwall's lemma and $K\to\infty$ the energy is constant.

So $f$ is an $H$-solution, and we can use Theorem~\ref{thm:main}.
\end{proof}

\section{Every $H$-solution tends to equilibrium}\label{sec:equi}
In this section $f$ is an $H$-solution on $[0,\infty)$, that is, on $[0,T]$ for each $T$. The function $b$ is not zero. By Corollary~\ref{cor:cons} mass, momentum and energy are constant. We suppose that $f$ is not zero, and let $M$ be the Maxwellian with the same mass, momentum and energy. Since the entropy is bounded below, Theorem~\ref{thm:main} gives
\begin{equation}\label{eq:Dall}
\int_0^\infty D(f(t))\dd t<\infty .
\end{equation}
\begin{theorem}[Trend to equilibrium]\label{thm:equi}
Let $-4\le\gamma<0$, and let $f$ be an $H$-solution on $[0,\infty)$ of the Boltzmann equation, where $b$ satisfies \eqref{eq:bclass} and is not zero, or of the Landau equation. Let $f$ be not zero.
Then the entropy $H(f(t))$ does not increase, and
\[
H(f(t))\to H(M),\qquad\int(1+|v|^2)\,|f(t)-M|\dd v\to0\qquad(t\to\infty).
\]
\end{theorem}
\emph{Together with Theorem~\ref{thm:main} this gives $H(f(s))-H(M)=\int_s^\infty D(f)\dd t$ for all $s\ge0$ (with $D_L$ for the Landau equation):} the entropy relative to $M$ is exactly the entropy that will still be produced.
Carlen, Carvalho and Lu \cite[Theorem~1]{CCL} proved that the mean of $\int(1+|v|^2)\,|f(t)-M|\dd v$ over $0\le t\le T$ tends to zero for $T\to\infty$, for solutions of the Boltzmann equation with $b>0$ almost everywhere whose initial state has more than $2+|\gamma|$ moments. They also have the convergence for $t\to\infty$ itself under two additional hypotheses on $f$: a moment that is a little stronger than the energy is bounded in time, and $f$ is uniformly continuous in time with values in $L^1$ \cite[Theorem~4]{CCL}. Carrapatoso, Desvillettes and He \cite[Theorem~2]{CDH} proved the convergence with a rate for the Landau equation with the Coulomb potential, if the initial state has more than $\frac{19}2$ moments. (They remark that their method extends to $-4<\gamma<0$.) \emph{We need only the energy.} (But the class of the functions $b$ in \cite{CCL} is not contained in ours: $b$ need not be comparable to a function that does not increase there.) For the Boltzmann equation there cannot be a rate for all initial states with a finite energy \cite[Theorem~2]{CCL}. 
\emph{The first difficulty} is that a fast particle with the velocity $v$ needs a time of the order $|v|^{|\gamma|}$ to slow down. So a part of the energy could stay for ever at larger and larger velocities, and then $f(t)$ would tend to a Maxwellian with a smaller temperature. The following proposition says that this does not happen. \emph{The second difficulty} is that $f(t)$ could tend to $M$ only weakly, with lumps or oscillations at smaller and smaller scales. This is excluded in Section~\ref{sec:scales}.
\begin{proposition}[No energy escapes to infinity]\label{prop:tight}
There are constants $C$ and $\rho_0$ that depend only on $\gamma$, on $b$, on the mass and the energy of $f$, and $C$ also on the integral \eqref{eq:Dall}, such that for all $\rho\ge\rho_0$
\[
\limsup_{t\to\infty}\int_{\{|v|\ge\rho\}}|v|^2f(t)\dd v\le\frac C\rho .
\]
\end{proposition}

\subsection{The test function}
Let $\omega$ be the function on $[0,\infty)$ with $\omega(0)=\omega'(0)=0$ and $\omega''(x)=x^4\,(1+x)^{-11/2}$, and for $R\ge1$ let
\[
\Omega_R(\mathsf e)=R^2\,\omega\Bigl(\frac{\mathsf e}{R^2}\Bigr),\qquad\phi_R(v)=\Omega_R(|v|^2),\qquad\kappa_R(v)=\mathsf e\,\Omega_R''(\mathsf e)\big|_{\mathsf e=|v|^2}.
\]
The function $\Omega_R$ is convex, $\Omega_R'$ increases to the finite limit $c_\infty=\int_0^\infty\omega''$, and
\begin{equation}\label{eq:kappaU}
\kappa_R(v)\approx\Bigl(\frac{|v|}R\Bigr)^{10}\ \text{for }|v|\le R,\qquad\kappa_R(v)\approx\frac R{|v|}\ \text{for }|v|\ge R,\qquad\Omega_R'(\mathsf e)\approx\min\Bigl\{1,\frac{\mathsf e}{R^2}\Bigr\}^5 .
\end{equation}
Here and below $\approx$ means that the quotient lies between two positive constants, and $c,C>0$ do not depend on $R$. In particular $\kappa_R\le C\,\Omega_R'(|v|^2)$, and these functions change only by a factor if $|v|$ changes by a factor. The function $\phi_R$ has the following meaning: it is $c_\infty|v|^2$ up to an error $CR|v|$ for $|v|\ge R$, and it is very small for $|v|\ll R$. So its integral is about the energy at the velocities $|v|\ge R$. The function
\begin{equation}\label{eq:phitilde}
\tilde\phi_R(v)=c_\infty|v|^2-\phi_R(v)\qquad\text{satisfies}\qquad|\nabla\tilde\phi_R|\le CR,\quad|\nabla^2\tilde\phi_R|\le C .
\end{equation}
Since the energy is constant, we may use $\phi_R$ in the weak form of the equation. (The function $\tilde\phi_R$ grows linearly. But the first and the second derivatives of $\tilde\phi_R\,\chi(\frac vN)$ are bounded uniformly in $N$, and so \eqref{eq:cabs} with $\varrho=1$ gives a majorant, and we can let $N\to\infty$.)
\begin{lemma}[One collision]\label{lem:onecoll}
Let $R\ge1$, $|w|\le|v|$ and $0<\theta\le\frac\pi2$. Let $\langle\Delta\rangle$ be the mean of $\phi_R(v')+\phi_R(w')-\phi_R(v)-\phi_R(w)$ over all $\sigma$ with the angle $\theta$, and let
\[
L_R(v,\theta)=\min\bigl\{\theta^2|v|^2\,\Omega_R'(|v|^2),\ \theta R\,|v|\bigr\}.
\]
There are constants $c_0,c,C>0$ with the following properties.
\begin{itemize}
\item[(a)] If $|w|\le c_0\min\{|v|,R\}$, then $\langle\Delta\rangle\le-c\,L_R(v,\theta)$.
\item[(b)] Always $\langle\Delta\rangle\le C\,L_R(v,\theta)$.
\item[(c)] If $|v-w|\le\frac12|v|$, then $|\phi_R(v')+\phi_R(w')-\phi_R(v)-\phi_R(w)|\le C\,\theta\,|v-w|^2\,\kappa_R(v)$ for each $\sigma$, and $|\langle\Delta\rangle|\le C\,\theta^2\,|v-w|^2\,\kappa_R(v)$.
\end{itemize}
\end{lemma}
\begin{proof}
We write $\Omega=\Omega_R$, $\mathsf e=|v|^2$, $\mathsf e_*=|w|^2\le\mathsf e$ and $s=\sin\frac\theta2$. So $s^2\le\frac12$.

(a) \emph{The energies after the collision} are
\[
|v'|^2=\mathsf e-x+\varrho\cos\alpha,\qquad|w'|^2=\mathsf e_*+x-\varrho\cos\alpha,\qquad x=s^2(\mathsf e-\mathsf e_*),\quad\varrho=|v\times w|\sin\theta,
\]
where $\alpha$ is uniformly distributed. We have $|v\times w|\le(\mathsf e\,\mathsf e_*)^{1/2}$ and $x\approx\theta^2\mathsf e$.

\emph{The change at the mean energies} is not positive, because $\Omega$ is convex:
\[
\Omega(\mathsf e-x)+\Omega(\mathsf e_*+x)-\Omega(\mathsf e)-\Omega(\mathsf e_*)=-\int_{\mathsf e_*}^{\mathsf e}\Omega''(u)\,\min\{x,\,u-\mathsf e_*,\,\mathsf e-u\}\dd u .
\]
\emph{We show that this is at most $-c\,L_R$, with a constant that does not depend on $c_0$ if $c_0$ is small.} For $\mathsf e\le8R^2$ we integrate over $\frac12\mathsf e\le u\le\frac34\mathsf e$, where the minimum is at least $cx$, and get $-c\,x\,\mathsf e\,\Omega''(\mathsf e)\le-c\,\theta^2\mathsf e\,\Omega'(\mathsf e)$. For $\mathsf e\ge8R^2$ and $x\le R^2$ we integrate over $R^2\le u\le2R^2$, and get $-c\,x$. For $\mathsf e\ge8R^2$ and $x\ge R^2$ we integrate over $\frac12x\le u\le x$, where $\Omega''(u)\approx Ru^{-3/2}$, and get $-c\,R\,x^{1/2}\le-c\,\theta R\,\mathsf e^{1/2}$.

\emph{The fluctuations.} Since the mean of $\cos\alpha$ is zero, they add at most $\frac12\varrho^2\,\sup\Omega''$, once with the supremum over $|u-(\mathsf e-x)|\le\varrho$ and once over $|u-(\mathsf e_*+x)|\le\varrho$. \emph{We show that this is at most $C\,c_0^2\,L_R$.} Then (a) follows for small $c_0$. We have $\varrho^2\le C\min\{\theta^2\mathsf e,x\}\,\mathsf e_*$ and $\mathsf e_*\le c_0^2\min\{\mathsf e,R^2\}$.

In the first case $u\approx\mathsf e$, and the term is at most $C\,\theta^2\,\mathsf e_*\,\mathsf e\,\Omega''(\mathsf e)$. For $\mathsf e\le R^2$ this is at most $C\,c_0^2\,\theta^2\mathsf e\,\Omega'(\mathsf e)$. For $\mathsf e\ge R^2$ it is at most $C\,c_0^2\,\theta^2R^3\mathsf e^{-1/2}\le C\,c_0^2\,\theta^2R\,\mathsf e^{1/2}$, and this is at most $C\,c_0^2$ times both terms in $L_R$.

In the second case let first $\mathsf e_*\le\frac x{16}$. Then $u\approx x$, and the term is at most $C\,x\,\mathsf e_*\,\Omega''(x)$. For $x\le R^2$ we have $\mathsf e_*\,\Omega''(x)\le C\,c_0^2\min\{\mathsf e,R^2\}\,x^4R^{-10}\le C\,c_0^2\,\Omega'(\mathsf e)$, and the first term in $L_R$ is the smaller one, up to a factor. For $x\ge R^2$ the term is at most $C\,\mathsf e_*\,R\,x^{-1/2}\le C\,c_0^2R^2\le C\,c_0^2\,R\,x^{1/2}$. Now let $\mathsf e_*\ge\frac x{16}$. Then $u\le C\,\mathsf e_*\le C\,c_0^2R^2$, and the term is at most $C\,x\,\mathsf e_*\,(\mathsf e_*)^4R^{-10}\le C\,c_0^{10}\,x\,\min\{\mathsf e,R^2\}^5R^{-10}\le C\,c_0^{10}\,\theta^2\mathsf e\,\Omega'(\mathsf e)$. Since here $\theta^2\mathsf e\le C\,c_0^2R^2$, this is at most $C\,c_0^2\,L_R$ too.

(b) and (c). For a function $\varphi$ on $\R^3$ let $\Phi(k)=\varphi(c+\frac k2)+\varphi(c-\frac k2)$. We have $\nabla\Phi(0)=0$, and the mean of $|k|\sigma$ over the $\sigma$ with the angle $\theta$ is $k\cos\theta$. So by Taylor's formula
\begin{equation}\label{eq:taylor}
|\Phi(|k|\sigma)-\Phi(k)|\le\theta\,|k|^2\sup|\nabla^2\varphi|,\qquad|\langle\Phi(|k|\sigma)-\Phi(k)\rangle|\le C\,\theta^2\,|k|^2\sup|\nabla^2\varphi|,
\end{equation}
where the suprema are over the velocities $c+\frac12y$ with $|y|\le|k|$. All these velocities are at most $2|v|$. \emph{For (b)} let first $|v|\le R$. Then $|\nabla^2\phi_R|\le C\,\Omega'(\mathsf e)$ at these velocities, $|k|\le2|v|$, and the first term in $L_R$ is the smaller one, up to a factor. For $|v|\ge R$ we use $\tilde\phi_R$ in place of $\phi_R$, which changes only the sign of $\langle\Delta\rangle$. By \eqref{eq:phitilde} we have $|\langle\Delta\rangle|\le C\min\{\theta^2|k|^2,\theta R\,|k|\}\le C\,L_R$.

\emph{For (c)} the velocities that occur lie between $\frac12|v|$ and $2|v|$. We use $\varphi(u)=\phi_R(u)-\Omega'(\mathsf e)\,|u|^2$, which gives the same change. We have
\[
\nabla^2\varphi(u)=2\,\bigl(\Omega'(|u|^2)-\Omega'(\mathsf e)\bigr)\,1+4\,\Omega''(|u|^2)\,u\otimes u,
\]
and this is at most $C\,\kappa_R(v)$.
\end{proof}

\subsection{The energy at large velocities}
We give the proof for the Boltzmann equation, and then the changes for the Landau equation. Since $v'$ and $w'$ can be exchanged, we may suppose $\theta\le\frac\pi2$, with $\bar b(\theta)=b(\theta)+b(\pi-\theta)$ in place of $b$. Let the mass of $f$ be $1$. (Else we replace $f(t,v)$ by $\lambda f(\lambda t,v)$.) Let $E$ be its energy, and let
\[
\Lambda_R(v)=\int_{\{\theta\le\pi/2\}}\bar b(\theta)\,L_R(v,\theta)\dd\sigma .
\]
Since $L_R(v,\theta)\ge c\,\theta^2|v|^2\kappa_R(v)$ by \eqref{eq:kappaU}, and $b$ is not zero,
\begin{equation}\label{eq:Lamlow}
c\,|v|^2\kappa_R(v)\le\Lambda_R(v)\le C\,|v|^2\min\Bigl\{1,\frac{|v|}R\Bigr\}^{10} .
\end{equation}
From here on the constants may also depend on $b$, $\gamma$ and $E$. Let
\[
D^R(f)=\frac14\iiint B\,j(F,F')\,\bigl(\kappa_R(v)+\kappa_R(w)\bigr)\dd\sigma\dd v\dd w .
\]
\begin{lemma}\label{lem:level}
There are constants $A$, $R_0$, $c_1$ and $C$ such that for $R\ge R_0$ and almost all $t$
\[
\frac{\dd}{\dd t}\int\phi_R\,f\dd v\le-c_1\int_{\{|v|\ge A\}}|v|^\gamma\,\Lambda_R\,f\dd v+C\,R^{-10}\,(1+D(f))+C\,D^R(f).
\]
\end{lemma}
\begin{proof}
Let $K\ge1$ be a large constant, and then let $A\ge2K$ be large. We divide the integral in the weak form \eqref{eq:Qweak} into the parts $|k|\ge K$ and $|k|<K$.

\emph{The part $|k|\ge K$.} As in the proof of Corollary~\ref{cor:cons} we exchange $k$ and $|k|\sigma$ in the terms with $F'$. By symmetry this part is
\[
\iint_{\{|w|\le|v|,\ |k|\ge K\}}|k|^\gamma\,f(v)f(w)\int_{\{\theta\le\pi/2\}}\bar b\;\langle\Delta\rangle\dd\sigma\dd v\dd w .
\]
\emph{Let $|v|\ge A$.} We call $w$ slow if $|w|\le c_0\min\{|v|,R\}$. For slow $w$ Lemma~\ref{lem:onecoll}(a) gives a contribution that is not positive. If $A$ and $R$ are at least $2E^{1/2}/c_0$, then at least $\frac34$ of the mass is at slow $w$ with $|w|\le2E^{1/2}$, and there $K\le|k|\le2|v|$, if $A$ is large enough. So the slow $w$ contribute at most $-c\int_{\{|v|\ge A\}}|v|^\gamma\Lambda_Rf\dd v$. \emph{The other $w$ are few,} their mass is at most $E\,c_0^{-2}\min\{|v|,R\}^{-2}$. If $|k|\ge\frac12|v|$, then by (b) they contribute at most $C\,\min\{A,R\}^{-2}\int_{\{|v|\ge A\}}|v|^\gamma\Lambda_Rf\dd v$. If $K\le|k|\le\frac12|v|$, then $|w|\ge\frac12|v|$, the mass of these $w$ is at most $4E\,|v|^{-2}$, and by (c) they contribute at most
\[
C\int_{\{|v|\ge A\}}\bigl(K^{2+\gamma}+|v|^{2+\gamma}\bigr)\,|v|^{-2}\,\kappa_R\,f\dd v\le C\,(K^{-2}+A^{-2})\int_{\{|v|\ge A\}}|v|^{2+\gamma}\,\kappa_R\,f\dd v .
\]
Here we have used $K^{2+\gamma}|v|^{-4-\gamma}\le K^{-2}$ for $|v|\ge K$, \emph{because $\gamma\ge-4$.} By \eqref{eq:Lamlow} all this is a small part of the contribution of the slow $w$, if first $K$ and then $A$ and $R_0$ are large. \emph{Let $|v|\le A$.} Then by (b) and \eqref{eq:Lamlow} the contribution is at most $C\,R^{-10}$, where $C$ depends on $K$ and $A$.

\emph{The part $|k|<K$.} Here $B\,F$ need not be integrable, and we use $V=B\,(F-F')$ and $V^2=B\,j(F,F')\,B\,\Lambda(F,F')$. By symmetry we can restrict the integral to $|w|\le|v|$. For $|v|\le2K$ the change of $\phi_R$ is at most $C\,\theta\,|k|^2R^{-10}$, and the Cauchy--Schwarz inequality gives at most $C\,R^{-10}D(f)^{1/2}$, as in \eqref{eq:cabs}. Let $\mathcal K$ be the set of the $(v,w)$ with $|k|<K$, $|w|\le|v|$ and $|v|\ge2K$. There $|k|\le\frac12|v|$, and with (c) we get at most
\[
C\,\Bigl(D^R(f)\iiint_{\mathcal K}B\,(F+F')\,\theta^2|k|^4\,\kappa_R(v)\dd\sigma\dd v\dd w\Bigr)^{1/2}\le C\,\Bigl(D^R(f)\int_{\{|v|\ge K\}}|v|^{-2}\,\kappa_R\,f\dd v\Bigr)^{1/2} .
\]
For, $|k|^{4+\gamma}\le K^{4+\gamma}$, and in the term with $F'$ we exchange $k$ and $|k|\sigma$. Since $|k|\le\frac12|v|$, all four velocities lie between $\frac12|v|$ and $2|v|$. So $\kappa_R$ changes only by a factor in the collision, and the mass at $|w|\ge\frac14|v|$ is at most $16E|v|^{-2}$. \emph{Since $\gamma\ge-4$, we have $|v|^{-2}\le|v|^{2+\gamma}$.} So the last integral is at most $C\int_{\{|v|\ge A\}}|v|^\gamma\Lambda_Rf\dd v+C\,R^{-10}$, and the root of the product is at most a small part of $\int_{\{|v|\ge A\}}|v|^\gamma\Lambda_Rf\dd v$ plus $C\,D^R(f)+C\,R^{-10}$, where the constants $C$ depend on $K$, which is fixed now.
\end{proof}

\subsection{A level that moves: proof of Proposition~\ref{prop:tight}}
\emph{In Lemma~\ref{lem:level} with a fixed $R$ the term $CR^{-10}$ cannot be integrated over all times.} So we take a level $R$ that is high at first and comes down to $\rho$ at the time $t$, slowly enough for the fast particles. Let $0<\eta\le1$, $t>0$, $\rho\ge R_0$ and
\[
R(s)=\bigl(\rho^8+\eta\,(t-s)\bigr)^{1/8}\qquad\text{for }0\le s\le t .
\]
Then $-R'/R=\frac\eta8R^{-8}$. We have $-R\,\partial_R\Omega_R(\mathsf e)=2R^2(x\,\omega'(x)-\omega(x))$ with $x=\mathsf e/R^2$, and $x\,\omega'-\omega=\int_0^xu\,\omega''(u)\dd u\le C\,x^2\,\omega''(x)$. So $0\le-R\,\partial_R\phi_R\le C\,|v|^2\kappa_R$. The function $R(s)$ is smooth and takes its values in a bounded interval, where the bounds in \eqref{eq:phitilde} are uniform. So we can use Lemma~\ref{lem:level} on the intervals of a partition of $[0,t]$, with a constant $R$ on each of them, and refine the partition. This gives in the integrated form, which we write as a derivative for almost all $s$,
\begin{equation}\label{eq:moving}
\frac{\dd}{\dd s}\int\phi_{R(s)}f(s)\dd v\le\Bigl[\text{the right side of Lemma~\ref{lem:level} for }R=R(s)\Bigr]+C\,\eta\,R^{-8}\int|v|^2\,\kappa_R\,f\dd v .
\end{equation}
\emph{The last term.} For $A\le|v|\le R^2$ we have $R^{-8}\le|v|^{-4}\le|v|^\gamma$. So by \eqref{eq:Lamlow} this part is absorbed by the first term in Lemma~\ref{lem:level}, if $\eta$ is small. For $|v|\ge R^2$ we have $\kappa_R\le C\,R^{-1}$, and this part is at most $C\,R^{-9}E$. For $|v|\le A$ it is at most $C\,R^{-18}$. We fix $\eta$. Since $8R^7\dd R=-\eta\dd s$,
\[
\int_0^tR(s)^{-9}\dd s\le\frac8{\eta\rho},\qquad\int_0^tR(s)^{-10}\,(1+D(f(s)))\dd s\le\frac C{\rho^2} .
\]
We integrate \eqref{eq:moving} and get
\begin{equation}\label{eq:tight}
\int\phi_\rho\,f(t)\dd v\le\int\phi_{R(0)}\,f(0)\dd v+\frac C\rho+C\int_0^tD^{R(s)}(f(s))\dd s .
\end{equation}
\emph{Now let $t\to\infty$.} Then $R(0)\to\infty$. We have $\phi_R\le C|v|^2$ and $\phi_R(v)\to0$ for $R\to\infty$. So the first term tends to zero, since the energy of $f(0)$ is finite. For the last term let $\ell>0$. The integral over $[t-\ell,t]$ is at most $C\int_{t-\ell}^\infty D(f)\dd s$ and tends to zero. For $s\le t-\ell$ we have $R(s)\ge(\eta\ell)^{1/8}$, and so the integral over $[0,t-\ell]$ is at most
\[
\int_0^\infty\sup_{R\ge(\eta\ell)^{1/8}}D^R(f(s))\dd s\le\frac14\int_0^\infty\!\iiint B\,j(F,F')\sup_{R\ge(\eta\ell)^{1/8}}\bigl(\kappa_R(v)+\kappa_R(w)\bigr)\dd\sigma\dd v\dd w\dd s .
\]
This does not depend on $t$, and by \eqref{eq:Dall} and dominated convergence it tends to zero for $\ell\to\infty$, because $\kappa_R\le C$, and $\sup_{R\ge r}\kappa_R(v)\to0$ for $r\to\infty$ and each $v$. So the limes superior of the left side of \eqref{eq:tight} is at most $C/\rho$. Since $\phi_\rho(v)\ge c\,|v|^2$ for $|v|\ge\rho$, this is Proposition~\ref{prop:tight} for the Boltzmann equation.

\emph{The Landau equation.} For a function $\Phi$ of $k$ the mean in \eqref{eq:gmean} is $\frac14\theta^2\,X\cdot X\Phi$ up to an error of a smaller order. So we divide the inequalities for the means in Lemma~\ref{lem:onecoll} by $\theta^2$, and the first one in (c) by $\theta$, and let $\theta\to0$. With $\Phi(c,k)=\phi_R(v)+\phi_R(w)$ and $|w|\le|v|$ we get
\[
X\cdot X\Phi\le-c\,|v|^2\,\Omega_R'(|v|^2)\ \text{ for }|w|\le c_0\min\{|v|,R\},\qquad X\cdot X\Phi\le C\,|v|^2\,\Omega_R'(|v|^2)\ \text{ always,}
\]
and $|X\Phi|+|X\cdot X\Phi|\le C\,|k|^2\,\kappa_R(v)$ for $|k|\le\frac12|v|$. We use \eqref{eq:Lcont} with $V=-|k|^\gamma XF$. For $|k|\ge K$ we integrate by parts on the spheres and get the integral of $2\,|k|^\gamma F\,X\cdot X\Phi$. For $|k|<K$ we use the Cauchy--Schwarz inequality with $D_L$. So the proof of Lemma~\ref{lem:level} holds with $\Lambda_R=|v|^2\,\Omega_R'(|v|^2)$ and $D^R(f)=2\iint|k|^\gamma\frac{|XF|^2}F(\kappa_R(v)+\kappa_R(w))\dd c\dd k$, and nothing else changes.\qed

\subsection{No entropy escapes to small scales}\label{sec:scales}
Let $f_\delta=g_\delta*f$ with the Gaussian $g_\delta$ in Section~\ref{sec:chain}. By Jensen's inequality $H(f_\delta)\le H(f)$, and the difference is the part of $H(f)$ that belongs to scales smaller than $\delta$. In this section $D$ is the entropy production of the equation that we consider, $D_L$ for the Landau equation.
\begin{proposition}[No entropy escapes to small scales]\label{prop:scales}
Let $f$ be an $H$-solution of the Boltzmann equation or of the Landau equation on $[0,\infty)$, $-4\le\gamma<0$.
\begin{itemize}
\item[(a)] There is a constant $C$ that depends only on $\gamma$ and $C_b$ such that for all $0<\delta\le1$ and $0\le s<t$
\[
|H(f_\delta(t))-H(f_\delta(s))|\le C\int_s^tD(f(\tau))\dd\tau .
\]
\item[(b)] $\displaystyle\sup_{t\ge0}\bigl(H(f(t))-H(f_\delta(t))\bigr)\to0$ for $\delta\to0$.
\end{itemize}
\end{proposition}
\begin{proof}
(a) For the Boltzmann equation the current $V=B\,(F-F')$ has the action $\mathcal A(f,V)=D(f)$. So the claim follows from Lemma~\ref{lem:cfixed} and \eqref{eq:cmain}, integrated over $\nu(\dd R)$. For the Landau equation $V=-|k|^{-a}XF$ has the action $\mathcal A_L(f,V)=D_L(f)$, and we use \eqref{eq:Lfixed} and \eqref{eq:Lmain}.

(b) Let $\varepsilon>0$. By \eqref{eq:Dall} there are finitely many times $0=s_0<s_1<\dots<s_m$ such that, with $s_{m+1}=\infty$, the integral of $C\,D(f)$ over each interval $[s_i,s_{i+1})$ is at most $\varepsilon$. For each $i$ we have $H(f_\delta(s_i))\to H(f(s_i))$ for $\delta\to0$ (see the end of the proof of Theorem~\ref{thm:chain}). So there is a $\delta_0$ with $H(f(s_i))-H(f_\delta(s_i))\le\varepsilon$ for all $\delta\le\delta_0$ and all $i$. Let $t\ge0$, and let $s_i\le t<s_{i+1}$. By Theorem~\ref{thm:main} the function $H(f(t))$ does not increase. So with (a)
\begin{equation}\label{eq:scales}
H(f(t))\le H(f(s_i))\le H(f_\delta(s_i))+\varepsilon\le H(f_\delta(t))+2\,\varepsilon .
\end{equation}
\end{proof}
\emph{Two facts are important here.} The constant in (a) does not depend on $\delta$, and in the first step in \eqref{eq:scales} we use the equality in Theorem~\ref{thm:main}, because the inequality \eqref{eq:Hineq} compares $H(f(t))$ only with the initial state. (With $\delta\to0$ in (a) one gets a bound for $|H(f(t))-H(f(s))|$ that is enough here too.)

\subsection{Proof of Theorem~\ref{thm:equi}}
\emph{Step 1: weak convergence.} Let $t_n\to\infty$. The energy and $H(f(t))$ are bounded. So the functions $f(t_n)$ are uniformly integrable, and for a subsequence $f(t_n)\dd v\to f_\infty\dd v$ weakly. We show $f_\infty=M$. Since $\int_{t_n}^\infty D(f)\dd t\to0$, there are times $s_n\ge t_n$ with $s_n-t_n\to0$ and $D(f(s_n))\to0$. As in \eqref{eq:gtime} the difference of $\int\varphi f(t_n)\dd v$ and $\int\varphi f(s_n)\dd v$ tends to zero for all $\varphi\in C_c^\infty(\R^3)$, and so $f(s_n)\dd v\to f_\infty\dd v$ weakly too. In the proof of Corollary~\ref{cor:stability} we have seen that $D$ is lower semicontinuous under this convergence. Hence $D(f_\infty)=0$. So the function that is equal to $f_\infty$ at all times is an $H$-solution, and by Corollary~\ref{cor:steady} $f_\infty$ is zero or a Maxwellian. By Proposition~\ref{prop:tight}
\begin{equation}\label{eq:tightall}
\lim_{\rho\to\infty}\,\limsup_{t\to\infty}\int_{\{|v|\ge\rho\}}(1+|v|^2)\,f(t)\dd v=0 .
\end{equation}
So $f_\infty$ has the same mass, momentum and energy as $f$, that is, $f_\infty=M$. This is true for each sequence $t_n\to\infty$, and so $f(t)\dd v\to M\dd v$ weakly for $t\to\infty$.

\emph{Step 2: the entropy.} Let $\varepsilon>0$, and let $\delta$ be so small that the supremum in Proposition~\ref{prop:scales}(b) is at most $\varepsilon$. \emph{Now $\delta$ is fixed, and $t\to\infty$.} By Step 1 $f_\delta(t)\to M_\delta=g_\delta*M$ at each point. The functions $f_\delta(t)$ are bounded by a constant $C_\delta$, and their energies are bounded. So $H(f_\delta(t))\to H(M_\delta)$, and by Jensen's inequality $H(M_\delta)\le H(M)$. Hence
\[
\limsup_{t\to\infty}H(f(t))\le\lim_{t\to\infty}H(f_\delta(t))+\varepsilon\le H(M)+\varepsilon .
\]
On the other hand $f(t)$ and $M$ have the same mass, momentum and energy, and so
\begin{equation}\label{eq:relent}
H(f(t))-H(M)=\int f(t)\,\log\frac{f(t)}M\dd v\ge0 .
\end{equation}
So $H(f(t))\to H(M)$.

\emph{Step 3: strong convergence.} By \eqref{eq:relent} and the inequality of Csisz\'ar, Kullback and Pinsker $f(t)\to M$ in $L^1(\R^3)$. With \eqref{eq:tightall} we get the convergence with the weight $1+|v|^2$.\qed

\emph{In words:} a solution could miss the equilibrium in two ways. A part of the energy could go to larger and larger velocities, and a part of $H(f)$ could go to smaller and smaller scales, in lumps whose density increases without a bound. Proposition~\ref{prop:tight} excludes the first one, and Proposition~\ref{prop:scales} the second one.

\subsection{Weak limits and the grazing limit for all times}
\begin{corollary}[Uniformly for all times]\label{cor:alltimes}
Let $f_n$ be $H$-solutions on $[0,\infty)$ for one kernel as in Theorem~\ref{thm:equi}. Suppose that $f_n(0)\dd v\to f_0\dd v$ weakly, $f_0\ne0$, $\int|v|^2f_n(0)\dd v\to\int|v|^2f_0\dd v<\infty$ and $H(f_n(0))\to H(f_0)<\infty$. Then there are a subsequence and an $H$-solution $f$ on $[0,\infty)$ for the same kernel with $f(0)=f_0$ and
\begin{equation}\label{eq:alltimes}
\sup_{t\ge0}\Bigl(\int(1+|v|^2)\,|f_n(t)-f(t)|\dd v+|H(f_n(t))-H(f(t))|\Bigr)\to0,\qquad\int_0^\infty|D(f_n)-D(f)|\dd t\to0 .
\end{equation}
The same is true in the grazing limit: let $b_n$ satisfy \eqref{eq:grazingU}, let $f_n$ be $H$-solutions on $[0,\infty)$ for the kernels $|v-w|^\gamma\,b_n(\theta)$ that satisfy \eqref{eq:Hineq}, and suppose for $f_n(0)$ the same as before. Then there are a subsequence and an $H$-solution $f$ of the Landau equation on $[0,\infty)$ with $f(0)=f_0$, for which \eqref{eq:alltimes} holds with $D_n(f_n)-D_L(f)$ in place of $D(f_n)-D(f)$.
\end{corollary}
\begin{proof}
We write $D_n$ and $D_*$ as in the proof of Corollary~\ref{cor:stability}. We use Corollary~\ref{cor:stability} or~\ref{cor:grazing} on $[0,T]$ for $T=1,2,3,\dots$ and take a diagonal sequence. So there is an $H$-solution $f$ on $[0,\infty)$, and \eqref{eq:gstrong} holds for each $T$. Let $M_n$ and $M$ be the Maxwellians that belong to $f_n$ and $f$. The masses, the momenta and the energies converge, and so $M_n\to M$ in $L^1(\R^3)$ and $H(M_n)\to H(M)$.

Let $t_n\ge0$. It is enough to consider sequences with a limit $t_*\in[0,\infty]$. \emph{If $t_*<\infty$,} then by \eqref{eq:gstrong} $f_n(t_n)-f(t_n)\to0$ in $L^1$ and $H(f_n(t_n))-H(f(t_n))\to0$. In the proof of Corollary~\ref{cor:stability} we have seen that $f$ is continuous with values in $L^1(\R^3)$, and so $f_n(t_n)$ and $f(t_n)$ both tend to $f(t_*)$. \emph{If $t_*=\infty$,} then for each $T$ and all $n$ with $t_n\ge T$ the inequality \eqref{eq:Hineq} for $f_n$ and the equality for $f$ give
\[
H(M_n)\le H(f_n(t_n))\le H(f_n(0))-\int_0^TD_n(f_n)\dd t\longrightarrow H(f_0)-\int_0^TD_*(f)\dd t=H(f(T))
\]
for $n\to\infty$.
By Theorem~\ref{thm:equi} $H(f(T))\to H(M)$ for $T\to\infty$. So $H(f_n(t_n))-H(M_n)\to0$, and as in Step 3 above $f_n(t_n)-M_n\to0$ in $L^1$. Hence $f_n(t_n)$ and $f(t_n)$ have the same limit $M$ in $L^1$, and $H(f_n(t_n))$ and $H(f(t_n))$ have the same limit $H(M)$. In both cases $f_n(t_n)$ converges in $L^1$ to a function whose energy is the limit of the energies, and so it converges with the weight $1+|v|^2$. This gives the first part of \eqref{eq:alltimes}. For the second part we have
\[
\int_T^\infty D_n(f_n)\dd t\le H(f_n(0))-\int_0^TD_n(f_n)\dd t-H(M_n)\longrightarrow H(f(T))-H(M),
\]
and this is small for large $T$. The same is true for $f$, and on $[0,T]$ we use \eqref{eq:gstrong}.
\end{proof}
\emph{So the Landau equation describes gases with grazing collisions not only for a bounded time, but uniformly for all times.}

\section{Uniqueness beside a smooth solution}\label{sec:unique}
\emph{Can an $H$-solution leave a smooth solution?} We show that it cannot, if the smooth solution $g$ has the form $g=M\mathrm e^\rho$, where $M$ is a Maxwellian and $\rho$ and its first two derivatives in $v$ are bounded. For the Landau equation with $-3\le\gamma<0$ a related theorem is due to Tabary \cite{TaU}, who used the relative entropy too. There the derivatives of $\rho$ may grow, and the $H$-solution needs more moments. (If $f(0)=g(0)$, then these are moments of $g(0)$, and so in this case the uniqueness among all $H$-solutions is already contained in \cite{TaU}, if $g$ is a classical solution as there, that is, $C^1$ in $t$ and $C^2$ in $v$.) For the Boltzmann equation it is known for $-1<\gamma<0$ and some kernels without cut-off that all weak solutions with an initial state with a finite entropy and enough moments agree (Xu \cite{Xu}). For $-3<\gamma<0$ and a class of kernels without cut-off Fournier and Gu\'erin \cite[Corollary~1.5]{FG} proved the uniqueness among solutions with a bounded energy that lie in $L^1([0,T],L^p)$, $p>\frac3{3+\gamma}$, and the existence of such solutions for a short time, if the initial state has a finite energy and lies in $L^p$. For very soft potentials without cut-off see also Alonso, Gervais and Lods \cite{AGL} (stability of classical solutions under a condition on integrability) and Dong, Guo and Ji \cite{DGJ} (uniqueness in critical Sobolev spaces). \emph{Here $f$ is an arbitrary $H$-solution, without more moments, and $-4\le\gamma<0$.} We use no regularity that comes from the entropy production, and so the proof works also with a cut-off.

\emph{The smooth solution.} For a function $\rho$ on $\R^3$ let
\[
\mathsf R(c,k)=\rho(c+\tfrac k2)+\rho(c-\tfrac k2),\qquad\Delta=\Delta(c,k,\sigma)=\mathsf R(c,|k|\sigma)-\mathsf R(c,k),
\]
let $\langle\cdot\rangle$ be the mean over all $\sigma$ with the same angle $\theta$, and
\begin{equation}\label{eq:wsP}
\mathsf P(c,k)=|k|^\gamma\int_{\Sph}b(\theta)\,\langle\mathrm e^\Delta-1\rangle\dd\sigma,\qquad\text{or}\qquad\mathsf P=4\,|k|^\gamma\bigl(X\cdot X\mathsf R+|X\mathsf R|^2\bigr)
\end{equation}
for the Landau equation. If $g=M\mathrm e^\rho$ and $G(c,k)=g(v)g(w)$, then after the collision $G$ is $G'=G\,\mathrm e^\Delta$, because $M(v)M(w)$ does not change. So the Boltzmann equation for $g$ is
\begin{equation}\label{eq:wsg}
\partial_t\rho(t,v)=\int_{\R^3}\mathsf P(t,\tfrac{v+w}2,v-w)\,g(t,w)\dd w .
\end{equation}
The same is true for the Landau equation: $|k|^\gamma\,X\cdot XG=|k|^\gamma\,G\,(X\cdot X\mathsf R+|X\mathsf R|^2)$. \emph{In this section a smooth solution on $[0,T]$ is a function $g=M\mathrm e^\rho$, where $\rho$ and its weak derivatives $\nabla\rho$ and $\nabla^2\rho$ are bounded on $[0,T]\times\R^3$, and where for each $v$ the function $\rho(\cdot,v)$ is absolutely continuous and satisfies \eqref{eq:wsg} for almost all $t$.} By Taylor's formula, as in \eqref{eq:taylor},
\begin{equation}\label{eq:wsDelta}
|\Delta|\le C\min\{1,\ \theta\,|k|,\ \theta\,|k|^2\},\qquad|\langle\mathrm e^\Delta-1\rangle|\le C\min\{1,\ \theta^2|k|^2\} .
\end{equation}
Since $\int b\,\theta^2\dd\sigma$ is finite, it follows that
\begin{equation}\label{eq:wsmu}
|\mathsf P(c,k)|\le C\,|k|^{\gamma+2},\qquad|k|^\gamma\int_{\Sph}b\,\Delta^2\dd\sigma\le C\,|k|^\gamma\min\{|k|^2,|k|^4\}\le
\begin{cases}C&\text{for }|k|\le1,\\C\,|k|^2&\text{for }|k|\ge1.\end{cases}
\end{equation}
\emph{In the last step we use $\gamma\ge-4$ for $|k|\le1$.} For the Landau equation we have $|X\mathsf R|\le C\min\{|k|,|k|^2\}$ and $|X\cdot X\mathsf R|\le C\,|k|^2$, and so the same bounds hold for $\mathsf P$ and for $|k|^\gamma|X\mathsf R|^2$. The function $|k|^{\gamma+2}$ is locally integrable, since $\gamma+2>-3$, and it is at most $|k|^2$ for $|k|\ge1$. So the right side of \eqref{eq:wsg} converges, and $|\partial_t\rho|\le C\,(1+|v|^2)$.
\begin{theorem}[Uniqueness beside a smooth solution]\label{thm:unique}
Let $-4\le\gamma<0$. Let $f$ be an $H$-solution and $g=M\mathrm e^\rho$ a smooth solution on $[0,T]$ of the Boltzmann equation with a function $b$ that satisfies \eqref{eq:bclass}, or of the Landau equation. Then the relative entropy
\[
h(t)=\int\Bigl(f\log\frac fg-f+g\Bigr)\dd v
\]
satisfies $h(t)\le\mathrm e^{Ct}h(0)$, where $C$ depends only on the kernel, on $M$, on the bounds for $\rho$ and its derivatives, and on the mass of $f$. In particular $f=g$ if $f(0)=g(0)$.
\end{theorem}
\emph{In words:} as long as a smooth solution of this kind exists, there is no other $H$-solution with the same initial state. For the Boltzmann equation with a cut-off, or with a weak singularity at $\theta=0$, we show in Section~\ref{sec:shorttime} that such solutions exist for a short time, for many initial states and for $-4<\gamma<0$.
\begin{proof}
We write $u=\frac fg$ and $p(c,k)=u(v)u(w)$, so that $F=Gp$ and $F'=G'p'$. The function $\vartheta(u)=u\log u-u+1$ is at least $c\,(u-1)^2$ for $u\le2$ and at least $c\,u\,(1+\log u)$ for $u\ge2$. Since $h=\int g\,\vartheta(u)\dd v$,
\begin{equation}\label{eq:wsh}
\int_{\{u\le2\}}\frac{(f-g)^2}g\dd v\le C\,h,\qquad\int_{\{u>2\}}(f+g)\dd v\le C\,h .
\end{equation}
\emph{Since $g$ is bounded by a Maxwellian, $h$ also controls the energy of $|f-g|$:}
\begin{equation}\label{eq:wsckp}
\int(1+|v|^2)\,|f-g|\dd v\le C\,(h^{1/2}+h),\qquad\int|f-g|\dd v\;\int(1+|v|^2)\,|f-g|\dd v\le C\,h .
\end{equation}
This is a weighted form of the inequality of Csisz\'ar, Kullback and Pinsker, see \cite{BV}. For, let $a>0$ be so small that $\int(1+|v|^2)^2\,\mathrm e^{a|v|^2}g\dd v$ is bounded. The part with $u\le2$ is at most $C\,h^{1/2}$ by the Cauchy--Schwarz inequality and \eqref{eq:wsh}. Where $u>2$ and $\log u\ge a|v|^2$, we have $(1+|v|^2)\,|f-g|\le C\,g\,u\,(1+\log u)\le C\,g\,\vartheta(u)$. Where $2<u<\mathrm e^{a|v|^2}$, the Cauchy--Schwarz inequality gives at most
\[
\Bigl(\int(1+|v|^2)^2\,\mathrm e^{a|v|^2}g\dd v\Bigr)^{1/2}\Bigl(\int_{\{u>2\}}f\dd v\Bigr)^{1/2}\le C\,h^{1/2}.
\]
This is the first bound in \eqref{eq:wsckp}. Since $\int|f-g|\dd v$ is also at most the sum of the masses, the second bound follows, for $h\le1$ and for $h\ge1$.

\emph{Step 1: the derivative of $h$.} The mass, the momentum and the energy of $f$ are constant (Corollary~\ref{cor:cons}), and so is $\int f\log M\dd v$. The mass of $g$ is constant too, because $\iint G\,\mathsf P\dd c\dd k=0$ (see Steps 3 and 4). For $\rho$ we can use the weak form of the equation of $f$. (For $\rho$ in place of a function in $C_c^\infty(\R^3)$ we approximate, with uniform bounds for the first two derivatives. Since $\rho$ depends on the time, we divide the interval of time into small parts, keep $\rho$ fixed in the weak form on each of them, and go to the limit.) The integral of $f\,\partial_t\rho$ converges, because the energy of $f$ is finite. \emph{The function $\rho$ depends on the time.} So we divide $[s,t]$ by times $t_i$ and write the change of $\int f\rho\dd v$ as the sum of the numbers
\[
\int f(t_{i+1})\,\bigl(\rho(t_{i+1})-\rho(t_i)\bigr)\dd v+\int\bigl(f(t_{i+1})-f(t_i)\bigr)\,\rho(t_i)\dd v .
\]
If the division becomes finer, then the first terms give the integral of $f\,\partial_t\rho$, because $|\partial_t\rho|\le C\,(1+|v|^2)$, and because $f(t_{i+1})\to f(t)$ weakly in $L^1(\R^3)$ with the weight $1+|v|^2$. (The function $f$ is weakly continuous in $t$, its entropy is bounded, and its energy is constant.) The second terms are given by the weak form with $\rho(t_i)$, and they converge by dominated convergence, with the majorant from \eqref{eq:wsDelta} and \eqref{eq:cabs}. With Theorem~\ref{thm:main} we get for almost all $t$
\begin{equation}\label{eq:wsone}
h'=-D(f)-\frac14\iiint B\,(F-F')\,\Delta\dd\sigma\dd c\dd k-\int f\,\partial_t\rho\dd v .
\end{equation}
Since $\log\frac F{F'}=\log\frac p{p'}-\Delta$, the first two terms together are $-\frac14\iiint B\,(F-F')\log\frac p{p'}$. In the last term we use \eqref{eq:wsg} and exchange $v$ and $w$. So
\begin{equation}\label{eq:wstwo}
h'=-\frac14\iiint B\,(F-F')\,\log\frac p{p'}\dd\sigma\dd c\dd k-\frac12\iint G\,(u+u_*)\,\mathsf P\dd c\dd k,\qquad u=u(v),\ u_*=u(w).
\end{equation}

\emph{Step 2: the production of the relative entropy.} For $x,y\ge0$ let $\vartheta(x|y)=x\log\frac xy-x+y\ge(\sqrt x-\sqrt y)^2$. At each point
\[
(Gp-G'p')\,\log\frac p{p'}=G\,\vartheta(p|p')+G'\,\vartheta(p'|p)+(G-G')(p-p') .
\]
Let $\mathcal S=\frac14\iiint B\,(G\,\vartheta(p|p')+G'\,\vartheta(p'|p))$. Since $\Delta$ is bounded, $|G-G'|\le C\,G\,|\Delta|$ and $G'\approx G$. So by the inequality between the means
\begin{equation}\label{eq:wsabsorb}
|G-G'|\,|p-p'|\le\tfrac18\bigl(G\,\vartheta(p|p')+G'\,\vartheta(p'|p)\bigr)+C\,\Delta^2\,(F+F') .
\end{equation}
By \eqref{eq:wsmu} the integral of $B\,\Delta^2(F+F')$ is at most $C\iint(1+|k|^2)F$. So $\mathcal S$ is finite, and
\begin{equation}\label{eq:wsthree}
h'=-\mathcal S+\frac14\iiint B\,(G'-G)\,(p-p')\dd\sigma\dd c\dd k-\frac12\iint G\,(u+u_*)\,\mathsf P\dd c\dd k .
\end{equation}

A collision does not change $|k|$. \emph{So we can treat the pairs with $|k|\ge1$ and the ones with $|k|<1$ separately.}

\emph{Step 3: the pairs with $|k|\ge1$.} Here we do not divide $p$. In the second term in \eqref{eq:wsthree} we restrict the integral to $\theta>\epsilon$. Then $B$ is integrable in $\sigma$, we can exchange $k$ and $|k|\sigma$ in the term with $p'$, and we let $\epsilon\to0$. By \eqref{eq:wsabsorb} and \eqref{eq:wsmu} there are integrable majorants on both sides, on the right side $C\,(1+|k|^2)\,F$. (On the right side we take the mean $\langle\cdot\rangle$ over the directions with the same $\theta$ first. Without it the integral over $\sigma$ need not converge absolutely.) So the pairs with $|k|\ge1$ contribute $\frac12\iint_{\{|k|\ge1\}}G\,p\,\mathsf P$ to this term. In the same way $\iint_{\{|k|\ge1\}}G\,\mathsf P=0$. Together with the last term in \eqref{eq:wsthree} we get
\[
\frac12\iint_{\{|k|\ge1\}}G\,(1-u)(1-u_*)\,\mathsf P\dd c\dd k\le C\iint(1+|v|^2+|w|^2)\,|f-g|(v)\,|f-g|(w)\dd v\dd w\le C\,h ,
\]
by \eqref{eq:wsmu} and \eqref{eq:wsckp}. \emph{This is the place where the energy is needed, and the energy is enough.}

\emph{Step 4: the pairs with $|k|<1$, large and bounded values of $p$.} In Steps 4 and 5 all integrals are over $|k|<1$. We take a smooth function $\beta$ on $[0,\infty)$ that does not decrease, with $\beta(p)=0$ for $p\le16$, $\beta(p)=p$ for $p\ge32$ and $\beta(p)\le p$, and $\alpha(p)=p-\beta(p)$. So $0\le\alpha\le32$.

\emph{The part with $\beta$.} We have $|\beta(p)-\beta(p')|\le C\,|p-p'|$, and this is zero if $p,p'\le16$. So with \eqref{eq:wsabsorb}, with a small constant in place of $\frac18$, this part is at most
\[
\tfrac12\,\mathcal S+C\iiint B\,\Delta^2\,\bigl(F\,\mathbf 1_{\{p>16\}}+F'\,\mathbf 1_{\{p'>16\}}\bigr)\dd\sigma\dd c\dd k\le\tfrac12\,\mathcal S+C\iint_{\{p>16\}}F\dd c\dd k\le\tfrac12\,\mathcal S+C\,h .
\]
Here we have used $(p+p')\,\mathbf 1_{\{\max\{p,p'\}>16\}}\le2p\,\mathbf 1_{\{p>16\}}+2p'\,\mathbf 1_{\{p'>16\}}$. For the last step, if $p>16$, then $u>4$ or $u_*>4$, and we use \eqref{eq:wsh}. \emph{This is the part where $f$ can be very dense, and where $|k|^{\gamma+2}F$ need not be integrable.}

\emph{The part with $\alpha$.} We have $|\alpha(p)-\alpha(p')|\le C\,|\sqrt p-\sqrt{p'}|$, because $\alpha$ is constant for $p\ge32$. So this part converges absolutely, by the Cauchy--Schwarz inequality and \eqref{eq:wsmu}. We restrict it to $\theta>\epsilon$ and $|k|>\epsilon$, exchange $k$ and $|k|\sigma$ in the terms with $\alpha(p')$, integrate first over all $\sigma$ with the same angle $\theta$, and let $\epsilon\to0$. In this sense it is equal to
\[
\frac12\iiint B\,(G'-G)\,\alpha(p)\dd\sigma\dd c\dd k=\frac12\iint G\,\alpha(p)\,\mathsf P\dd c\dd k .
\]
(The integrals over $\sigma$ are taken with the mean $\langle\cdot\rangle$ first, and $\iint G\,|k|^{\gamma+2}$ is finite.) In the same way $\iint G\,\mathsf P\dd c\dd k=0$. Together with \eqref{eq:wsthree} and Step 3 we get
\begin{equation}\label{eq:wsfour}
h'\le-\tfrac12\,\mathcal S+C\,h+\frac12\iint_{\{|k|<1\}}G\,\mathsf E\,\mathsf P\dd c\dd k,\qquad\mathsf E=\alpha(p)-u-u_*+1 .
\end{equation}

\emph{Step 5: the last term is at most $C\,h$.} Let $\mu(k)=|k|^{\gamma+2}$ for $|k|<1$ and $\mu(k)=0$ for $|k|\ge1$. By \eqref{eq:wsmu} the last term is at most $C\iint\mu\,G\,|\mathsf E|$. \emph{Where $u\le2$ and $u_*\le2$,} we have $\alpha(p)=p$ and $\mathsf E=(1-u)(1-u_*)$. With $\hat d=|f-g|\,\mathbf 1_{\{u\le2\}}$ this part is at most
\[
\iint\mu(v-w)\,\hat d(v)\,\hat d(w)\dd v\dd w\le\int\hat d^{\,2}\dd v\int\mu\dd k\le C\int\frac{\hat d^{\,2}}g\dd v\le C\,h ,
\]
because $g$ is bounded. \emph{Where $u>2$ or $u_*>2$,} we have $|\mathsf E|\le C\max\{u,u_*\}$. So by symmetry this part is at most
\[
C\iint_{\{u>2\}}\mu(v-w)\,f(v)\,g(w)\dd v\dd w\le C\int_{\{u>2\}}f\dd v\le C\,h .
\]
So $h'\le C\,h$ for almost all $t$. Since $h$ is absolutely continuous, this proves the theorem for the Boltzmann equation. \emph{(The inequality \eqref{eq:Hineq} is enough. With it we have \eqref{eq:wsone} with $\le$, integrated over $[0,t]$, and this is sufficient for Gronwall's lemma. So the theorem is also true for all $b\ge0$ with $\int b\,\theta^2\dd\sigma<\infty$, if $f$ satisfies this inequality. Step 1 needs only the weak continuity of $f$ in $t$. It follows from \eqref{eq:Qweak}, because by \eqref{eq:Hineq} the entropy of $f(t)$ is bounded.)}

\emph{The Landau equation.} We write $X$ for the derivative along the rotations, as in Section~\ref{sec:landau}. We have $XF=G\,(Xp+p\,X\mathsf R)$, also where $f$ is zero (on almost every sphere $|k|=\mathrm{const}$ the function $\sqrt F$ is a Sobolev function, and all quotients are zero where $p=0$). In place of \eqref{eq:wstwo} we get
\[
h'=-2\iint|k|^\gamma\,G\,\Bigl(\frac{|Xp|^2}p+Xp\cdot X\mathsf R\Bigr)\dd c\dd k-\frac12\iint G\,(u+u_*)\,\mathsf P\dd c\dd k .
\]
Let $\mathcal S=2\iint|k|^\gamma G\frac{|Xp|^2}p$. By \eqref{eq:wsmu} the integral of $|k|^\gamma|X\mathsf R|^2F$ is finite, and so is $\mathcal S$. For a function $\alpha(p)$ we integrate by parts on the spheres $|k|=\mathrm{const}$. Since $XG=G\,X\mathsf R$,
\[
-2\iint|k|^\gamma\,G\,X\alpha(p)\cdot X\mathsf R\dd c\dd k=2\iint|k|^\gamma\,\alpha(p)\,G\,\bigl(X\cdot X\mathsf R+|X\mathsf R|^2\bigr)\dd c\dd k=\frac12\iint G\,\alpha(p)\,\mathsf P\dd c\dd k ,
\]
also if we restrict all integrals to $|k|\ge1$ or to $|k|<1$. In the same way $\iint G\,\mathsf P=0$ on both sets. For $|k|\ge1$ we use this for $\alpha(p)=p$, and Step 3 does not change. For $|k|<1$ we write $Xp=X\beta(p)+X\alpha(p)$ as in Step 4. Since $|X\beta(p)|\le C\,|Xp|\,\mathbf 1_{\{p>16\}}$, the part with $\beta$ is at most $\frac12\mathcal S+C\iint_{\{p>16\}}|k|^\gamma|X\mathsf R|^2F\le\frac12\mathcal S+C\,h$. So \eqref{eq:wsfour} holds again, and Step 5 does not change.
\end{proof}
\emph{More moments.} If $f$ has more moments, then the derivatives of $\rho$ may grow, and $g$ need not be close to a Maxwellian for the Landau equation.
\begin{theorem}[The derivatives may grow]\label{thm:uniqueb}
Let $-4\le\gamma<0$ and $\kappa\ge0$. There is a number $Q$ that depends only on $\gamma$ and $\kappa$ with the following property. Let $f$ be an $H$-solution on $[0,T]$ that satisfies \eqref{eq:Hineq} (with $D_L$ in place of $D$ in case~\textup{(b)}), with $\sup_t\int f(t)\,(1+|v|)^Q\dd v<\infty$, and let $g>0$ be a solution of the same equation in the sense of \eqref{eq:wsg}, where the function $\rho$ in (a) or (b) is absolutely continuous in $t$ for each $v$.
\begin{itemize}
\item[(a)] For the Boltzmann equation let $b\ge0$ be any function with $\int b\,\theta^2\dd\sigma<\infty$, and let $g=M\mathrm e^\rho$ for a Maxwellian $M$, where $\rho$ is bounded and $|\nabla\rho|+|\nabla^2\rho|+|\partial_t\rho|\le C_0(1+|v|)^\kappa$ for some constant $C_0>0$.
\item[(b)] For the Landau equation let $g$ and its moment $\int g\,(1+|v|)^Q\dd v$ be bounded, and let the bound $C_0(1+|v|)^\kappa$ hold for the derivatives of $\rho=\log g$.
\end{itemize}
Then $h(t)=\int\bigl(f(t)\log\frac{f(t)}{g(t)}-f(t)+g(t)\bigr)\dd v$ satisfies $h(t)\le\mathrm e^{Ct}h(0)$ for $t\in[0,T]$, where $C$ depends also on the bounds for these moments.
\end{theorem}
\emph{For the Boltzmann equation with $b$ as in \eqref{eq:bclass} and $b>0$ almost everywhere the hypotheses on $f$ are hypotheses on $f(0)$ only:} then \eqref{eq:Hineq} is Theorem~\ref{thm:main}, and by \cite[Theorem~1]{CCL} the moment is bounded on $[0,T]$ if it is finite at $t=0$. (There the solution exists for all times and is normalized. So we continue $f$ beyond $T$ with \cite[Proposition~1.2]{CCL} and change the scales.) So for $f(0)=g(0)$ nothing is supposed on $f$, because $g(0)\le C\,M$ has all moments. For the Landau equation and $\gamma\ge-3$ a theorem like (b) is due to Tabary \cite{TaU}. That theorem needs the bounds for the derivatives in $v$ only in the square mean over the time, and it gives the order of the moment. Tabary also constructed such solutions $g$ for $-3\le\gamma\le-2$.
\begin{proof}[Proof of Theorem~\ref{thm:uniqueb}]
We tell only what changes. Since $f$ has enough moments, we can use $\rho$ in the weak form of its equation, also if $\rho$ and its derivatives grow like a power of $|v|$. (In Step 1 the moment of the order $Q$ takes the place of the energy, and $f$ is weakly continuous in $t$ by \eqref{eq:Qweak} and \eqref{eq:Hineq}.) We take $q=2\kappa+4$, $N=q+1$ and $Q=2\,(q+2N+4)$. (These numbers are not optimal.) Let $\omega(c,k)=(1+|c|+|k|)^{q}$. In place of \eqref{eq:wsDelta} we have
\[
|\Delta|\le C\min\bigl\{1,\ \theta\min\{|k|,|k|^2\}\,(1+|c|+|k|)^\kappa\bigr\},\qquad|\langle\mathrm e^\Delta-1\rangle|\le C\,\theta^2|k|^2\,(1+|c|+|k|)^{2\kappa}.
\]
Since $q=2\kappa+4$ and $\gamma<0$, we get in place of \eqref{eq:wsmu}
\begin{equation}\label{eq:wsbmu}
|\mathsf P|\le C\,\omega\,|k|^{\gamma+2},\qquad|k|^\gamma\int_{\Sph}b\,\Delta^2\dd\sigma\le C\,\omega\,\min\{1,|k|^{\gamma+4}\} .
\end{equation}
\emph{For the Landau equation} $\mathsf R$ belongs to $\rho=\log g$, the function $\mathrm e^\Delta$ does not occur, and we have the same bounds for $\mathsf P$ and $|k|^\gamma|X\mathsf R|^2$. The integrals of $\omega F$ and $\omega G$ over $c$ and $k$ are bounded. So \eqref{eq:wsthree} holds as before, with $\le$ in the integrated form if we have only \eqref{eq:Hineq}, and $\mathcal S$ is finite for almost all $t$.

\emph{Two kinds of pairs.} Let $r(c)=(1+|c|)^{-N}$. A pair is called close if $|k|<r(c)$. A collision does not change this. For a close pair $1+|v|$, $1+|w|$ and $1+|c|$ differ only by a factor, and since $\gamma+5\ge1$ and $N>q$,
\begin{equation}\label{eq:wsclose}
\int_{\{\text{close}\}}\omega\,(1+|k|^{\gamma+2})\dd w\le C\qquad\text{for all }v .
\end{equation}

\emph{The other pairs.} Here we do not divide $p$. Since $|k|^{\gamma+2}\le(1+|c|)^{2N}+|k|^2$ for these pairs, we have $|\mathsf P|\le C\,(1+|v|)^{Q/2}(1+|w|)^{Q/2}$. So we can exchange $k$ and $|k|\sigma$ as in the part with $\alpha$, with $p$ in place of $\alpha(p)$, and get $\frac12\iint G\,(1-u)(1-u_*)\,\mathsf P$ over these pairs. (For the Landau equation we integrate by parts on the spheres $|k|=\mathrm{const}$. A rotation of $k$ does not change $c$ and $|k|$, and so there is no boundary term.) This is at most
\[
C\Bigl(\int(1+|v|)^{Q/2}\,|f-g|\dd v\Bigr)^2\le C\int(1+|v|)^Q\,(f+g)\dd v\;h\le C\,h ,
\]
because $(u-1)^2\le C\,(1+u)\,\vartheta(u)$. \emph{No weight is lost here, because it is the square of a norm in $L^1$.}

\emph{The close pairs.} We divide $p=\alpha(p)+\beta(p)$ as before. The part with $\beta$ is at most $\frac12\mathcal S+C\iint\omega F$ over the close pairs with $p>16$. If one of $u$ and $u_*$ is at most $4$, then the other one is larger than $4$, and $F\le4f(v)g(w)$ or $F\le4f(w)g(v)$. By \eqref{eq:wsclose} these pairs contribute at most $C\int_{\{u>4\}}f\dd v\le C\,h$. If both are larger than $4$, we get at most
\[
C\Bigl(\int_{\{u>4\}}(1+|v|)^{Q/2}f\dd v\Bigr)^2\le C\int(1+|v|)^Qf\dd v\int_{\{u>4\}}f\dd v\le C\,h .
\]
The part with $\alpha$ leads to the integral of $C\,\omega\,|k|^{\gamma+2}\,G\,|\mathsf E|$ over the close pairs. As in Step 5 it is at most $C\int\hat d^{\,2}\dd v+C\int_{\{u>2\}}f\dd v\le C\,h$, by \eqref{eq:wsclose} and because $g$ is bounded. So $h(t)\le h(0)+C\int_0^th\dd\tau$.
\end{proof}
\emph{Why $\gamma\ge-4$ is enough.} The linear terms contain $|k|^{\gamma+2}$ and one bounded function $g$, and for them $\gamma>-5$ would be enough. The quadratic term with two dense parts of $f$ contains the same singularity, and there no bound for $f$ is known. \emph{It can be written with the difference $p-p'$, and the entropy production pays for it.} What is left is $|k|^{\gamma+4}F$.

\subsection{Examples of the smooth solution}\label{sec:shorttime}
Let $M$ be a Maxwellian. For the Boltzmann equation we look for solutions $g=M\mathrm e^{\rho}$ with a bounded function $\rho$. We write $w=v-k$. Then
\begin{equation}\label{eq:shift}
w=v-k,\qquad v'=v-\tfrac12k+\tfrac12|k|\sigma,\qquad w'=v-\tfrac12k-\tfrac12|k|\sigma,
\end{equation}
\emph{and for fixed $k$ and $\sigma$ these are translations of $v$.} Since $M(v')M(w')=M(v)M(w)$, the equation for $g$ is $\partial_t\rho=\mathcal N(\rho)$ with
\begin{equation}\label{eq:Nphi}
\mathcal N(\rho)(v)=\int_{\R^3}\int_{\Sph}|k|^\gamma\,b(\theta)\,M(w)\,\mathrm e^{\rho(w)}\bigl(\mathrm e^{\Delta}-1\bigr)\dd\sigma\dd k,\qquad\Delta=\rho(v')+\rho(w')-\rho(v)-\rho(w).
\end{equation}
For $r>0$ let $X_r$ be the space of all bounded holomorphic functions in the strip $\{v\in\mathbb C^3:|\operatorname{Im}v|<r\}$, with the supremum as the norm $\|\cdot\|_r$.
\begin{proposition}[Smooth solutions for a short time]\label{prop:short}
\begin{itemize}
\item[(a)] Let $-3<\gamma<0$ and $\int b\dd\sigma<\infty$. For each real $\rho_0\in W^{2,\infty}(\R^3)$ there are $T_0>0$ and a solution $\rho\in C^1([0,T_0];W^{2,\infty}(\R^3))$ of $\partial_t\rho=\mathcal N(\rho)$ with $\rho(0)=\rho_0$.
\item[(b)] Let $-4<\gamma<0$, and let $\int b\,\theta^\kappa\dd\sigma<\infty$ for some $\kappa$ with $0\le\kappa<1$ and $\kappa\le|\gamma|$. Let $\rho_0\in X_{r_0}$ with some $r_0>0$ be real on $\R^3$. Then there are $T_0>0$ and a solution $\rho\in C^1([0,T_0];X_{r_0/4})$ of $\partial_t\rho=\mathcal N(\rho)$ with $\rho(0)=\rho_0$. It is real on $\R^3$, and all its derivatives are bounded there.
\end{itemize}
In both cases $g=M\mathrm e^{\rho}$ is an $H$-solution on $[0,T_0]$, and $\rho$, $\nabla\rho$ and $\nabla^2\rho$ are bounded.
\end{proposition}
\emph{The hypothesis on $b$ in (b) is true with a cut-off, and for $b\approx\theta^{-2-2s}$ with $0<s<\frac12$ and $\gamma+2s<0$.} \emph{If $b$ satisfies \eqref{eq:bclass} too, then by Theorem~\ref{thm:unique} for all these initial states $M\mathrm e^{\rho_0}$ the $H$-solution is unique on $[0,T_0]$, and it is the solution $M\mathrm e^\rho$ from (a) or (b).} The exponent $\gamma=-3$ is contained in (b). For $\gamma>-3$ and $s<\frac12$ local solutions with initial states in Gevrey classes are due to Ukai \cite{Uk}, who also uses spaces with an index that changes with the time.
\begin{proof}
(a) Here $\int|k|^\gamma\,(M+|\nabla M|+|\nabla^2M|)(v-k)\dd k$ is bounded in $v$. By \eqref{eq:shift} a derivative in $v$ falls only on $M$ and on the values of $\rho$ in \eqref{eq:Nphi}, and there it is a derivative of $\rho$ at the translated point. Since $W^{2,\infty}(\R^3)$ is an algebra, $\mathcal N$ is a Lipschitz continuous map from each ball in $W^{2,\infty}(\R^3)$ to $W^{2,\infty}(\R^3)$. So the theorem of Picard and Lindel\"of gives the solution.

(b) Let $\kappa_1$ be a number with $\kappa\le\kappa_1<1$, $\kappa_1>0$ and $\kappa_1>|\gamma|-3$. We use the exponent $\kappa_1$ for $|k|\le1$ and $\kappa$ for $|k|>1$, that is, we put $\kappa(k)=\kappa_1$ or $\kappa(k)=\kappa$. Then
\begin{equation}\label{eq:twokappa}
\sup_{v\in\R^3}\int_{\R^3}\int_{\Sph}|k|^\gamma\,b(\theta)\,(\theta|k|)^{\kappa(k)}\,M(v-k)\dd\sigma\dd k<\infty,
\end{equation}
because $\gamma+\kappa_1>-3$ and $\gamma+\kappa\le0$. In (b) the constants depend also on $r_0$. Let $0<r'<r\le r_0$. By Cauchy's estimate $\|\nabla\rho\|_{r'}\le C\,(r-r')^{-1}\|\rho\|_r$. Together with $|\rho(v+y)-\rho(v)|\le2\|\rho\|_r$ this gives for real $y$, $|\operatorname{Im}v|<r'$ and all exponents $0\le q\le1$
\begin{equation}\label{eq:holder}
|\rho(v+y)-\rho(v)|\le C\,\Bigl(\frac{|y|}{r-r'}\Bigr)^{q}\,\|\rho\|_r .
\end{equation}
In \eqref{eq:shift} we take now $v$ in the strip and real $k$. Then $v'-v$ and $w'-w$ are real vectors of the length $|k|\sin\frac\theta2$. So for $\rho$ and $\psi$ in $X_r$ with the corresponding $\Delta_\rho$ and $\Delta_\psi$, since $(r-r')^{-\kappa}\le\max\{1,r_0^{\kappa_1}\}\,(r-r')^{-\kappa_1}$,
\[
|\Delta_\rho|\le C\,\frac{(\theta|k|)^{\kappa(k)}}{(r-r')^{\kappa_1}}\,\|\rho\|_r,\qquad|\Delta_\rho-\Delta_\psi|\le C\,\frac{(\theta|k|)^{\kappa(k)}}{(r-r')^{\kappa_1}}\,\|\rho-\psi\|_r .
\]
The function $M$ is entire, and $|M(v-k)|\le C\,M(\operatorname{Re}v-k)$ in the strip. By \eqref{eq:twokappa} the integral \eqref{eq:Nphi} converges, $\mathcal N(\rho)$ is holomorphic in the strip $\{|\operatorname{Im}v|<r'\}$, and if $\|\rho\|_r,\|\psi\|_r\le K$, then
\begin{equation}\label{eq:loss}
\|\mathcal N(\rho)\|_{r'}\le\frac{C_K}{(r-r')^{\kappa_1}},\qquad\|\mathcal N(\rho)-\mathcal N(\psi)\|_{r'}\le\frac{C_K}{(r-r')^{\kappa_1}}\,\|\rho-\psi\|_r .
\end{equation}
(For the second estimate we write $\mathrm e^{\rho(w)}(\mathrm e^{\Delta_\rho}-1)-\mathrm e^{\psi(w)}(\mathrm e^{\Delta_\psi}-1)$ as the sum of $(\mathrm e^{\rho(w)}-\mathrm e^{\psi(w)})(\mathrm e^{\Delta_\rho}-1)$ and $\mathrm e^{\psi(w)}(\mathrm e^{\Delta_\rho}-\mathrm e^{\Delta_\psi})$, and use that $|\Delta_\rho|,|\Delta_\psi|\le4K$.) 
\emph{A strip that becomes narrower.} Let $0<T_0\le1$ and $r(t)=r_0-\frac{r_0t}{2T_0}$. Let $Y$ be the space of all bounded continuous functions $\rho(t,v)$ on the set of all $(t,v)$ with $0\le t\le T_0$ and $|\operatorname{Im}v|<r(t)$ that are holomorphic in $v$, with the norm $\|\rho\|_Y=\sup_t\|\rho(t)\|_{r(t)}$. This space is complete. For $\rho$ in the ball $\|\rho\|_Y\le K=\|\rho_0\|_{r_0}+1$ let
\[
\Phi(\rho)(t)=\rho_0+\int_0^t\mathcal N(\rho(\tau))\dd\tau .
\]
For $\tau<t$ we use \eqref{eq:loss} with $r=r(\tau)$ and $r'=r(t)$. Since $\kappa_1<1$, the loss is integrable:
\[
\int_0^t\frac{\dd\tau}{(r(\tau)-r(t))^{\kappa_1}}=\Bigl(\frac{2T_0}{r_0}\Bigr)^{\kappa_1}\frac{t^{1-\kappa_1}}{1-\kappa_1}\le C\,T_0 ,
\]
where $C$ depends on $r_0$ and $\kappa_1$. So for small $T_0$ the map $\Phi$ is a contraction of the ball, and its fixed point is the solution. Since $r(t)\ge\frac12r_0$, it is Lipschitz continuous in $t$ with values in $X_{3r_0/8}$ by \eqref{eq:loss}. So $\mathcal N(\rho)$ is continuous in $t$ with values in $X_{r_0/4}$, and $\rho\in C^1([0,T_0];X_{r_0/4})$. The complex conjugate of $\rho(t,\bar v)$ is a fixed point too, and so $\rho$ is real on $\R^3$. The derivatives are bounded by Cauchy's estimate.

\emph{The function $g$ is an $H$-solution.} It lies between two multiples of $M$, and so its energy and its entropy are bounded. With $G=g(v)g(w)$ we have $G'=G\,\mathrm e^{\Delta}$, and $|\Delta|\le C\min\{1,(\theta|k|)^{\kappa(k)}\}$ in (b), $|\Delta|\le C$ in (a). So $B\,|G-G'|\,(1+|\Delta|)$ is integrable, uniformly in $t$. This gives $\int_0^{T_0}D(g)\dd t<\infty$, and with $\partial_tg=g\,\mathcal N(\rho)$ it gives the weak form \eqref{eq:Qweak}.
\end{proof}

\part{Kac's particle system from hard spheres to very soft potentials}\label{part:kac}

\section{The particle system}\label{sec:particles}
We use the notation of Part~\ref{part:pde}, with $\mathsf d$ in place of the function $j$ there (note that $\mathcal S$ and $\mathsf e$ get new meanings in Part~\ref{part:kac}, where they are defined). For two velocities $v,w$ let $c=\frac{v+w}2$ and $k=v-w$. For $x,y\ge0$ let $\mathsf d(x,y)=(x-y)\log\frac xy$, with $\mathsf d(0,0)=0$ and $\mathsf d(x,0)=\mathsf d(0,x)=\infty$ for $x>0$, and let $\Lambda(x,y)$ be the logarithmic mean, so that
\begin{equation}\label{eq:mean}
(x-y)^2=\Lambda(x,y)\,\mathsf d(x,y),\qquad\Lambda(x,y)\le\tfrac12(x+y)
\end{equation}
where $\mathsf d(x,y)$ is finite. The function $\mathsf d$ is convex and homogeneous of degree one. For densities $Q$ and $Q_0$ we write $H(Q\,|\,Q_0)=\int Q\log\frac Q{Q_0}$. \emph{The constants $C$ do not depend on $N$, $t$ and $r$.} From Part~\ref{part:pde} we use not only theorems, but at some places their proofs: the ones of Theorem~\ref{thm:chain} (with Lemma~\ref{lem:cfixed}), Theorem~\ref{thm:landauU}(a) and Corollary~\ref{cor:cons} for Lemma~\ref{lem:good}, the end of the one of Corollary~\ref{cor:stability} for Theorem~\ref{thm:chaos}, part (iii) of the one of Corollary~\ref{cor:grazing} for Theorem~\ref{thm:landau}, and the ones of Theorems~\ref{thm:chain} and~\ref{thm:equi}, Corollary~\ref{cor:steady} and Proposition~\ref{prop:tight} in Sections~\ref{sec:hard} and~\ref{sec:nocut}.

Let $V^\sigma$ be the state after a collision of the particles $1$ and $2$ with the parameter $\sigma$. The map $(V,\sigma)\mapsto(V^\sigma,\frac{v_1-v_2}{|v_1-v_2|})$ preserves the measure $\dd V\dd\sigma$, and it is its own inverse. We call it the \emph{exchange}. It does not change $|k|$, $\theta$ and $B_N$, where from now on $k=v_1-v_2$ and $c=\frac{v_1+v_2}2$. The operator on the right side of \eqref{eq:master} is bounded in $L^1(\R^{3N})$, and so there is exactly one solution $F_N(t)$. It is a symmetric probability density. A collision does not change $\sum v_i$ and $|V|^2=\sum|v_i|^2$. So the law of $(\sum v_i,|V|^2)$ does not depend on $t$, and in particular
\begin{equation}\label{eq:cons}
\int v_1\,F_N(t)\dd V\quad\text{and}\quad\int|v_1|^2F_N(t)\dd V\quad\text{are constant.}
\end{equation}
\begin{lemma}[The entropy of the particles]\label{lem:entropy}
For $0\le s<t$ we have $H_N(t)+\int_s^tD_N(\tau)\dd\tau\le H_N(s)$, where
\begin{equation}\label{eq:DN}
D_N(t)=\frac14\int_{\R^{3N}}\int_{\Sph}B_N(v_1-v_2,\sigma)\;\mathsf d\bigl(F_N(t,V^\sigma),F_N(t,V)\bigr)\dd\sigma\dd V .
\end{equation}
\end{lemma}
\begin{proof}
Let $\mathcal M$ be a centered isotropic Gaussian density on $\R^{3N}$. It does not change in a collision. Since $|V|^2$ is conserved, we may use $\int F\log\frac F{\mathcal M}\dd V$ in place of $\int F\log F\dd V$. If $\frac1m\mathcal M\le F_N(s)\le m\,\mathcal M$ for some $m$, then these bounds remain true, because the equation preserves the order and $\mathcal M$ is a solution. The right side of \eqref{eq:master} is a bounded operator for the norm $\sup\frac{|F|}{\mathcal M}$ too. So $\log\frac{F_N}{\mathcal M}$ is bounded, and we can calculate the derivative. With the symmetry of $F_N$ and the exchange
\[
\frac{\dd}{\dd t}\frac1N\int F_N\log\frac{F_N}{\mathcal M}\dd V=\frac12\int\!\int B_N\,(F_N(V^\sigma)-F_N(V))\,\log F_N(V)\dd\sigma\dd V=-D_N .
\]
In general we use the initial states $\min\{F_N(s),m\,\mathcal M\}+\frac1m\mathcal M$ at the time $s$. For $m\to\infty$ their relative entropies converge by dominated convergence. The solutions converge in $L^1$ at each time, and at the time $t$ the relative entropy, and at each time $D_N$, are lower semicontinuous by Fatou's lemma. (These states do not have the mass $1$, but the calculation is true for each mass.)
\end{proof}

\emph{Marginals.} For $j\le N$ let $F_{N:j}$ be the density of $(v_1,\dots,v_j)$, and let $M$ be the Maxwellian with the mass $1$ and with the momentum and the energy of $f_0$. The relative entropy with respect to a product is superadditive, and so for each symmetric density $Q_N$ on $\R^{3N}$ with the marginals $Q_{N:j}$
\begin{equation}\label{eq:super}
H(Q_{N:j}\,|\,M^{\otimes j})\le\Bigl\lfloor\frac Nj\Bigr\rfloor^{-1}H(Q_N\,|\,M^{\otimes N})\le\frac{2j}N\,H(Q_N\,|\,M^{\otimes N}) .
\end{equation}
By \eqref{eq:initial}, \eqref{eq:cons} and Lemma~\ref{lem:entropy} the energies of $F_{N:1}(t)$ and the numbers $\frac1NH(F_N(t)|M^{\otimes N})$ are bounded. So for fixed $j$ the functions $F_{N:j}(t)$, $N\ge j$, $t\ge0$, are uniformly integrable, also at infinity, and in particular
\begin{equation}\label{eq:pairs}
\sup_{N,t}\int_{\{|v_1-v_2|<r\}}F_{N:2}(t)\dd v_1\dd v_2\to0\qquad(r\to0).
\end{equation}

\section{The equation for the law of the empirical measure}\label{sec:law}
Let $\mathcal P$ be the space of the probability measures on $\R^3$ with the weak topology, $\mathsf e(\mu)=\int|v|^2\dd\mu$, $\mu_V=\frac1N\sum\delta_{v_i}$, and let $P_N(t)$ be the law of $\mu_V$ under $F_N(t)$, a probability measure on $\mathcal P$. We use the functions
\begin{equation}\label{eq:cyl}
\Psi(\mu)=\psi\bigl(\langle\mu,\varphi_1\rangle,\dots,\langle\mu,\varphi_m\rangle\bigr),\qquad\varphi_l\in C_c^\infty(\R^3),
\end{equation}
where $\psi$ is smooth and its derivatives are bounded. Let $\psi_l(\mu)$ be the derivative $\partial_l\psi$ at the same point. Let $\Phi_l(c,k)=\varphi_l(c+\frac k2)+\varphi_l(c-\frac k2)$ and $\delta\Phi_l=\Phi_l(c,|k|\sigma)-\Phi_l(c,k)$. Since $\nabla_k\Phi_l=0$ for $k=0$, and since the mean of $|k|\sigma-k$ over all $\sigma$ with the same angle $\theta$ is $-(1-\cos\theta)\,k$, we have
\begin{equation}\label{eq:dPhi}
|\delta\Phi_l|\le C\,\theta\min\{|k|^2,|k|\},\qquad|\langle\delta\Phi_l\rangle|\le C\,\theta^2|k|^2,
\end{equation}
where $\langle\cdot\rangle$ is this mean, and $C$ depends on $\varphi_l$. In a collision of the particles $1$ and $2$ the number $\langle\mu_V,\varphi_l\rangle$ changes by $\frac1N\delta\Phi_l$. So with $\zeta(V,\sigma)=N\,(\Psi(\mu_{V^\sigma})-\Psi(\mu_V))$
\begin{equation}\label{eq:zeta}
|\zeta|\le C\,\theta\min\{|k|^2,|k|\},\qquad\Bigl|\zeta-\sum_l\psi_l(\mu_V)\,\delta\Phi_l\Bigr|\le\frac CN\,\theta^2\min\{|k|^4,|k|^2\} .
\end{equation}
By \eqref{eq:master}, the symmetry of $F_N$ and the exchange, under which $\zeta$ changes its sign,
\begin{equation}\label{eq:weakN}
\frac{\dd}{\dd t}\int\Psi\dd P_N=-\frac14\int\!\int B_N\,\bigl(F_N(V^\sigma)-F_N(V)\bigr)\,\zeta\dd\sigma\dd V .
\end{equation}
\emph{No power of $N$ remains here:} there are $\frac{N(N-1)}2$ pairs, each of them collides with a rate of the order $\frac1{N-1}$, and one collision changes $\Psi(\mu_V)$ by $\frac1N\zeta$. Let $0<r\le\infty$. By \eqref{eq:mean}, \eqref{eq:zeta} and the Cauchy--Schwarz inequality the integral of the absolute value over $\{|k|<r\}$ is at most
\begin{equation}\label{eq:CS}
\begin{split}
&C\,D_N^{1/2}\Bigl(\int b\,\theta^2\dd\sigma\int_{\{|k|<r\}}|k|^\gamma\min\{|k|^4,|k|^2\}\,F_N\dd V\Bigr)^{1/2}\\
&\qquad\le C\,D_N^{1/2}\Bigl(\int_{\{|k|<r\}}\bigl(1+|k|^2\,\mathbf 1_{\{|k|>1\}}\bigr)\,F_{N:2}\dd v_1\dd v_2\Bigr)^{1/2} .
\end{split}
\end{equation}
\emph{The condition $\gamma\ge-4$ is just enough here, for the particles as for the equation.} With $r=\infty$ and $\int_0^\infty D_N\dd t\le C$ we get
\begin{equation}\label{eq:equi}
\Bigl|\int\Psi\dd P_N(t)-\int\Psi\dd P_N(s)\Bigr|\le C_\Psi\,|t-s|^{1/2} .
\end{equation}
The sets $\{\mathsf e\le R\}$ are compact in $\mathcal P$, and $\int\mathsf e\dd P_N(t)\le C$. So by \eqref{eq:equi}, for countably many functions \eqref{eq:cyl} that determine the weak convergence, and by a diagonal sequence there is a subsequence of $N$ for which
\begin{equation}\label{eq:Plim}
P_N(t)\to P(t)\quad\text{weakly, for all }t\ge0,\qquad P(0)=\delta_{f_0}.
\end{equation}
From now on $N$ runs through this subsequence. For a bounded continuous $\varphi$ on $\R^{3j}$ the integrals $\int\varphi\,F_{N:j}(t)$ and $\int\!\int\varphi\dd\mu^{\otimes j}\dd P_N(t)$ differ at most by $C\,\frac{j^2}N\sup|\varphi|$. So by the uniform integrability
\begin{equation}\label{eq:pij}
F_{N:j}(t)\to\pi_j(t)\quad\text{weakly in }L^1(\R^{3j}),\qquad\pi_j(t)=\int\mu^{\otimes j}\,P(t)(\dd\mu).
\end{equation}

\section{Lower semicontinuity}\label{sec:lsc}
\begin{proposition}\label{prop:lsc}
Let $Q_N$ be symmetric probability densities on $\R^{3N}$ for a sequence $N\to\infty$, for which the energies of $Q_{N:1}$ and the numbers $\frac1NH(Q_N|M^{\otimes N})$ are bounded. Let the laws of the empirical measures $\mu_V$ under $Q_N$ converge weakly to a probability measure $P$ on $\mathcal P$. Then $P$-almost every $\mu$ has a density $f$, and
\begin{itemize}
\item[(a)] $\displaystyle\liminf\frac1NH(Q_N\,|\,M^{\otimes N})\ge\int H(f\,|\,M)\,P(\dd f)$,
\item[(b)] $\displaystyle\liminf\frac14\int\!\int B_N\;\mathsf d\bigl(Q_N(V^\sigma),Q_N(V)\bigr)\dd\sigma\dd V\ge\int D(f)\,P(\dd f)$.
\end{itemize}
\end{proposition}
\begin{proof}
Let $\mu$ be random with the law $P$, and let $z_1,z_2,\dots$ be random velocities that are independent with the law $\mu$, if $\mu$ is given. We write $\E$ for the expectation. The density of $(z_1,\dots,z_j)$ is $\pi_j=\int\mu^{\otimes j}P(\dd\mu)$, and as in \eqref{eq:pij} $Q_{N:j}\to\pi_j$ weakly in $L^1$. \emph{By the law of large numbers $\mu$ is a function of $z_m,z_{m+1},\dots$ for each $m$,} up to a set of the probability zero.

(a) By \eqref{eq:super} and the lower semicontinuity of the relative entropy the left side is at least $\frac1jH(\pi_j|M^{\otimes j})$ for each $j$. By the chain rule for the relative entropy and since the $z_i$ are exchangeable
\[
\frac1jH(\pi_j\,|\,M^{\otimes j})=\frac1j\sum_{i=1}^j\E\,H(\kappa_i\,|\,M),
\]
where $\kappa_i$ is the conditional law of $z_1$ if $z_2,\dots,z_i$ are given. This is $\E[\mu\,|\,z_2,\dots,z_i]$. By the convergence theorem for martingales, for countably many test functions, $\kappa_i\to\mu$ weakly almost surely. Since the relative entropy is lower semicontinuous and not negative, $\liminf_i\E\,H(\kappa_i|M)\ge\E\,H(\mu|M)$. This is (a), and since the left side of (a) is finite, almost every $\mu$ has a density $f$.

(b) Let $B^{[n]}=\min\{|k|^\gamma,n\}\min\{b,n\}$. Since $\mathsf d$ is convex and homogeneous of degree one, Jensen's inequality for the integral over $v_{j+1},\dots,v_N$ shows for $n_N\ge n$, $j\ge2$ and $V_j=(v_1,\dots,v_j)$
\[
\int\!\int B_N\;\mathsf d\bigl(Q_N(V^\sigma),Q_N(V)\bigr)\dd\sigma\dd V\ge\int\!\int B^{[n]}\;\mathsf d\bigl(Q_{N:j}(V_j^\sigma),Q_{N:j}(V_j)\bigr)\dd\sigma\dd V_j .
\]
The exchange preserves the measure. So $Q_{N:j}(V_j^\sigma)$ converges weakly in $L^1$ too. The right side is a convex functional of the two functions, and it is lower semicontinuous for the strong convergence by Fatou's lemma. Hence it is lower semicontinuous for the weak convergence. We let $N\to\infty$ and then $n\to\infty$. So the left side of (b) is at least
\[
\frac14\int\!\int B\;\mathsf d\bigl(\pi_j(V_j^\sigma),\pi_j(V_j)\bigr)\dd\sigma\dd V_j .
\]
Let $G_j(v_1,v_2)=\E\bigl[f(v_1)f(v_2)\,\big|\,z_3,\dots,z_j\bigr]$. This is a random density on $\R^6$, the conditional density of $(z_1,z_2)$ (we choose $f$ and $G_j$ measurable in the velocities and the random variables together), and $\pi_j(V_j)=\pi_{j-2}(v_3,\dots,v_j)\,G_j(v_1,v_2)$. \emph{The collision changes only $v_1$ and $v_2$, and $\mathsf d$ is homogeneous.} So the last integral is
\[
\E\,\frac14\int\!\int B\;\mathsf d\bigl(G_j(v_1',v_2'),G_j(v_1,v_2)\bigr)\dd\sigma\dd v_1\dd v_2 .
\]
\emph{We have $G_j\to f\otimes f$ in $L^1(\R^6)$ almost surely for $j\to\infty$.} Indeed, for almost every $(v_1,v_2)$ the random variable $f(v_1)f(v_2)$ is integrable, and it is a function of $z_3,z_4,\dots$. So its conditional expectations $G_j(v_1,v_2)$ converge to it almost surely. By Fubini's theorem almost surely $G_j\to f\otimes f$ at almost every point, and since all these functions are densities, they converge in $L^1$ by Scheff\'e's lemma. With Fatou's lemma, first for the integral and then for the expectation, we get (b).
\end{proof}
\emph{What was known.} Part (a) is well known, see \cite{HM}. For kernels that lie between two multiples of $(1+|k|^2)^{\gamma/2}$ and for sequences with a bounded moment of an order larger than $2+\max\{0,\gamma\}$ part (b) is due to Erbar \cite[Proposition~5.6]{Er}, in the form that is integrated over the time, and also with a random limit. There the empirical measure itself is kept as an additional variable. For hard spheres a statement of this kind, with the energy and the entropy only, is contained in \cite[Lemma~3.5]{BBO}. If the limit is not random, (b) is due to Mischler and Mouhot \cite[Lemma~7.3]{MM}. They take $j=2$, and their proof begins in the same way. \emph{For random limits the proof above is another one. It allows the singular kernels, it needs only the energy and the entropy, and it gives the inequality at each time.} With $(\sqrt x-\sqrt y)^2$ in place of $\mathsf d(x,y)$, for singular kernels and for random limits with a finite mean Fisher information, a statement like (b) is due to Tabary \cite[Proposition~3.8]{Ta}. \emph{Before that Tabary \cite[Propositions~6.4 and~6.6]{TaL} proved it for the entropy production of the Landau equation itself,} with very soft potentials and also for a finite mean Fisher information, and got from it the inequality in the H-theorem for the mean value over the random limits \cite[Proposition~6.7]{TaL}. There too the number of the particles that one keeps tends to infinity.

\emph{In (b) the number $j$ of the particles that we keep must tend to infinity.} For $j=2$ one gets only the entropy production of the mean $\int f\otimes f\,P(\dd f)$, which can be zero for a mixture of different densities $f$ with $D(f)>0$. \emph{An example:} let $M$ be centered, let $\xi$ be uniformly distributed on $\Sph$, and $f_\xi=M\,(1+\epsilon\,(\xi\cdot v)\,\mathrm e^{-|v|^2})$ with a small $\epsilon>0$. The mean of $f_\xi\otimes f_\xi$ is $M(v)M(w)\,(1+\frac{\epsilon^2}3\,(v\cdot w)\,\mathrm e^{-|v|^2-|w|^2})$. It does not change in a collision, because $v+w$ and $|v|^2+|w|^2$ and so also $v\cdot w$ do not change. But $f_\xi$ is no Maxwellian, and so $D(f_\xi)>0$.

By Lemma~\ref{lem:entropy} and Fatou's lemma we have for the laws in \eqref{eq:Plim}
\begin{equation}\label{eq:finite}
\int_0^\infty\!\int D(f)\,P(t)(\dd f)\dd t<\infty,\qquad\sup_t\int\bigl(\mathsf e(f)+H(f\,|\,M)\bigr)\,P(t)(\dd f)<\infty .
\end{equation}

\section{The limit is a random $H$-solution}\label{sec:random}
For a density $f$ with $\mathsf e(f)<\infty$ and $D(f)<\infty$ let $F=f(v)f(w)$, $F'=f(v')f(w')$ and
\[
q_l(f)=\frac14\iiint B\,(F-F')\,\delta\Phi_l\dd\sigma\dd c\dd k .
\]
\emph{This is the right side of the weak form of the Boltzmann equation for the test function $\varphi_l$.} As in \eqref{eq:CS} the integral converges absolutely, and
\begin{equation}\label{eq:qbound}
|q_l(f)|\le C\,D(f)^{1/2}(1+\mathsf e(f))^{1/2} .
\end{equation}
For all other $\mu\in\mathcal P$ let $q_l(\mu)=0$.
\begin{proposition}\label{prop:cont}
For all functions \eqref{eq:cyl} and all $0\le s<t$
\begin{equation}\label{eq:cont}
\int\Psi\dd P(t)-\int\Psi\dd P(s)=\int_s^t\!\int\sum_l\psi_l(f)\,q_l(f)\,P(\tau)(\dd f)\dd\tau .
\end{equation}
\end{proposition}
\begin{proof}
For $0<r\le\frac12$ let $\varrho_r(|k|)$ be continuous with values in $[0,1]$, $\varrho_r=0$ for $|k|\le r$ and $\varrho_r=1$ for $|k|\ge2r$. We multiply the integrand in \eqref{eq:weakN} by $1=\varrho_r+(1-\varrho_r)$. By \eqref{eq:CS} and \eqref{eq:pairs} the integral over $[s,t]$ of the part with $1-\varrho_r$ tends to zero for $r\to0$, uniformly in $N$.

\emph{The part with $\varrho_r$ for fixed $r$.} Since $B_N$ is bounded, we can undo the exchange, and this part is $\frac12\int\!\int B_N\,\varrho_r\,\zeta\,F_N\dd\sigma\dd V$. By \eqref{eq:zeta} we make an error of at most $\frac CN$, if we replace $\zeta$ by the sum. Let $N$ be so large that $n_N\ge r^\gamma$. We integrate over $\sigma$, first over all $\sigma$ with the same angle, and get $\frac12\int\sum_l\psi_l(\mu_V)\,K^N_l(c,k)\,F_N\dd V$ with
\[
K_l^N(c,k)=\varrho_r(|k|)\,|k|^\gamma\int_{\Sph}\min\{b,n_N\}\,\langle\delta\Phi_l\rangle\dd\sigma .
\]
Let $K_l$ be the same function with $b$ in place of $\min\{b,n_N\}$. By \eqref{eq:dPhi} $|K_l^N|+|K_l|\le C\,\varrho_r\,|k|^{2+\gamma}$, and $K_l^N\to K_l$ uniformly on compact sets of $(c,k)$, because $\int(b-n_N)_+\,\theta^2\dd\sigma\to0$. The function $K_l$ is continuous, and it is zero for $k=0$. Since $F_N$ is symmetric, we can replace $K_l(v_1,v_2)$ by its mean over all pairs, which is $\frac N{N-1}\langle\mu_V\otimes\mu_V,K_l\rangle$. Since $2+\gamma<2$, we have $|\langle\mu\otimes\mu,K_l\rangle|\le C_r\,(1+\mathsf e(\mu))^{\max\{0,1+\gamma/2\}}$, where the exponent is less than one, and $\mu\mapsto\langle\mu\otimes\mu,K_l\rangle$ is continuous on the compact sets $\{\mathsf e\le R\}$. The integrals of $\mathsf e$ with respect to $P_N(\tau)$ are bounded. So the part of the integral over $\{\mathsf e>R\}$ is small for large $R$, uniformly in $N$, also if we replace the function there by a bounded continuous extension of its values on $\{\mathsf e\le R\}$ with the same bound. Hence for $N\to\infty$ the part with $\varrho_r$ tends for each $\tau$ to
\begin{equation}\label{eq:partr}
\frac12\int\sum_l\psi_l(\mu)\,\langle\mu\otimes\mu,K_l\rangle\,P(\tau)(\dd\mu),
\end{equation}
and it is bounded in $\tau$ for fixed $r$.

\emph{The limit $r\to0$.} By \eqref{eq:finite} for almost all $\tau$ we have $D(f)<\infty$ for $P(\tau)$-almost every $f$. For such an $f$ we make the exchange again, for $\theta>\epsilon$, and let $\epsilon\to0$. So
\[
\tfrac12\,\langle f\otimes f,K_l\rangle=\frac14\iiint B\,\varrho_r\,(F-F')\,\delta\Phi_l\dd\sigma\dd c\dd k .
\]
This is bounded by the right side of \eqref{eq:qbound}, and it tends to $q_l(f)$ for $r\to0$. The majorant is integrable with respect to $P(\tau)(\dd f)\dd\tau$ over $[s,t]$, by \eqref{eq:finite} and the Cauchy--Schwarz inequality. This gives \eqref{eq:cont}.
\end{proof}
The superposition theorem will give us curves that have a density only at almost all times. For them we need a lemma.
\begin{lemma}[Good times]\label{lem:good}
Let $G\subset[0,\infty)$ be a set of full measure with $0\in G$, and for $t\in G$ let $f(t)$ be a probability density with a finite energy and entropy. Suppose that $\int_0^T(D(f)+\mathsf e(f))\dd t<\infty$ for each $T$, and that for all $s<t$ in $G$ and all $\varphi\in C_c^\infty(\R^3)$
\begin{equation}\label{eq:curve}
\int\varphi\,(f(t)-f(s))\dd v=\frac14\int_s^t\!\iiint B\,(F-F')\,\bigl(\varphi(v')+\varphi(w')-\varphi(v)-\varphi(w)\bigr)\dd\sigma\dd v\dd w\dd\tau .
\end{equation}
Then $f$ has an extension to all $t\ge0$ that is an $H$-solution on $[0,\infty)$.
\end{lemma}
\begin{proof}
\emph{The energy on $G$.} The proof of Corollary~\ref{cor:cons} uses only that $D(f)$ and $\mathsf e(f)$ are integrable in time. So $\mathsf e(f(t))$ is constant on $G$. \emph{All times.} The sets $\{\mathsf e\le R\}$ are compact in $\mathcal P$, and by \eqref{eq:curve} the integrals of each $\varphi$ are uniformly continuous on bounded parts of $G$. So there is a weakly continuous curve $\mu(t)$ in $\mathcal P$ for $t\ge0$ with a bounded energy and $\mu(t)=f(t)\dd v$ for $t\in G$. \emph{The entropy.} We use the proof of the chain rule (Theorem~\ref{thm:chain}) on $[s,t]$ for $s<t$ in $G$. In Lemma~\ref{lem:cfixed} only the convolutions $g_\delta*\mu(\tau)$ and the current at almost all times occur, and at the end $H(g_\delta*f)\to H(f)$ for $\delta\to0$ is used only at the times $s$ and $t$. So $H(f(t))+\int_s^tD(f)\dd\tau=H(f(s))$ for $s<t$ in $G$. In particular the entropies are bounded on $G$. The energies are bounded too, and the entropy relative to a fixed Gaussian is lower semicontinuous for the weak convergence of probability measures, and infinite if there is no density. So $\mu(t)$ has a density $f(t)$ with a finite entropy for all $t\ge0$. (The density is a Borel function of the measure with values in $L^1(\R^3)$, see the proof of Proposition~\ref{prop:super}. So $t\mapsto f(t)\in L^1(\R^3)$ is a Borel function, and there is a version of $f$ that is measurable in $(t,v)$.) By continuity \eqref{eq:curve} holds for all $s<t$.
\end{proof}
\begin{proposition}[Superposition]\label{prop:super}
There is a probability measure $\Theta$ on $C([0,\infty);\mathcal P)$ such that for each $t\ge0$ the law of $f(t)$ under $\Theta$ is $P(t)$, and $\Theta$-almost every curve is an $H$-solution of the Boltzmann equation on $[0,\infty)$ with $f(0)=f_0$.
\end{proposition}
\begin{proof}
Let $\varphi_1,\varphi_2,\dots$ be functions in $C_c^\infty(\R^3)$ such that for each $\varphi\in C_c^\infty(\R^3)$ a subsequence converges to $\varphi$ in $C^2$, with the supports in one ball. The map $J(\mu)=(\langle\mu,\varphi_l\rangle)_{l\ge1}$ from $\mathcal P$ to $\R^\infty$ is continuous and injective. So $J(\mathcal P)$ is a Borel set, and the inverse map is a Borel map. The map $f\mapsto f\dd v$ from the set of the probability densities in $L^1(\R^3)$ to $\mathcal P$ is continuous and injective too. So the set of the $\mu$ with a density is a Borel set, and the density is a Borel function of $\mu$ with values in $L^1(\R^3)$. By Fatou's lemma $D$ is lower semicontinuous on $L^1(\R^3)$. So the functions $q_l$ are Borel functions on $\mathcal P$, because $q_l$ is the limit of the functions $\frac12\langle\mu\otimes\mu,K_l\rangle$ for $r=\frac1i\to0$, where $D$ and $\mathsf e$ are finite.

Let $0<T<\infty$. By \eqref{eq:cont} the laws $J_\#P(t)$ on $\R^\infty$ solve the continuity equation for the vector field with the components $q_l\circ J^{-1}$ on $J(\mathcal P)$ and $0$ elsewhere, tested with smooth functions of finitely many coordinates. (In \cite{AT} the test functions are only in $C^1$. By approximation this is the same, because the coordinates $\langle\mu,\varphi_l\rangle$ are bounded.) By \eqref{eq:qbound} and \eqref{eq:finite} each component is integrable over $[0,T]$. The laws $J_\#P(t)$ depend weakly continuously on $t$ by \eqref{eq:equi}. So by the superposition theorem of Ambrosio and Trevisan \cite[Theorem~7.1]{AT} there is a probability measure on $C([0,T];\R^\infty)$ with these laws at the times $t\in[0,T]$ (for $t=0$ and $t=T$ by continuity), for which almost every curve $x$ is absolutely continuous in each coordinate and solves $\dot x_l=q_l(J^{-1}(x))$ for almost all $t$. We do this on the intervals $[i,i+1]$, $i=0,1,2,\dots$, and join the measures at the times $i$: if $x(i)$ is given, we choose the curves on both sides independently, with their conditional laws. So we get a measure on $C([0,\infty);\R^\infty)$.

\emph{Almost every curve is an $H$-solution.} By Fubini's theorem and \eqref{eq:finite} for almost every curve there is a set $G\subset[0,\infty)$ of full measure such that for $t\in G$ we have $x(t)=J(f(t))$ with a density $f(t)$ with finite energy and entropy, and such that $\int_0^T(D(f)+\mathsf e(f))\dd t<\infty$ for all $T$. Since $P(0)=\delta_{f_0}$, we may suppose that $0\in G$ and $f(0)=f_0$. By approximation the equations for the coordinates $\langle\mu,\varphi_l\rangle$ give \eqref{eq:curve} for all $s<t$ in $G$ and all $\varphi\in C_c^\infty(\R^3)$. So Lemma~\ref{lem:good} gives an $H$-solution. Since $\{\mathsf e\le R\}$ is compact, $J$ is a homeomorphism there, and so $x(t)$ is the image of this $H$-solution for all $t\ge0$.
\end{proof}

\section{Proof of the theorems}\label{sec:proofs}
\emph{The method is the one of Mischler and Mouhot} \cite[Section~7.2]{MM}, \emph{in Erbar's form for random limits} \cite[Section~5]{Er}: for $N\to\infty$ the entropy balance of the particles becomes an inequality for the mean value over the random limits. Each random limit satisfies the opposite inequality, and so there is equality everywhere. (There the particles live on the sphere of a fixed momentum and energy. The uniqueness is used only at the end, to see that the limit is not random.) \emph{There is one difference.} Erbar writes the equations as gradient flows. So a third term occurs in the balance, the action of the curve, which is lower semicontinuous too \cite[(5.7), (5.8) and~(5.13)]{Er}, and a curve in the limit solves the Boltzmann equation because the sum of all terms is zero on it. We have shown in Section~\ref{sec:random} that the curves in the limit are solutions, and so we need only the entropy and its production, as in \cite{MM}. \emph{New is that the opposite inequality is true for the singular kernels:} each $H$-solution satisfies the H-theorem with equality (Theorem~\ref{thm:main}).

\emph{The entropy and the relative entropy.} The function $\log M$ is a linear combination of $1$, $v$ and $|v|^2$. By the first two parts of \eqref{eq:initial} the mean momentum of the particles converges to the one of $f_0$. So by \eqref{eq:cons}
\begin{equation}\label{eq:rel}
H_N(t)-\frac1NH(F_N(t)\,|\,M^{\otimes N})=\int F_{N:1}(0)\log M\dd v\longrightarrow\int f_0\log M\dd v=H(M),
\end{equation}
and for each $H$-solution $f$ with $f(0)=f_0$ we have $H(f(t))-H(f(t)|M)=H(M)$, because mass, momentum and energy are constant (Corollary~\ref{cor:cons}). So Proposition~\ref{prop:lsc}(a) is true with $H_N(t)$ and $H(f(t))$ too.
\begin{proof}[Proof of Theorem~\ref{thm:limit}]
Let $P(t)$ be as in \eqref{eq:Plim}, and let $\Theta$ be as in Proposition~\ref{prop:super}. By Theorem~\ref{thm:main} $\Theta$-almost every $f$ satisfies the H-theorem with \emph{equality.} So with Proposition~\ref{prop:lsc}, Fatou's lemma and Lemma~\ref{lem:entropy}
\begin{equation}\label{eq:end}
\begin{split}
H(f_0)&=\int\Bigl(H(f(t))+\int_0^tD(f(\tau))\dd\tau\Bigr)\Theta(\dd f)\\
&\le\liminf H_N(t)+\liminf\int_0^tD_N\dd\tau\\
&\le\limsup\Bigl(H_N(t)+\int_0^tD_N\dd\tau\Bigr)\le\lim H_N(0)=H(f_0).
\end{split}
\end{equation}
So everywhere there is equality, and both terms converge: $H_N(t)\to\int H(f(t))\,\Theta(\dd f)$ and $\int_0^tD_N\dd\tau\to\int_0^t\!\int D(f)\,\Theta(\dd f)\dd\tau$ for each $t$. Since $\liminf D_N(\tau)\ge\int D(f(\tau))\,\Theta(\dd f)$ for each $\tau$, it follows that $D_N\to\int D(f)\,\Theta(\dd f)$ in $L^1(0,t)$ for each $t<\infty$. The functions $H_N$ do not increase, and their limit is continuous. So the convergence of $H_N$ is uniform on $[0,T]$. For the uniform convergence on $[0,\infty)$ we note that by \eqref{eq:rel} $H_N(t)\ge H(M)-o(1)$, where $o(1)$ does not depend on $t$, and that $\int H(f(t))\,\Theta(\dd f)\to H(M)$ for $t\to\infty$, by Theorem~\ref{thm:equi} and monotone convergence. By Lemma~\ref{lem:entropy} the integral of $D_N$ over $[t,\infty)$ is at most $H_N(t)-H(M)+o(1)$, and this is small for large $t$ and $N$. So $D_N$ converges in $L^1(0,\infty)$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:relax}]
Let $\mathcal S$ be the set of all $H$-solutions $f$ on $[0,\infty)$ with $f(0)=f_0$. \emph{We show}
\begin{equation}\label{eq:allS}
\sup_{f\in\mathcal S}H(f(t))\to H(M)\qquad(t\to\infty).
\end{equation}
Otherwise there are $\varepsilon>0$, $t_i\to\infty$ and $f_i\in\mathcal S$ with $H(f_i(t_i))\ge H(M)+\varepsilon$. By Corollary~\ref{cor:alltimes}, used for the sequence $f_i$ with the constant initial state $f_0$, there are a subsequence and an $f\in\mathcal S$ with $\sup_t|H(f_i(t))-H(f(t))|\to0$. But $H(f(t_i))\to H(M)$ by Theorem~\ref{thm:equi}, a contradiction.

So there is a time $T$ that depends only on $\varepsilon$, $f_0$ and the kernel $B$ with $H(f(T))\le H(M)+\frac\varepsilon4$ for all $f\in\mathcal S$. If the theorem were false for this $T$, then there would be sequences $N_i\to\infty$ and $n_i\to\infty$ and times $t_i\ge T$ for which the relative entropy per particle of the system with $N_i$ particles and the cut-off $n_i$ is larger than $\varepsilon$ at the time $t_i$. By Lemma~\ref{lem:entropy} and \eqref{eq:rel} it does not increase in time, and so it is larger than $\varepsilon$ at the time $T$ too. But by Theorem~\ref{thm:limit}, used for this sequence, and by \eqref{eq:rel}, for a subsequence it tends at the time $T$ to $\int H(f(T))\,\Theta(\dd f)-H(M)\le\frac\varepsilon4$. This is a contradiction. The bound for the marginals follows from \eqref{eq:super} and the inequality of Csisz\'ar, Kullback and Pinsker.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:chaos}]
For $t\le T$ every $\Theta$ in Theorem~\ref{thm:limit} gives $P(t)=\delta_{f(t)}$. So we need no subsequence, and $H_N(t)\to H(f(t))$, uniformly on $[0,T]$, or on $[0,\infty)$ if $T=\infty$. Let $t_N\in[0,T]$. It is enough to consider sequences with a limit $t_*\le\infty$. \emph{If $t_*<\infty$,} then $P_N(t_N)\to\delta_{f(t_*)}$ by \eqref{eq:equi}, and $H_N(t_N)\to H(f(t_*))$. By \eqref{eq:super} and \eqref{eq:rel}
\[
\limsup H\bigl(F_{N:j}(t_N)\,\big|\,M^{\otimes j}\bigr)\le j\,H(f(t_*)\,|\,M)=H\bigl(f(t_*)^{\otimes j}\,\big|\,M^{\otimes j}\bigr) .
\]
Since $F_{N:j}(t_N)\to f(t_*)^{\otimes j}$ weakly in $L^1$, this gives strong convergence in $L^1(\R^{3j})$, as in the proof of Corollary~\ref{cor:stability}, which is true in each dimension and for the relative entropy. Also $f(t_N)\to f(t_*)$ in $L^1$. \emph{If $t_*=\infty$,} then by Theorem~\ref{thm:relax} and Theorem~\ref{thm:equi} both $F_{N:j}(t_N)$ and $f(t_N)^{\otimes j}$ tend to $M^{\otimes j}$ in $L^1$, and $P_N(t_N)\to\delta_M$.
\end{proof}

\emph{The Landau equation.} Let now $B_N=\min\{|k|^\gamma,n_N\}\,b_N(\theta)$ with bounded functions $b_N$ that satisfy \eqref{eq:grazing}.
\begin{proof}[Proof of Theorem~\ref{thm:landau}]
We tell only what changes. \emph{Sections~\ref{sec:particles} and~\ref{sec:law}:} the numbers $\int b_N\,\theta^2\dd\sigma$ are bounded, and nothing changes.

\emph{Proposition~\ref{prop:lsc}(b)} with $D_L$ in place of $D$. After Jensen's inequality we have the functions $Q_{N:j}(c,k,Z)$, $Z=(v_3,\dots,v_j)$, which are even in $k$ and converge weakly in $L^1$ to $\pi_j$. For the limit $N\to\infty$ we use part (iii) of the proof of Corollary~\ref{cor:grazing}, with test functions that depend also on $Z$. (On their support $|k|$ is bounded below, and so $\min\{|k|^\gamma,n_N\}=|k|^\gamma$ for large $N$.) So the limit inferior is at least $2\int|k|^\gamma\frac{|X\pi_j|^2}{\pi_j}\dd c\dd k\dd Z$, where $X=k\times\nabla_k$. If this is infinite for one $j$, there is nothing to prove. Otherwise $X\pi_j=\pi_{j-2}(Z)\,XG_j$ for almost every $Z$, because $X$ acts only on $k$. (We test with products of a function of $Z$ and one of countably many functions of $(c,k)$.) So by Fubini's theorem the integral is $\E$ of the same functional of $G_j$. This functional is a supremum of continuous linear functionals on $L^1$, see the proof of Corollary~\ref{cor:grazing}. So it is lower semicontinuous, and the limit $j\to\infty$ is as before.

\emph{Proposition~\ref{prop:cont}.} Here $K_l=4\,\varrho_r\,|k|^\gamma\,X\cdot X\Phi_l$. Indeed $\langle\delta\Phi_l\rangle=\frac14\theta^2\,X\cdot X\Phi_l+O(\theta^3)$, uniformly on compact sets of $(c,k)$ (Section~\ref{sec:grazing}), and with \eqref{eq:grazing} $K_l^N\to K_l$ uniformly on compact sets. The numbers $q_l(f)$ are the right side of the weak form of the Landau equation, and they are bounded by $C\,D_L(f)^{1/2}(1+\mathsf e(f))^{1/2}$. \emph{Lemma~\ref{lem:good}.} The chain rule is Theorem~\ref{thm:landauU}(a), and its proof uses the densities in the same way.

The rest does not change, because the theorems in Part~\ref{part:pde} that we use hold for the Landau equation too.
\end{proof}

\subsection*{No cut-off at all}
\emph{In Theorems~\ref{thm:limit}, \ref{thm:relax} and~\ref{thm:chaos} we may also take $n_N=\infty$.} Let $F_N^{(n)}$ be the solution of \eqref{eq:master} for the cut-off $n$ and the initial state $F_N(0)$, and let $D_N^{(n)}$ be its entropy production per particle.
\begin{lemma}[Fixed $N$, no cut-off]\label{lem:fixedN}
For $n\to\infty$ the functions $F_N^{(n)}(t)$ converge in $L^1(\R^{3N})$ for each $t\ge0$. The limits $F_N(t)$ are symmetric probability densities, for which the law of $(\sum v_i,|V|^2)$ is constant, and they are given by a semigroup on $L^1(\R^{3N})$. Let $D_N(t)$ be the integral \eqref{eq:DN} for $F_N(t)$ with $B$ in place of $B_N$. Then
\begin{equation}\label{eq:nocut}
H_N(t)+\int_s^tD_N(\tau)\dd\tau\le H_N(s)\qquad\text{for all }0\le s<t .
\end{equation}
\end{lemma}
\begin{proof}
A collision does not change $M^{\otimes N}$. So in the Hilbert space $L^2(M^{\otimes N}\dd V)$ the function $u=F_N^{(n)}/M^{\otimes N}$ solves the equation $\partial_tu=-A_nu$ with a bounded operator $A_n$. By the exchange $A_n$ is symmetric, and with $k_{ij}=v_i-v_j$ its quadratic form is
\[
\langle u,A_nu\rangle=\frac1{2(N-1)}\sum_{i<j}\int\!\int\min\{|k_{ij}|^\gamma,n\}\min\{b,n\}\,|u(V^{ij,\sigma})-u(V)|^2\,M^{\otimes N}\dd\sigma\dd V .
\]
\emph{These forms increase with $n$.} For $u\in C_c^\infty(\R^{3N})$ they are bounded, because $|u(V^{ij,\sigma})-u(V)|\le C\,\theta\,|k_{ij}|$ and $2+\gamma>-3$. So by the theorem on the monotone convergence of quadratic forms \cite{Si} there is a self-adjoint operator $A\ge0$ such that $\mathrm e^{-tA_n}u\to\mathrm e^{-tA}u$ for all $u$ in this space and all $t\ge0$. The operators $\mathrm e^{-tA_n}$ are contractions also for the norm of $L^1(M^{\otimes N}\dd V)$, and $L^2$ is dense there, because the measure is finite. So they converge in $L^1(M^{\otimes N}\dd V)$ too, and this is the first statement. The mass, the symmetry and the law of $(\sum v_i,|V|^2)$ are the same for the limit. If we begin at the time $s$ with $F_N(s)$, then the limit at the time $t$ is $F_N(t)$. The entropy is lower semicontinuous, because the law of $|V|^2$ is constant. So \eqref{eq:nocut} follows from Lemma~\ref{lem:entropy} and Fatou's lemma, first for $D_N^{(n)}$ and then for the integral over the time.
\end{proof}
By the lemma \eqref{eq:cons} and \eqref{eq:rel} are true for $F_N$.

\emph{The equation for $F_N$.} For all symmetric $\phi\in C_c^\infty(\R^{3N})$ and all $0\le s<t$
\begin{equation}\label{eq:weakmaster}
\begin{split}
&\int\phi\,\bigl(F_N(t)-F_N(s)\bigr)\dd V\\
&\qquad=-\frac N4\int_s^t\!\int\!\int B\,\bigl(F_N(V^\sigma)-F_N(V)\bigr)\bigl(\phi(V^\sigma)-\phi(V)\bigr)\dd\sigma\dd V\dd\tau .
\end{split}
\end{equation}
\emph{This is the weak form of the master equation \eqref{eq:master} with the kernel $B$,} after the exchange and with the symmetry of $F_N$. By \eqref{eq:nocut} and as in \eqref{eq:CS} the integral converges absolutely. The proof is the one of Proposition~\ref{prop:cont}: for the functions $F_N^{(n)}$ the part of the integral with $|k|<r$ is small for small $r$, uniformly in $n$, and in the other part we undo the exchange and let $n\to\infty$. (Without the exchange the integral need not converge absolutely for $\gamma<-2$, even if we first take the mean over the $\sigma$ with the same angle. An example is $N=2$ and a density that is equal to $a(c)\,|k|^{-5-\gamma}$ for small $|k|$. No collision changes it.) \emph{We do not claim that $F_N$ is the only solution of \eqref{eq:weakmaster}.} It is the one that we get if the cut-off is removed.

\emph{Theorem~\ref{thm:relax}} holds for $F_N$, because it holds for all $N\ge N_0$ and $n\ge n_0$ with numbers that do not depend on each other, and the relative entropy is lower semicontinuous for $n\to\infty$.

\emph{Theorem~\ref{thm:limit}.} For each $N$ we choose a number $n_N\ge N$ so large that at the first $N$ rational times $F_N$ and $F_N^{(n_N)}$ differ at most by $\frac1N$ in the norm of $L^1(\R^{3N})$. By \eqref{eq:equi}, which is true for $F_N$ too, the laws of the empirical measures under $F_N(t)$ and under $F_N^{(n_N)}(t)$ have the same limits $P(t)$, for all $t\ge0$. So we have Proposition~\ref{prop:super} for $P(t)$. Proposition~\ref{prop:lsc} and its proof are also true for $n_N=\infty$. So \eqref{eq:end} and the rest of the proof of Theorem~\ref{thm:limit} hold for $F_N$ itself, with \eqref{eq:nocut} in place of Lemma~\ref{lem:entropy}. The proof of Theorem~\ref{thm:chaos} does not change.

\section{Hard spheres, hard potentials and Maxwell molecules}\label{sec:hard}
In this section $B=|k|^\gamma\,b(\theta)$ with $0\le\gamma\le1$, where $b$ is as in \eqref{eq:class} and $\int b\dd\sigma<\infty$. For $\gamma=1$ and $b=1$ these are hard spheres, and for $\gamma=0$ Maxwell molecules with a cut-off. \emph{We use the kernel $B$ itself in \eqref{eq:master}, and do not cut it off any further.} A collision does not change $|V|$, and on the set $\{|V|\le R\}$ the total rates of the collisions are bounded. So \eqref{eq:master} has exactly one solution $F_N\in C([0,\infty);L^1(\R^{3N}))$, and Section~\ref{sec:particles} holds for it: for Lemma~\ref{lem:entropy} we restrict the initial states, also the ones in its proof, to the set $\{|V|\le R\}$, which the collisions do not leave, and let $R\to\infty$.

\subsection{The Boltzmann equation}
\emph{All densities of one particle in this section have the mass $1$.} For a density $f$ with a finite energy let $Q(f)(v)=\iint B\,(F'-F)\dd\sigma\dd w$. We have $\|Q(f)\|_{L^1}\le C\,(1+\mathsf e(f))$, because $\gamma\le2$. A \emph{conservative solution} is a function $f\in C([0,\infty);L^1(\R^3))$, $f\ge0$, with $\int f(t)\dd v=1$ and $f(t)-f(0)=\int_0^tQ(f)\dd\tau$ and $\mathsf e(f(t))\le\mathsf e(f(0))<\infty$ for all $t$.
\begin{lemma}[Known facts]\label{lem:facts}
Let $f_0$ be a probability density with a finite energy and entropy.
\begin{itemize}
\item[(i)] There is exactly one conservative solution $f$ with $f(0)=f_0$. Its momentum and its energy are constant.
\item[(ii)] It satisfies $H(f(t))+\int_s^tD(f)\dd\tau=H(f(s))$ for all $0\le s<t$.
\item[(iii)] If $\gamma>0$, then for each $q\ge0$ and each $t_0>0$ the moment $\int|v|^q f(t)\dd v$ is bounded for $t\ge t_0$, by a number that depends only on $q$, $t_0$, $B$ and the energy of $f_0$. If $\gamma=0$, then $\limsup_{t\to\infty}\int_{\{|v|\ge\rho\}}|v|^2f(t)\dd v\to0$ for $\rho\to\infty$.
\end{itemize}
\end{lemma}
For $\gamma>0$ parts (i) and (iii) are due to Lu and Mouhot \cite[Theorems~1.3 and~1.5]{LMa}, also for measures (see \cite[Theorem~1.2]{LM} for both in one theorem). Before that Mischler and Wennberg \cite[Theorem~1.1]{MW} proved (i) for continuous $b$, and the moments are due to Desvillettes and to Wennberg. The uniqueness is proved there for solutions with a constant energy. \emph{The energy of a conservative solution is constant,} see also \cite[Theorem~1.5(b)]{LMa}. It cannot decrease: for $R>0$ let $\phi(x)=\frac x{1+x/R}$. This function is concave and increasing, and $0\le\phi(x)\le x$. So for $x,y,x',y'\ge0$ with $x'+y'=x+y$ we have
\[
\phi(x')+\phi(y')\ge\phi(x+y)\ge\phi(x)+\phi(y)-\min\{x,y\}.
\]
We use $\phi(|v|^2)$ as a test function. In a collision the sum $\phi(|v|^2)+\phi(|w|^2)$ decreases at most by $\phi(x)+\phi(y)-\phi(x+y)$ with $x=|v|^2$ and $y=|w|^2$. This number lies between $0$ and $\min\{|v|^2,|w|^2\}$, and it tends to zero for $R\to\infty$. Since $|k|^\gamma\min\{|v|^2,|w|^2\}\le4\,(1+|v|^2)(1+|w|^2)$, dominated convergence gives $\mathsf e(f(t))\ge\mathsf e(f(0))$. So the energy is constant, and $f$ is continuous in $t$ also in the norm of $L^1$ with the weight $1+|v|^2$. The momentum is constant too, by the same argument with the test functions $v\,(1+|v|^2/R)^{-1}$, which change in a collision at most by $C\,|k|$.

For $\gamma=0$ the operator $Q$ is locally Lipschitz continuous in $L^1(\R^3)$, and so (i) is elementary. Part (iii) for $\gamma=0$ is Proposition~\ref{prop:tight}, whose proof holds for $\gamma=0$ too. Indeed, $f$ satisfies the weak form \eqref{eq:curve} of the equation, $D(f)$ is integrable over $[0,\infty)$ by (ii), and the powers in that proof, $|k|^{2+\gamma}$, $K^{2+\gamma}|v|^{-4-\gamma}\le K^{-2}$ for $|v|\ge K$, and $R^{-8}\le|v|^{-4}\le|v|^\gamma$ for $1\le|v|\le R^2$, need only $-4\le\gamma\le0$. (For Maxwell molecules the convergence of $f(t)$ to $M$ is due to Tanaka \cite{Tan}.) Part (ii) is due to Lu \cite{Lu}. \emph{It holds from the time $0$ on, and nothing but a finite energy and entropy is supposed. In Section~\ref{sec:Hparticles} we show that it also follows from the particles.} The condition on the energy in (i) is necessary for $\gamma>0$: there are other solutions, whose energy increases \cite{LW}.

We need that $H(f(t))$ tends to its minimum, and we show it with the method in Sections~\ref{sec:chain} and~\ref{sec:equi}. We use the notation there: $F^R(c,k)=F(c,Rk)$ for a rotation $R\in SO(3)$, $w_R(k)=|k|^\gamma\,h(k,R)$, where $h(k,R)$ is $\frac b{b_0}$ at the angle between $k$ and $Rk$ (and $1$ where $b_0=0$), with $\frac1{C_b}\le h\le C_b$ and $h(Rk,R)=h(k,R)=h(-k,R)$, the measure $\nu$ on $SO(3)$ that belongs to $b_0$, here with $\nu(SO(3))=\int b_0\dd\sigma<\infty$, the Gaussians $p(c)$ and $q(k)$ of the widths of the order $\delta$, $\mathcal Gu=(p\otimes q)*u$, and for a function $F\ge0$ with $\iint(1+|k|^2)\,F\dd c\dd k<\infty$ and a function $U(c,k)$, both even in $k$,
\[
F_\delta=\mathcal GF,\qquad D_R(F)=\iint w_R\;\mathsf d(F,F^R)\dd c\dd k,\qquad\mathcal A_R(F,U)=\iint\frac{U^2}{w_R\,\Lambda(F,F^R)}\dd c\dd k .
\]
Let $\overline U(c,k)$ be the mean of $U(c,\cdot)$ over the sphere with the radius $|k|$, $U_1=U\,\mathbf 1_{\{|k|\ge\delta\}}$, $U_2=(U-\overline U)\,\mathbf 1_{\{|k|<\delta\}}$, and $U_\delta=\mathcal GU_1+\mathcal GU_2$.
\begin{proposition}[One rotation, hard potentials]\label{prop:onehard}
Let $0\le\gamma<3$ and $0<\delta\le1$, and for (b) let $\mathcal A_R(F,U)$ be finite. With a constant $C$ that depends only on $\gamma$ and $C_b$
\[
\text{(a)}\quad D_R(F_\delta)\le C\,D_R(F),\qquad\qquad\text{(b)}\quad\mathcal A_R(F_\delta,U_\delta)\le C\,\mathcal A_R(F,U).
\]
\end{proposition}
\begin{proof}
For the soft potentials this is Proposition~\ref{prop:one}. \emph{There the small $|k|$ after the convolution are the difficulty. Here it is the small $|k'|$ before the convolution, where the weight $|k'|^\gamma$ is small.} We have
\begin{equation}\label{eq:hcosh}
\mathcal Gu(c,k)=q(k)\iint p(c-c')\,\mathrm e^{-|k'|^2/4\delta^2}\cosh\Bigl(\frac{k\cdot k'}{2\delta^2}\Bigr)u(c',k')\dd c'\dd k'
\end{equation}
for $u$ even in $k$, and we may replace $\cosh$ by $\cosh-1$, if the mean of $u(c',\cdot)$ over the spheres is zero. For $|k'|<\delta$ we have $\cosh z-1\le\frac12z^2\,\mathrm e^{|z|}\le C\,|k|^2|k'|^2\delta^{-4}\,\mathrm e^{|k|/2\delta}$.

(a) Let $F_1=F\,\mathbf 1_{\{|k|\ge\delta\}}$ and $F_2=F\,\mathbf 1_{\{|k|<\delta\}}$. Since $\mathsf d$ is convex and homogeneous, it is subadditive, and so $D_R(F_\delta)\le D_R(\mathcal GF_1)+D_R(\mathcal GF_2)$. \emph{The part $F_1$.} By Jensen's inequality $\mathsf d(\mathcal GF_1,\mathcal GF_1^R)\le\mathcal G\,\mathsf d(F_1,F_1^R)$, and the convolution of $|k|^\gamma$ with $q$ is at most $C\,(|k'|^\gamma+\delta^\gamma)\le2C\,|k'|^\gamma$ for $|k'|\ge\delta$. \emph{The part $F_2$.} The mean of $F_2-F_2^R$ over the spheres is zero. Let $N_<(c)$ be the integral of $p(c-c')\,F(c',k')$ over $\{|k'|<\delta\}$. By \eqref{eq:mean} and the Cauchy--Schwarz inequality
\[
|\mathcal GF_2-\mathcal GF_2^R|^2\le C\,q(k)^2\,\frac{|k|^4}{\delta^8}\,\mathrm e^{|k|/\delta}\;N_<(c)\iint_{\{|k'|<\delta\}}p(c-c')\,|k'|^4\,\mathsf d(F,F^R)(c',k')\dd c'\dd k' ,
\]
and $\mathcal GF_2$ and $\mathcal GF_2^R$ are at least $\mathrm e^{-1/4}q(k)N_<(c)$. If $N_<(c)=0$ for one $c$, then $F=0$ almost everywhere on $\{|k'|<\delta\}$, and so $F_2=0$ (and $U_2=0$ in (b)). Otherwise $N_<$ cancels, if we divide by $\Lambda(\mathcal GF_2,\mathcal GF_2^R)$. We multiply by $|k|^\gamma$ and integrate over $k$. This gives $C\,\delta^{\gamma-4}$ times the integral of $|k'|^4\,\mathsf d(F,F^R)$ over $\{|k'|<\delta\}$, and there $\delta^{\gamma-4}|k'|^4\le|k'|^\gamma$.

(b) \emph{The part $U_1$.} By Jensen's inequality $(\mathcal GU_1)^2/\Lambda(F_\delta,F_\delta^R)\le\mathcal G\bigl(U_1^2/\Lambda(F,F^R)\bigr)$, and the convolution of $|k|^{-\gamma}$ with $q$ is at most $C\,|k'|^{-\gamma}$ for $|k'|\ge\delta$, because $\gamma<3$. \emph{The part $U_2$.} By the Cauchy--Schwarz inequality and \eqref{eq:mean} the square of the integral of $p(c-c')\,|k'|^2\,|U|$ over $\{|k'|<\delta\}$ is at most $C\,\delta^{4+\gamma}N_<(c)$ times the integral $A_<(c)$ of $p(c-c')\,\frac{U^2}{w_R\Lambda(F,F^R)}$ over the same set, since $|k'|^4w_R\le C\,\delta^{4+\gamma}$ there. The same is true for $U_2$ in place of $U$. With $\Lambda(F_\delta,F_\delta^R)\ge\mathrm e^{-1/4}q(k)N_<(c)$ we get
\[
\iint\frac{(\mathcal GU_2)^2}{w_R\,\Lambda(F_\delta,F_\delta^R)}\dd c\dd k\le C\,\delta^{4+\gamma}\int|k|^{-\gamma}\,q(k)\,\frac{|k|^4}{\delta^8}\,\mathrm e^{|k|/\delta}\dd k\int A_<(c)\dd c\le C\,\mathcal A_R(F,U),
\]
because the integral over $k$ is $C\,\delta^{-4-\gamma}$.
\end{proof}
\begin{proposition}[The entropy tends to its minimum]\label{prop:hardequi}
Let $f$ be the conservative solution with $f(0)=f_0$, and let $f_\delta=g_\delta*f$ with the Gaussian density $g_\delta$ with the variance $\delta^2$. Then with a constant $C$ that depends only on $\gamma$ and $C_b$
\begin{equation}\label{eq:hscale}
|H(f_\delta(t))-H(f_\delta(s))|\le C\int_s^tD(f)\dd\tau\qquad\text{for all }1\le s<t,\ 0<\delta\le1,
\end{equation}
and $H(f(t))\to H(M)$ for $t\to\infty$.
\end{proposition}
\begin{proof}
\emph{The estimate \eqref{eq:hscale}.} Let $t\ge1$ and let $\delta$ be fixed. The integral of $(1+|v|^2)\,|Q(f(t))|$ is bounded, for $\gamma>0$ by Lemma~\ref{lem:facts}(iii), and for $\gamma=0$ by the energy. Since half of the mass of $f(t)$ lies in a fixed ball, $f_\delta$ is bounded from below by a Gaussian. So $|\log f_\delta|\le C_\delta\,(1+|v|^2)$, and we can calculate, with $\varphi=g_\delta*\log f_\delta$ and $\Phi(c,k)=\varphi(c+\frac k2)+\varphi(c-\frac k2)=(\mathcal G\log F_\delta)(c,k)$,
\[
\frac{\dd}{\dd t}H(f_\delta)=\int\varphi\,Q(f)\dd v=\frac14\int\nu(\dd R)\iint U\,(\Phi^R-\Phi)\dd c\dd k,\qquad U=w_R\,(F-F^R).
\]
All integrals converge absolutely, because $\nu$ is finite. So we can move $\mathcal G$ from $\log F_\delta$ to $U$. On $\{|k|<\delta\}$ we can first subtract $\overline U$, because the integral of $\Phi^R-\Phi$ over each sphere $|k|=\mathrm{const}$ is zero. Hence
\[
\frac{\dd}{\dd t}H(f_\delta)=\frac14\int\nu(\dd R)\iint U_\delta\,\log\frac{F_\delta^R}{F_\delta}\dd c\dd k .
\]
We have $\Lambda(x,y)\log^2\frac xy=\mathsf d(x,y)$. So by the Cauchy--Schwarz inequality and Proposition~\ref{prop:onehard} the inner integral is at most $(\mathcal A_R(F_\delta,U_\delta)\,D_R(F_\delta))^{1/2}\le C\,(\mathcal A_R(F,U)\,D_R(F))^{1/2}=C\,D_R(F)$, and $\frac14\int D_R(F)\,\nu(\dd R)=D(f)$.

\emph{The limit in time.} This is the proof of Theorem~\ref{thm:equi}, and it is simpler here, because by Lemma~\ref{lem:facts}(iii) no energy can escape to infinity. \emph{First we show that $f(t)\dd v\to M\dd v$ weakly.} Let $t_n\to\infty$. For a subsequence $f(t_n)\dd v\to f_\infty\dd v$ weakly. Since $\int_1^\infty D(f)\dd t<\infty$ and $\|Q(f)\|_{L^1}\le C$, there are $s_n\ge t_n$ with $s_n-t_n\to0$, $D(f(s_n))\to0$ and $f(s_n)-f(t_n)\to0$ in $L^1$. The functional $D$ is lower semicontinuous under this convergence, as in Section~\ref{sec:lsc}. So $D(f_\infty)=0$, that is, $F_\infty=F_\infty^R$ for $\nu$-almost every $R$, and as in the proof of Corollary~\ref{cor:steady} $f_\infty$ is a Maxwellian. By Lemma~\ref{lem:facts}(iii) it has the momentum and the energy of $f_0$, and so $f_\infty=M$. \emph{Now the entropy.} Let $\varepsilon>0$. We choose $s\ge1$ such that the right side of \eqref{eq:hscale} is at most $\varepsilon$ for all $t>s$, and then $\delta$ with $H(f(s))\le H(f_\delta(s))+\varepsilon$. By Lemma~\ref{lem:facts}(ii) $H(f(t))\le H(f(s))\le H(f_\delta(t))+2\varepsilon$ for $t>s$. For $t\to\infty$ we have $f_\delta(t)\to g_\delta*M$ at each point. These functions are bounded and their energies are bounded, and so $H(f_\delta(t))\to H(g_\delta*M)\le H(M)$. Hence $\limsup H(f(t))\le H(M)+2\varepsilon$. On the other hand $H(f(t))-H(M)=H(f(t)\,|\,M)\ge0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:hard}}
\emph{The equation for the laws $P_N(t)$.} The functions $\varphi_l$ are bounded. So $|\zeta|\le C$, and the error in the second part of \eqref{eq:zeta} is at most $\frac CN$. Since $\int b\dd\sigma<\infty$ and $\gamma\le1$, the integral $\frac12\int\!\int B\,|\zeta|\,F_N\dd\sigma\dd V$ is at most $C\int(1+|k|)\,F_{N:2}\dd v_1\dd v_2\le C$. We use \eqref{eq:weakN}, before the exchange, on the sets $\{|V|\le R\}$, where the total rates are bounded, integrate over the time and let $R\to\infty$. So $\int\Psi\dd P_N(t)-\int\Psi\dd P_N(s)$ is the integral of $\frac12\int\!\int B\,\zeta\,F_N\dd\sigma\dd V$ over $[s,t]$, and \eqref{eq:equi} holds with $C_\Psi\,|t-s|$. As before we get a subsequence with $P_N(t)\to P(t)$ weakly for all $t$. The function $K_l=|k|^\gamma\int b\,\delta\Phi_l\dd\sigma$ is continuous, zero for $k=0$, and at most $C\,|k|^\gamma$. \emph{So the limit is much simpler than in Proposition~\ref{prop:cont}:} neither the function $\varrho_r$ nor the entropy production is needed, and \eqref{eq:cont} holds with $q_l(\mu)=\frac12\langle\mu\otimes\mu,K_l\rangle$ for all $\mu$ with a finite energy.

\emph{The energy.} Here we must exclude the solutions whose energy increases. Under $F_N(0)$ the $\mu_V$ converge to $f_0\dd v$ in law, the function $\mathsf e$ is lower semicontinuous, and the mean value of $\mathsf e(\mu_V)=\frac1N|V|^2$ converges to $\mathsf e(f_0)$. So $\mathsf e(\mu_V)\to\mathsf e(f_0)$ in probability. \emph{The law of $|V|^2$ does not depend on the time.} Hence $P_N(t)(\{\mathsf e\le\mathsf e(f_0)+\varepsilon\})\to1$ for all $t$ and $\varepsilon>0$. This set is closed, and so its measure with respect to $P(t)$ is one. We get
\begin{equation}\label{eq:hardenergy}
\mathsf e(\mu)\le\mathsf e(f_0)\qquad\text{for $P(t)$-almost every $\mu$ and all }t\ge0 .
\end{equation}

\emph{The limit is the conservative solution.} By Proposition~\ref{prop:lsc}(a) $P(t)$-almost every $\mu$ has a density. As in the proof of Proposition~\ref{prop:super} there is a measure $\Theta$ on curves such that for almost every curve there is a set $G$ of times of full measure, with $0\in G$ and $f(0)=f_0$, on which $\mu(t)=f(t)\dd v$, $\mathsf e(f(t))\le\mathsf e(f_0)$ and
\[
\int\varphi\,(f(t)-f(s))\dd v=\int_s^t\!\int\varphi\,Q(f)\dd v\dd\tau\qquad(s,t\in G,\ \varphi\in C_c^\infty(\R^3)).
\]
Since $\|Q(f)\|_{L^1}\le C$, the function $f$ is Lipschitz continuous on $G$ with values in $L^1(\R^3)$, and it has an extension to all $t\ge0$. The bound for the energy remains true by Fatou's lemma. So $f$ is a conservative solution, and by Lemma~\ref{lem:facts}(i) it is \emph{the} conservative solution. Hence $P(t)=\delta_{f(t)}$ for all $t$, and we need no subsequence.

\emph{The entropy.} Proposition~\ref{prop:lsc} and its proof are true for the kernel $B$. With Lemma~\ref{lem:facts}(ii) in place of Theorem~\ref{thm:main} we have \eqref{eq:end}. (Here we need only $H(f_0)\le H(f(t))+\int_0^tD(f)\dd\tau$. This also follows from the equality for $0<s<t$, because the entropy is lower semicontinuous for $s\to0$.) So $H_N(t)\to H(f(t))$ and $D_N\to D(f)$ in $L^1(0,t)$ for each $t$. By Proposition~\ref{prop:hardequi} $H(f(t))\to H(M)$. The uniform convergence for all $t\ge0$, the convergence of $D_N$ in $L^1(0,\infty)$, and the convergence of the densities $F_{N:j}$ follow as in the proofs of Theorems~\ref{thm:limit} and~\ref{thm:chaos}. For (b) let $T$ be a time with $H(f(T))\le H(M)+\frac\varepsilon2$. (For $\gamma>0$ we take the time $T$ that belongs to $\frac\varepsilon2$ in Proposition~\ref{prop:uniformT} below.) Then by \eqref{eq:rel} the relative entropy per particle at the time $T$ converges to a number that is at most $\frac\varepsilon2$, and by Lemma~\ref{lem:entropy} it does not increase.\qed

\emph{Proof of} (c). By Mouhot \cite[Theorem~5.1]{MoL} there are $c,C>0$ with
\begin{equation}\label{eq:lower}
f(t,v)\ge c\,\mathrm e^{-C|v|^2}\qquad\text{for all }t\ge t_0\text{ and almost all }v\in\R^3 .
\end{equation}
(Mouhot considers mild solutions. After a change on a null set a conservative solution is one, for $\gamma>0$ by \cite[Theorem~1.5(e)]{LMa}, and for $\gamma=0$ this is elementary.) For $\gamma>0$ the bound is due to Pulvirenti and Wennberg \cite{PuW}. \emph{It is true for each $f_0$ with a finite energy and entropy,} and the constants at the time $t_0$ depend only on $t_0$, the kernel and bounds for the mass, the energy and the entropy of $f_0$. So they are the same for all $t\ge t_0$: we can begin at the time $t-t_0$, where the entropy is at most $H(f_0)$. Let $a(v)=C|v|^2+\log\frac1c$. Then $\log f(t)+a\ge0$ for $t\ge t_0$, and
\[
\frac1NH(F_N(t)\,|\,f(t)^{\otimes N})=H_N(t)+\int a\,F_{N:1}(t)\dd v-\int F_{N:1}(t)\,(\log f(t)+a)\dd v .
\]
(The left side is not negative, and the first two terms on the right side are finite. So the last integral is finite too.) Let $t_N\ge t_0$. It is enough to consider sequences with a limit $t_*\le\infty$, and we write $f(\infty)=M$. At the times $t_N$ the first term tends to $H(f(t_*))$ by (a) and Proposition~\ref{prop:hardequi}. The second one does not depend on the time, and it tends to $\int a\,f(t_*)\dd v$, because $f(t_*)$ has the energy of $f_0$. Both $F_{N:1}(t_N)$ and $f(t_N)$ tend to $f(t_*)$ in $L^1(\R^3)$, and for a subsequence at almost every point. So by Fatou's lemma the limit inferior of the last integral is at least $\int f(t_*)\,(\log f(t_*)+a)\dd v$. Together the limit superior of the left side is at most zero. (For bounded $f$ with six moments and a Gaussian lower bound Carrapatoso \cite[Theorem~25]{Ca} showed in a similar way that the two notions of chaos are equivalent. With Fatou's lemma an upper bound for $f$ is not needed.) If $f_0\ge c\,\mathrm e^{-C|v|^2}$, then \eqref{eq:lower} holds for $t\in[0,1]$ with other constants, because the rate of the collisions of a particle with the velocity $v$ is at most $C\,(1+|v|)$. \qed

\subsection{The H-theorem from the particles}\label{sec:Hparticles}
\emph{Kac wished to understand Boltzmann's H-theorem from the particles.} We show that the particles give the inequality in Lemma~\ref{lem:facts}(ii). Then our estimate for one rotation gives the equality. So we need only the uniqueness (i) and the moments (iii) from other authors. Let $f$ be the conservative solution with $f(0)=f_0$. We have seen with (i) alone that it is the limit of particles, for example of particles that are independent at the time $0$.

\emph{The inequality from the time $0$ on.} Proposition~\ref{prop:lsc}, Fatou's lemma and Lemma~\ref{lem:entropy} give
\begin{equation}\label{eq:Hfromparticles}
H(f(t))+\int_0^tD(f)\dd\tau\le\liminf_{N\to\infty}\Bigl(H_N(t)+\int_0^tD_N\dd\tau\Bigr)\le\lim_{N\to\infty}H_N(0)=H(f_0)\qquad\text{for all }t>0 .
\end{equation}
So $D(f)$ is integrable over $[0,t]$. Since the entropy is lower semicontinuous and $f(t)\to f_0$ in $L^1(\R^3)$, it also follows that $H(f(t))\to H(f_0)$ for $t\to0$. \emph{If the particles start at a time $s$, independently with the density $f(s)$, then by (i) we get the same inequality on $[s,t]$.} So the H-theorem, as an inequality for all $0\le s<t$, follows from the particles alone. (For hard spheres one can also see this in \cite[Section~3]{BBO}.)

\emph{The equality} does not come from the particles, but from Proposition~\ref{prop:onehard}. Let $0<s<t$. The formula for the derivative of $H(f_\delta)$ in the proof of Proposition~\ref{prop:hardequi} holds on $[s,t]$, and by Proposition~\ref{prop:onehard} the inner integral there is at most $C\,D_R(F)$ for all $\delta$, which is integrable. For $\delta\to0$ it tends to $\iint U\log\frac{F^R}F\dd c\dd k=-D_R(F)$ for almost all times and $\nu$-almost all $R$. This is shown as in the proof of Theorem~\ref{thm:chain}: by Proposition~\ref{prop:onehard} we may suppose that $U=0$ for $|k|<r$, and then one factor converges strongly and the other one weakly in $L^2$. (The strong one is $\mathcal GU\,(w_R\Lambda(F_\delta,F_\delta^R))^{-1/2}$. By Jensen's inequality the integral of its square is at most the one of $(q*w_R^{-1})\,U^2/\Lambda(F,F^R)$, and for $|k|\ge r>\delta$ we have $q*w_R^{-1}\le C\,|k|^{-\gamma}$, because $\gamma<3$. So the norms converge.) So $H(f(t))+\int_s^tD(f)\dd\tau=H(f(s))$ for $0<s<t$, and with $s\to0$ also for $s=0$. This is Lemma~\ref{lem:facts}(ii). \emph{There is no circle:} until here we have used neither the limit $H(f(t))\to H(M)$ nor (ii). (For $\gamma=0$ the proof of (iii) uses that $D(f)$ is integrable over $[0,\infty)$. This follows from \eqref{eq:Hfromparticles} too. And for $\gamma=0$ we have not used (iii) here, because the energy is enough.)

\emph{Remark.} Without the assumption on the energy in \eqref{eq:initial} the theorem would be false for $\gamma>0$: if a part of the energy of the particles sits at velocities that tend to infinity for $N\to\infty$, then it can come back into the gas at once, and the limit is one of the solutions with an increasing energy. (Lu and Wennberg \cite{LW} construct such a solution as a limit of conservative solutions $f^{(n)}$, for which $f^{(n)}(0)$ is $f_0$ and a small part at large velocities with a fixed energy. If the $N$ particles are independent with the density $f^{(n_N)}(0)$, and if $n_N$ tends to infinity slowly enough, then their limit is this solution. Heydecker \cite[Theorem~1.3]{HeL} showed, for the kernel $1+|k|$, that independent particles, with a fixed density between two Gaussians, come close to such solutions with a probability of at least $\mathrm e^{-CN}$.)

\subsection{Hard spheres: the relaxation is exponential}\label{sec:rate}
Mouhot \cite{Mo} proved for hard spheres that $f(t)$ tends to $M$ exponentially fast in $L^1$, for each initial state with a finite energy. We use the form of Lu and Mouhot \cite[Theorem~1.5]{LM}, with the weight $1+|v|^2$ and with constants that depend only on the kernel, the mass, the momentum and the energy. For smooth solutions with enough moments the exponential decay of the entropy is known too \cite{GMM}. We show it for each $f_0$ with a finite energy and entropy. We did not find this in the literature. \emph{The point is that the entropy production sees the places where $f$ is large.}
\begin{lemma}[Large values of $f$]\label{lem:large}
Let $\gamma\ge0$, let $b$ be as in \eqref{eq:class}, and let $E<\infty$. There are $K\ge1$ and $c>0$, which depend only on $E$ and $B$, such that for each probability density $f$ with $\mathsf e(f)+\int f\,|\log f|\dd v\le E$
\[
D(f)\ge c\int_{\{f>K\}}f\log f\dd v .
\]
\end{lemma}
\begin{proof}
All constants depend only on $E$ and $B$. \emph{Most partners $w$ are ordinary.} We choose first $R$ and $K_0$ large and then $m_0>0$ small, such that each of the sets $\{|w|>R\}$, $\{f>K_0\}$ and $\{|w|\le R,\ f<m_0\}$ has at most a quarter of the mass of $f$. So the set $W=\{|w|\le R,\ m_0\le f(w)\le K_0\}$ has at least a quarter of the mass, and its volume is at least $\eta=\frac1{4K_0}$. Let $r>0$ be such that a ball with the radius $r$ has the volume $\frac\eta4$. Since $b_0$ does not increase and is not zero, there are $\theta_0>0$ and $b_1>0$ with $b\ge b_1$ for $\theta<\theta_0$. Let $s_0>0$ be the measure of the set of these $\sigma$.

\emph{Most collisions lead to ordinary velocities.} Let $v$ be fixed, and let $A\subset\R^3$ have a finite volume. We use Carleman's coordinates: $w'$ lies in the plane through $v$ that is orthogonal to $v'-v$, and $\dd\sigma\dd w=C\,|v-v'|^{-1}|k|^{-1}\dd v'\dd w'$ with the area $\dd w'$ in this plane. We have $|k|\ge|v-v'|$, and for fixed $v'$ and $|w|\le R$ the point $w'=w-(v'-v)$ lies in a ball with the radius $R$. Hence
\[
\int_{\{|w|\le R\}}\int_{\Sph}\mathbf 1_A(v')\dd\sigma\dd w\le C\,R^2\int_A\frac{\dd v'}{|v-v'|^2}\le C\,R^2\,|A|^{1/3},
\]
and with $-\sigma$ in place of $\sigma$ we get the same for $w'$. The volume of $A=\{f>K_1\}$ is at most $\frac1{K_1}$. So we can choose $K_1$ such that for each $v$ the set of the $(w,\sigma)$ with $|w|\le R$ and $\max\{f(v'),f(w')\}>K_1$ has at most the measure $\frac14\eta s_0$. Hence for each $v$ the set $\mathcal G_v$ of all $(w,\sigma)$ with
\[
w\in W,\qquad|v-w|\ge r,\qquad\theta<\theta_0,\qquad f(v')\le K_1,\qquad f(w')\le K_1
\]
has at least the measure $\frac34\eta s_0-\frac14\eta s_0=\frac12\eta s_0$.

\emph{The entropy production.} Let $K=\max\{\mathrm e,\,2K_1^2/m_0,\,(K_1^2/m_0)^2\}$, $f(v)>K$ and $(w,\sigma)\in\mathcal G_v$. Then $F=f(v)f(w)\ge m_0\,f(v)$ and $F'=f(v')f(w')\le K_1^2\le\frac12F$, and $\frac F{F'}\ge\frac{m_0}{K_1^2}\,f(v)\ge f(v)^{1/2}$. So
\[
(F-F')\,\log\frac F{F'}\ge\tfrac14\,m_0\,f(v)\log f(v),\qquad B\ge r^\gamma\,b_1 .
\]
(For $F'=0$ the left side is $+\infty$.) We integrate over $(w,\sigma)\in\mathcal G_v$ and then over the $v$ with $f(v)>K$.
\end{proof}
\begin{proposition}[Exponential decay of the entropy]\label{prop:rate}
Let $0<\gamma\le1$, let $b$ lie between two positive constants, and let $f$ be the conservative solution with $f(0)=f_0$. Then
\[
H(f(t)\,|\,M)\le C\,\mathrm e^{-ct}\qquad\text{for all }t\ge0,
\]
with constants $C$ and $c>0$ that depend only on $B$ and on bounds for the energy and the entropy of $f_0$.
\end{proposition}
\begin{proof}
The temperature of $M$ is bounded from above by the energy, and it is bounded from below, because $H(M)\le H(f_0)$. So by \cite[Theorem~1.5]{LM} there are $C_1$ and $\lambda>0$ of this kind with
\begin{equation}\label{eq:LMrate}
\int(1+|v|^2)\,|f(t)-M|\dd v\le C_1\,\mathrm e^{-\lambda t}\qquad\text{for all }t\ge0 .
\end{equation}
The energy is constant and the entropy does not increase, and so Lemma~\ref{lem:large} holds for all $f(t)$ with the same $K$ and $c$. We may suppose that $K\ge2\sup M$. Let $h=f\log\frac fM-f+M\ge0$. Its integral is $H(f|M)$. \emph{We divide the space into three parts.} Where $f\le M$, we have $h\le M-f$. Where $M<f\le K$, we have $h\le(f-M)\log\frac fM\le C\,(1+|v|^2)\,(f-M)$, because $M\log\frac fM\le f-M$. Where $f>K$, we have $f\le2\,(f-M)$ and
\[
h\le f\log f+f\,|\log M|\le f\log f+C\,(1+|v|^2)\,(f-M).
\]
So $y(t)=H(f(t)|M)$ satisfies with \eqref{eq:LMrate} and Lemma~\ref{lem:large}
\[
y(t)\le C_2\,\mathrm e^{-\lambda t}+\int_{\{f(t)>K\}}f(t)\log f(t)\dd v\le C_2\,\mathrm e^{-\lambda t}+C_3\,D(f(t)).
\]
By Lemma~\ref{lem:facts}(ii) $y$ is absolutely continuous and $y'=-D(f)\le-\frac1{C_3}\bigl(y-C_2\,\mathrm e^{-\lambda t}\bigr)$ for almost all $t$. With $c=\frac12\min\{\lambda,\frac1{C_3}\}$ the derivative of $\mathrm e^{ct}y$ is at most $\frac{C_2}{C_3}\,\mathrm e^{-\lambda t/2}$. Hence $\mathrm e^{ct}\,y(t)\le y(0)+\frac{2C_2}{\lambda C_3}$, and $y(0)=H(f_0)-H(M)$ is bounded.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:rate}]
Let $\delta_N$ be the supremum over $t\ge0$ of $\bigl|\frac1NH(F_N(t)\,|\,M^{\otimes N})-H(f(t)\,|\,M)\bigr|$. It tends to zero by Theorem~\ref{thm:hard}(a) and \eqref{eq:rel}, where the error does not depend on $t$. So the theorem follows from Proposition~\ref{prop:rate}.
\end{proof}
\emph{For these kernels the limit $H(f(t))\to H(M)$ in Proposition~\ref{prop:hardequi} follows from Proposition~\ref{prop:rate} too.} For $\gamma=0$ Proposition~\ref{prop:rate} would be false: the constants cannot depend on the energy and the entropy only, by the example with a small mass at large velocities in Section~\ref{sec:notproved}.

\subsection{One relaxation time for the hard potentials of our class with a cut-off}\label{sec:uniformT}
If $b(\theta)+b(\pi-\theta)$ does not lie between two positive constants, then \cite[Theorem~1.5]{LM} is not available. We show that also then the time $T$ in Theorem~\ref{thm:hard}(b) depends on $f_0$ only through its energy and entropy, if $\gamma>0$. \emph{The proof gives no rate, but it does not use the spectral gap.} The only regularity that it uses is the elementary one of two successive collisions, which is due to Mischler and Wennberg \cite[Lemma~2.1]{MW}.
\begin{lemma}[Small entropy production]\label{lem:three}
Let $\gamma\ge0$, and let $b$ be as in \eqref{eq:class}. Let $g_n$ be probability densities for which $\int g_n\,(1+|v|^2+|\log g_n|)\dd v$ is bounded and $D(g_n)\to0$. Then a subsequence converges in $L^1(\R^3)$ to a Maxwellian.
\end{lemma}
\begin{proof}
We take a subsequence with $g_n\to g$ weakly in $L^1$. Let $F_n=g_n(v)g_n(w)$, as a function of $c$ and $k$.

\emph{Step 1: $F_n$ is almost invariant under all rotations of $k$.} There are $\theta_0>0$ and $b_1>0$ with $b\ge b_1$ for $\theta<\theta_0$. Let $\mathsf Ku(c,k)$ be the mean of $u(c,|k|\sigma)$ over the $\sigma$ with $\theta<\theta_0$, and $\mathsf Mu(c,k)$ the mean over all $\sigma\in\Sph$. By \eqref{eq:mean} and the Cauchy--Schwarz inequality, for $0<r\le1$,
\[
\Bigl(\int_{\{|k|\ge r\}}|F_n-\mathsf KF_n|\dd c\dd k\Bigr)^2\le C\,\frac{D(g_n)}{r^\gamma\,b_1}\longrightarrow0 .
\]
The integrals of $F_n$ and $\mathsf KF_n$ over $\{|k|<r\}$ are equal, and they are small for small $r$, uniformly in $n$, because the $F_n$ are uniformly integrable. So $\|F_n-\mathsf KF_n\|_{L^1}\to0$. Since $\mathsf K$ does not increase the norm in $L^1$, we also have $\|F_n-\mathsf K^mF_n\|_{L^1}\to0$ for each $m$. On each sphere $|k|=\mathrm{const}$ the operator $\mathsf K$ is a random step of a length less than $\theta_0$. If $m\ge3$ and $m\theta_0>\pi$, then $\mathsf K^m$ has a continuous and positive density on $\Sph\times\Sph$, which does not depend on $|k|$. So $\mathsf K^m=\alpha\,\mathsf M+(1-\alpha)\,\mathsf K_*$ with a number $\alpha\in(0,1)$ and an average $\mathsf K_*$ that preserves the uniform measure, and the norm of $\mathsf K^{ml}-\mathsf M$ in $L^1$ is at most $2\,(1-\alpha)^l$. We let first $n\to\infty$ and then $l\to\infty$ and get $\|F_n-\mathsf MF_n\|_{L^1}\to0$.

\emph{Step 2: three particles.} Let $F_n^{(3)}(v,w,z)=g_n(v)g_n(w)g_n(z)$, and let $\mathsf M_1$ and $\mathsf M_2$ be the operator $\mathsf M$ for the pair $(v,w)$ and for the pair $(v,z)$. By Step 1 $\|F_n^{(3)}-\mathsf M_1\mathsf M_2F_n^{(3)}\|_{L^1}\to0$. We integrate over $w$ and $z$ and get
\[
\|g_n-\mathsf SF_n^{(3)}\|_{L^1(\R^3)}\to0,\qquad\mathsf Su(v)=\iint\mathsf M_1\mathsf M_2u\dd w\dd z .
\]
The operators $\mathsf M_1$ and $\mathsf M_2$ are symmetric. So for a bounded function $\varphi$ the integral of $\varphi\,\mathsf Su$ is the one of $u(v,w,z)$ times the mean of $\varphi(y)$, where
\[
v_*=\tfrac12(v+z)+\tfrac12|v-z|\,\sigma_*,\qquad y=\tfrac12(v_*+w)+\tfrac12|v_*-w|\,\sigma,
\]
and $\sigma_*,\sigma$ are independent and uniformly distributed on $\Sph$. \emph{After these two collisions the velocity $y$ has a density.} This is in the proof of \cite[Lemma~2.1]{MW}, and we give the short calculation. For $v\ne z$ the law of $y$ has a density $\kappa(v,w,z;y)$ with
\begin{equation}\label{eq:twocoll}
\kappa(v,w,z;y)\le\frac1{\pi\,|v-z|\,|y-w|^2}.
\end{equation}
Indeed, $y$ is uniformly distributed on the sphere with the diameter from $w$ to $v_*$. If $e$ is the direction of $y-w$, then $y-w=(e\cdot(v_*-w))\,e$, and the angle between $e$ and $v_*-w$ is half the angle at the center of the sphere. So $e$ has the density $\frac1\pi\bigl(e\cdot\frac{v_*-w}{|v_*-w|}\bigr)_+\le\frac1\pi$ with respect to the surface measure $\dd e$ of $\Sph$. On the other hand $v_*$ is uniformly distributed on a sphere with the diameter $|v-z|$, and so for each fixed $e$ the number $e\cdot(v_*-w)$ is uniformly distributed on an interval of the length $|v-z|$, by Archimedes. So the law of $y=w+\rho e$ is at most $\frac1{\pi|v-z|}\dd\rho\dd e$, and this is \eqref{eq:twocoll}.

\emph{Step 3: strong convergence.} We have $F_n^{(3)}\to g\otimes g\otimes g$ weakly in $L^1(\R^9)$. Let $\kappa_j=\kappa$ where $\kappa\le j$ and $|y|\le j$, and $\kappa_j=0$ elsewhere, and let $\mathsf S_j$ be the operator with the kernel $\kappa_j$. For fixed $j$ the functions $\mathsf S_jF_n^{(3)}$ converge at each point $y$, and they are at most $j\,\mathbf 1_{\{|y|\le j\}}$. So they converge in $L^1(\R^3)$. The norm of $\mathsf SF_n^{(3)}-\mathsf S_jF_n^{(3)}$ is at most $\int F_n^{(3)}\epsilon_j$ with $\epsilon_j(v,w,z)=\int(\kappa-\kappa_j)\dd y\in[0,1]$, and $\epsilon_j\to0$ almost everywhere for $j\to\infty$. Since the $F_n^{(3)}$ are uniformly integrable, also at infinity, this tends to zero for $j\to\infty$, uniformly in $n$. Hence $g_n\to g$ in $L^1(\R^3)$. By Step 1 $g(v)g(w)$ depends only on $c$ and $|k|$, and as in the proof of Corollary~\ref{cor:steady} $g$ is a Maxwellian.
\end{proof}
\begin{proposition}[One time for all initial states]\label{prop:uniformT}
Let $0<\gamma\le1$, and let $b$ be as in \eqref{eq:class} with $\int b\dd\sigma<\infty$. For all $\varepsilon>0$ and $E<\infty$ there is a time $T$ that depends only on $\varepsilon$, $E$ and $B$ such that $H(f(t)\,|\,M)\le\varepsilon$ for all $t\ge T$ and for all conservative solutions $f$ with $\int f(0)\,(1+|v|^2+|\log f(0)|)\dd v\le E$. So for $\gamma>0$ the time $T$ in Theorem~\ref{thm:hard}(b) depends only on $\varepsilon$, $B$ and bounds for the energy and the entropy of $f_0$.
\end{proposition}
\begin{proof}
All constants $C$ depend only on $E$ and $B$. The energy is constant and the entropy does not increase, and so $\int f(t)\,|\log f(t)|\dd v\le C$ for all $t$. By Lemma~\ref{lem:facts}(iii) $\int|v|^3f(t)\dd v\le C$ for $t\ge1$. Lemma~\ref{lem:large} holds for all $b$ of our class, and with the three regions in the proof of Proposition~\ref{prop:rate} it gives for each $t\ge0$
\begin{equation}\label{eq:threeregions}
H(f(t)\,|\,M)\le C\int(1+|v|^2)\,|f(t)-M|\dd v+C\,D(f(t)).
\end{equation}

\emph{There is a number $\delta>0$, which depends only on $\varepsilon$, $E$ and $B$, such that $H(f(t)|M)\le\varepsilon$ for all these solutions and all $t\ge1$ with $D(f(t))\le\delta$.} Otherwise there are solutions $f_n$ and times $t_n\ge1$ for which the functions $g_n=f_n(t_n)$ satisfy $D(g_n)\to0$ and $H(g_n|M_n)>\varepsilon$, where $M_n$ is the Maxwellian that belongs to $f_n$. By Lemma~\ref{lem:three} a subsequence converges in $L^1$ to a Maxwellian $M_*$. Since the third moments are bounded, it converges also in the norm with the weight $1+|v|^2$. So the mass, the momenta and the energies converge too, that is, $M_n\to M_*$ in this norm. Now \eqref{eq:threeregions} gives $H(g_n|M_n)\to0$, a contradiction.

By Lemma~\ref{lem:facts}(ii) $\int_1^\infty D(f)\dd t\le H(f_0)-H(M)\le C_0$. So with $T=1+C_0/\delta$ there is a time $\tau\in[1,T]$ with $D(f(\tau))\le\delta$. Then $H(f(\tau)|M)\le\varepsilon$, and $H(f(t)|M)$ does not increase.
\end{proof}
\emph{For $\gamma=0$ this is false,} see the end of Section~\ref{sec:rate}.

\section{Hard potentials and Maxwell molecules without cut-off}\label{sec:nocut}
In this section we prove Theorem~\ref{thm:nocut}. So $0\le\gamma\le1$, $b$ satisfies \eqref{eq:class} and \eqref{eq:kappa}, and the particles have the kernel $B_N=|k|^\gamma\min\{b,n_N\}$ with $n_N\to\infty$. On $\{|V|\le R\}$ the total rates of the collisions are bounded, and so Section~\ref{sec:particles} holds as in Section~\ref{sec:hard}.

\subsection{The moments of the particles}
\begin{lemma}[Moments, uniformly in $N$]\label{lem:pmom}
Let $0<\gamma\le1$, $q>2$ and $E_1<\infty$, and let $F_N(0)$ vanish outside of $\{|V|^2\le NE_1\}$. (Its integral can be less than $1$.) Then
\[
\int|v_1|^q\,F_N(t)\dd V\le C_q\,\bigl(1+t^{-(q-2)/\gamma}\bigr)\qquad\text{for all }t>0,\ N\ge2,\ n_N\ge n_0,
\]
where $C_q$ and $n_0$ depend only on $q$, $B$ and $E_1$.
\end{lemma}
\begin{proof}
Let first $q\ge4$, and let $y_q(t)$ be the integral. It is finite, because the collisions do not leave the set $\{|V|^2\le NE_1\}$, and $y_2\le E_1$. By \eqref{eq:master} and the symmetry
\[
y_q'=\frac12\int\!\int B_N\,\bigl(|v'|^q+|w'|^q-|v|^q-|w|^q\bigr)\,F_N\dd\sigma\dd V,\qquad v=v_1,\ w=v_2 .
\]
\emph{One collision.} Since $v'$ and $w'$ can be exchanged, we may suppose $\theta\le\frac\pi2$, with $b(\theta)+b(\pi-\theta)$ in place of $b$. Let $x=|v|^2$, $y=|w|^2$, $\lambda=\sin^2\frac\theta2\le\frac12$ and $p=\frac q2\ge2$. The energies after the collision are $(1-\lambda)x+\lambda y+\varrho\cos\alpha$ and $\lambda x+(1-\lambda)y-\varrho\cos\alpha$, where $\varrho=|v\times w|\sin\theta\le2\,(\lambda xy)^{1/2}$ and $\alpha$ is uniformly distributed. Let $z=x^{p-1}y+xy^{p-1}$. The mean over $\alpha$ of the $p$-th powers differs from the $p$-th powers without $\varrho\cos\alpha$ at most by $C\,\varrho^2(x+y)^{p-2}\le C\,\lambda\,z$. Since $(a+a')^p\le a^p+a'^p+C\,(a^{p-1}a'+a\,a'^{p-1})$, the $p$-th powers without $\varrho\cos\alpha$ have at most the sum
\[
\bigl((1-\lambda)^p+\lambda^p\bigr)(x^p+y^p)+C\,\lambda\,z\le(1-\lambda)\,(x^p+y^p)+C\,\lambda\,z .
\]
So the mean of $|v'|^q+|w'|^q-|v|^q-|w|^q$ over the $\sigma$ with the same $\theta$ is at most
\[
-\lambda\,(|v|^q+|w|^q)+C\,\lambda\,\bigl(|v|^{q-2}|w|^2+|v|^2|w|^{q-2}\bigr).
\]
\emph{All partners together.} The integral of $\min\{b,n_N\}\,\lambda$ lies between two positive constants for $n_N\ge n_0$. On the set $\{|V|^2\le NE_1\}$ we have for \emph{each} state $V$
\[
\frac1{N-1}\sum_{j\ge2}|v_1-v_j|^\gamma\ge|v_1|^\gamma-\frac1{N-1}\sum_{j\ge2}|v_j|^\gamma\ge|v_1|^\gamma-(2E_1)^{\gamma/2}.
\]
Since $F_N$ is symmetric, the integral of $|v_1-v_2|^\gamma|v_1|^qF_N$ is at least $y_{q+\gamma}-C\,y_q$. On the other hand
\[
|k|^\gamma\bigl(|v|^{q-2}|w|^2+|v|^2|w|^{q-2}\bigr)\le C\,\bigl(|v|^{q+\gamma-2}|w|^2+|v|^2|w|^{q+\gamma-2}\bigr),
\]
because $2\le2+\gamma\le q+\gamma-2$, and here the mean over all partners of the factor with the exponent $2$ is at most $2E_1$. So
\[
y_q'\le-c\,y_{q+\gamma}+C\,(y_q+y_{q+\gamma-2}).
\]
By H\"older's inequality and $y_2\le E_1$ we have $y_q+y_{q+\gamma-2}\le\epsilon\,y_{q+\gamma}+C_\epsilon$ for each $\epsilon>0$, and $y_{q+\gamma}\ge c\,y_q^{1+\gamma/(q-2)}$. Hence $y_q'\le C-c\,y_q^{1+\gamma/(q-2)}$, and this gives the bound, whatever $y_q(0)$ is. For $2<q<4$ we use H\"older's inequality between $y_2$ and $y_4$.
\end{proof}
\emph{What was known.} For the Boltzmann equation without cut-off, and with the energy only, solutions with the same bound were found by Lu and Mouhot \cite[Theorem~1.3(c)]{LMa}. Before that Wennberg had shown that all moments are created from the energy, also without cut-off (see \cite[Section~1]{MW}). For the particles, for hard spheres, and for $\gamma=1$ with a cut-off, the lemma is due to Norris \cite[Proposition~3.1]{No}. There too no higher moment is supposed, and the proof uses in the same way that each state has a bounded energy per particle. Heydecker \cite[Propositions~4.1 and~4.2]{HeA} has such bounds uniformly in $N$ for hard potentials, with and without cut-off, if a moment of an order at least $4$ is bounded at the time $0$. \emph{We need the lemma for $0<\gamma\le1$ without cut-off, and with a bound for the energy of the states only.}

\subsection{The limit is a random solution}
\emph{The law of the empirical measure.} Let $E_1=\mathsf e(f_0)+1$. As in Section~\ref{sec:hard} $\frac1N|V|^2\to\mathsf e(f_0)$ in probability, for all $t$. So the set $A_N=\{|V|^2\le NE_1\}$ has a probability $p_N$ with $p_N\to1$. The collisions do not leave it, and $p_N$ does not depend on $t$. For large $N$ let
\[
G_N(t)=\frac1{p_N}\,\mathbf 1_{A_N}F_N(t).
\]
\emph{This probability density solves \eqref{eq:master} too, it satisfies the hypothesis of Lemma~\ref{lem:pmom}, and its entropy production is at most $\frac1{p_N}D_N$.} The integrals of a function $\Psi$ with $|\Psi|\le1$ with respect to the laws of $\mu_V$ under $G_N(t)$ and under $F_N(t)$ differ at most by $2\,(1-p_N)$, for all $t$. So these laws have the same limits for $N\to\infty$. \emph{We use $G_N$ for the moments and for the equation, and $F_N$ for the entropy and its production.} The functions $\varphi_l$ are bounded, and so $|\zeta|\le C\min\{1,\theta|k|\}$ and $|\zeta|\le C\,\theta|k|^2$ in \eqref{eq:zeta}. Since $\min\{1,\theta^2|k|^2\}\le(\theta|k|)^\kappa$, we get in place of \eqref{eq:CS} that the derivative in \eqref{eq:weakN}, for $G_N$ in place of $F_N$, is at most
\begin{equation}\label{eq:ncder}
C\,D_N^{1/2}\Bigl(1+\int|k|^{\gamma+\kappa}G_N\dd V\Bigr)^{1/2}\le C\,D_N^{1/2}\,(1+t^{-\beta})^{1/2},\qquad\beta<1 .
\end{equation}
For $\gamma>0$ this is Lemma~\ref{lem:pmom} with $\beta=\max\{0,1-\frac{2-\kappa}\gamma\}$, and for $\gamma=0$ we have $\beta=0$, because $\kappa<2$. \emph{Since $\beta<1$, the right side is integrable at $t=0$, uniformly in $N$.} So the integrals of $\Psi$ with respect to the laws of $\mu_V$ under $G_N(t)$ are equicontinuous functions on $[0,\infty)$. For a subsequence these laws, and hence also the laws $P_N(t)$ that belong to $F_N$, converge weakly to laws $P(t)$ for all $t\ge0$, with $P(0)=\delta_{f_0}$.

\emph{Energy and moments.} As in \eqref{eq:hardenergy} $\mathsf e(\mu)\le\mathsf e(f_0)$ for $P(t)$-almost every $\mu$. Let $\gamma>0$ and $t>0$. By Lemma~\ref{lem:pmom} and lower semicontinuity
\begin{equation}\label{eq:ncmom}
\int\!\int|v|^q\dd\mu\,P(t)(\dd\mu)\le C_q\,(1+t^{-(q-2)/\gamma})\qquad\text{for all }q>2 .
\end{equation}
The function $\mu\mapsto\int\min\{|v|^2,\rho^2\}\dd\mu$ is continuous, and by the third moments its integral with respect to $P(t)$ is at least $\mathsf e(f_0)-C(t)\,\rho^{-1}$. So for $\rho\to\infty$ we see that $\mathsf e(\mu)=\mathsf e(f_0)$ for $P(t)$-almost every $\mu$. The momentum of $\mu_V$ converges in probability to the one of $f_0$ and does not depend on the time, and so $P(t)$-almost every $\mu$ has the momentum of $f_0$.

\emph{The equation.} Proposition~\ref{prop:lsc} and its proof hold for our kernels, and we get \eqref{eq:finite}. For a density $f$ with a finite energy, $D(f)<\infty$ and $\int|v|^{\gamma+\kappa}f\dd v<\infty$ let $q_l(f)$ be as in Section~\ref{sec:random}, and for all other $\mu\in\mathcal P$ let $q_l(\mu)=0$. (By \eqref{eq:ncmom} and \eqref{eq:finite} these others have the probability zero for almost all $t$. For $\gamma=0$ the energy is enough, because $\kappa<2$.) As in \eqref{eq:ncder}
\begin{equation}\label{eq:ncq}
|q_l(f)|\le C\,D(f)^{1/2}\Bigl(1+\int|v|^{\gamma+\kappa}f\dd v\Bigr)^{1/2},
\end{equation}
and by \eqref{eq:ncmom} and \eqref{eq:finite} this is integrable with respect to $P(t)(\dd f)\dd t$ over $[0,T]$. The proof of Proposition~\ref{prop:cont} gives \eqref{eq:cont} with the following changes. By \eqref{eq:ncder} it is enough to consider $s>0$. We have $|\delta\Phi_l|^2\le C\min\{1,\theta^2|k|^2\}$, and so the error in \eqref{eq:zeta} contributes at most $\frac CN\int(1+|k|^{\gamma+\kappa})\,G_N\dd V\to0$. The mean of $\delta\Phi_l$ over the $\sigma$ with the same angle is at most $C\min\{1,\theta^2|k|^2\}$ too, and so $|K_l|\le C_r\,|k|^{\gamma+\kappa}$. The part of the integral over $\{|k|>R\}$ tends to zero for $R\to\infty$, uniformly in $N$, for $\gamma>0$ by the moments and for $\gamma=0$ by the energy, because $\kappa<2$. Proposition~\ref{prop:super} and its proof then give a measure $\Theta$ on $C([0,\infty);\mathcal P)$ with the laws $P(t)$, such that for almost every curve there is a set $G$ of times of full measure, with $0\in G$ and $f(0)=f_0$, on which $\mu(t)$ has a density $f(t)$ with the energy at most $\mathsf e(f_0)$, a finite entropy and \eqref{eq:curve}. Also $\int_0^\infty D(f)\dd t<\infty$, and for $\gamma>0$ all moments are integrable over $[\tau,T]$ for $0<\tau<T$, and $\mathsf e(f(t))=\mathsf e(f_0)$ for $t\in G$.

\emph{The energy for $\gamma=0$, and at all times.} Let $0<s<t$ be in $G$, for $\gamma=0$ also $s=0$. We use $|v|^2\chi(v/\rho)$ as a test function, with $\chi\in C_c^\infty$ and $\chi=1$ near $0$. For $|k|<1$ the change in a collision is at most $C\,\theta|k|^2$, uniformly in $\rho$, and by the Cauchy--Schwarz inequality we have the majorant $C\,D(f)^{1/2}$, which is integrable over $[s,t]$. For $|k|\ge1$ we undo the exchange. The change in a collision is at most $C\,\theta|k|^2$, and in the mean over the $\sigma$ with the same angle at most $C\,\theta^2|k|^2$. It tends to zero for $\rho\to\infty$, and $|k|^{2+\gamma}F$ is integrable over $[s,t]$. So $\mathsf e(f(t))=\mathsf e(f(s))$. As in Lemma~\ref{lem:good} we extend the curve to a weakly continuous curve for all $t\ge0$, and then the same is true for all times, if $f(t)$ is replaced by $\mu(t)$: the equation \eqref{eq:curve} holds for $\mu(t)$ too, and the energy of $\mu(t)$ is finite, so that we can let $\rho\to\infty$ on its left side. So the energy is $\mathsf e(f_0)$ at all times. The momentum is the one of $f_0$ at all rational times, and hence at all times, because it is continuous for a weakly continuous curve with a bounded energy.

\subsection{The H-theorem for the solutions}
Let $f$ be one of these curves. Let $m(t)=1+\int|v|^{2+\gamma}f(t)\dd v$. For $0<s<t$ the functions $m$ and $D(f)$ are integrable over $[s,t]$. For $\gamma=0$ this is true for $s=0$ too, because then $m$ is bounded. \emph{For soft potentials we have used Theorem~\ref{thm:chain}. There the test functions grow like a logarithm. Here we regularize the logarithm in another way, such that the test functions have bounded derivatives, and then the integral of $m$ is enough.} The notation is the one of Proposition~\ref{prop:onehard}. The measure $\nu$ can be infinite now, but $\int\psi_R^2\,\nu(\dd R)<\infty$, where $\psi_R$ is the angle of $R$.
\begin{lemma}\label{lem:deriv}
Let $0<\delta\le1$, $U=w_R\,(F-F^R)$ and $0<s<t$ in $G$ (or $0\le s<t$ in $G$ for $\gamma=0$). Then
\[
H(f_\delta(t))-H(f_\delta(s))=\frac14\int_s^t\!\int\!\iint U_\delta\,\log\frac{F_\delta^R}{F_\delta}\dd c\dd k\;\nu(\dd R)\dd\tau .
\]
\end{lemma}
\begin{proof}
\emph{The regularization.} Let $e_1(v)=c_1(1+|v|^2)^{-5}$ with the integral $1$, $0<\eta\le\frac12$, and
\[
f^\eta=\kappa_\eta*f,\qquad\kappa_\eta=g_\delta+\eta\,g_\delta*e_1 .
\]
We have $|\nabla\kappa_\eta|\le\ell_\eta\,\kappa_\eta$ with $\ell_\eta=C_\delta\log\frac1\eta$. For $g_\delta*e_1$ this is clear. For $g_\delta$ it is clear for $|v|\le\log\frac1\eta$, and for larger $|v|$ we have $|\nabla g_\delta|\le C_\delta\,\eta\,g_\delta*e_1$. \emph{So $u=\log f^\eta$ satisfies $|\nabla u|\le\ell_\eta$, whatever $f$ is.} Also $f^\eta\le C_\delta$ and $|u|\le C\,(1+\log(1+|v|^2))$, where $C$ depends on $\delta$, $\eta$ and the energy of $f$, which is constant.

\emph{The derivative in time.} For a function $\varphi$ whose first and second derivatives are bounded by $A$ the change of $\varphi(v)+\varphi(w)$ in a collision is at most $A\,\theta\min\{|k|,|k|^2\}$, and by the Cauchy--Schwarz inequality
\begin{equation}\label{eq:ncabs}
\iiint B\,|F-F'|\,\theta\min\{|k|,|k|^2\}\dd\sigma\dd c\dd k\le C\,(D(f)\,m)^{1/2},
\end{equation}
which is integrable over $[s,t]$. So \eqref{eq:curve} holds for these $\varphi$. We use it for $\kappa_\eta(v-\cdot)$. Hence $f^\eta(t,v)$ is absolutely continuous in $t$. The change of $\kappa_\eta(v-\cdot)$ in a collision, integrated over $v\in\R^3$, is at most $C_\delta\,\theta\min\{|k|,|k|^2\}$, because $\nabla\kappa_\eta$ and $\nabla^2\kappa_\eta$ are integrable. So by \eqref{eq:ncabs} the integral of $|\partial_tf^\eta|$ over $[s,t]\times\R^3$ is finite. For $K\ge1$ let $u_K=\max\{u,-K\}$ and $\Theta_K(x)=\int_0^x\max\{\log r,-K\}\dd r$. The function $u_K$ is bounded, and so
\[
\int\Theta_K(f^\eta(t))\dd v-\int\Theta_K(f^\eta(s))\dd v=\int_s^t\!\int u_K\,\partial_\tau f^\eta\dd v\dd\tau
\]
is the right side of \eqref{eq:curve} for the function $\varphi=\kappa_\eta*u_K(\tau)$. Its derivatives are bounded by $C_\delta\,\ell_\eta$, because $\nabla\varphi=\kappa_\eta*\nabla u_K$ and $\nabla^2\varphi=\nabla\kappa_\eta*\nabla u_K$. This bound does not depend on $K$. So by \eqref{eq:ncabs} we can let $K\to\infty$, and get $u$ in place of $u_K$ and $x\log x-x$ in place of $\Theta_K(x)$. We have $\kappa_\eta*u=g_\delta*u+\eta\,g_\delta*e_1*u$. \emph{The second part contributes at most} $C_\delta\,\eta\,\ell_\eta\int_s^t(D(f)\,m)^{1/2}\dd\tau$, and this tends to zero for $\eta\to0$. The first part belongs to $\Phi=\mathcal GL^\eta$, where
\[
L^\eta=\log F^\eta,\qquad F^\eta(c,k)=f^\eta(v)\,f^\eta(w)=\mathcal GF_0^\eta,
\]
and $F_0^\eta$ is the product that belongs to $f+\eta\,e_1*f$. Since $|k|^\gamma F\,(1+\log(1+|v|^2+|w|^2))$ is integrable, we can move $\mathcal G$ from $L^\eta$ to $U$ for each fixed $\tau$ and $R$, after we have subtracted $\overline U$ on $\{|k|<\delta\}$, as in the proof of Proposition~\ref{prop:hardequi}. Then we integrate over $R$ and $\tau$. (We never split the difference $\Phi^R-\Phi$ in the integral over $R$, because $\nu$ can be infinite. With the difference the integral converges absolutely by \eqref{eq:ncabs}.) So
\begin{equation}\label{eq:nceta}
\int(f^\eta\log f^\eta)(t)\dd v-\int(f^\eta\log f^\eta)(s)\dd v=\frac14\int_s^t\!\int\!\iint U_\delta\,(L^{\eta,R}-L^\eta)\dd c\dd k\,\nu(\dd R)\dd\tau+o(1).
\end{equation}

\emph{A bound for one rotation.} We show for $F\ge0$ that
\begin{equation}\label{eq:ncb}
D_R(\mathcal GF)\le C_\delta\,\psi_R^2\iint(1+|k|)^{2+\gamma}F\dd c\dd k .
\end{equation}
By Jensen's inequality $D_R(\mathcal GF)$ is at most $C$ times the integral of $F(c',k')$ times
\[
\int|k|^\gamma\,\mathsf d\bigl(q(k-k'),q(k-z)\bigr)\dd k,\qquad z=R^{-1}k' .
\]
Since $|z|=|k'|$, the logarithm of the quotient is $\frac1{2\delta^2}\,k\cdot(k'-z)$. So this integral is $\frac1{2\delta^2}(\mathsf h(k')-\mathsf h(z))\cdot(k'-z)$ with $\mathsf h(z)=\int|k|^\gamma k\,q(k-z)\dd k$. We have $|\nabla\mathsf h(z)|\le C\,(1+|z|)^\gamma$ and $|k'-z|\le\psi_R|k'|$, and this is \eqref{eq:ncb}.

\emph{The limit $\eta\to0$.} Since $F^\eta\ge F_\delta$ and $\Lambda$ does not decrease in its variables, \eqref{eq:mean} and \eqref{eq:ncb} give
\[
\iint w_R\,\Lambda(F_\delta,F_\delta^R)\,|L^{\eta,R}-L^\eta|^2\dd c\dd k\le D_R(F^\eta)\le C_\delta\,\psi_R^2\,m .
\]
So $(w_R\Lambda(F_\delta,F_\delta^R))^{1/2}(L^{\eta,R}-L^\eta)$ is bounded in $L^2$ and converges at each point, and hence weakly in $L^2$. By Proposition~\ref{prop:onehard}(b) $U_\delta\,(w_R\Lambda(F_\delta,F_\delta^R))^{-1/2}$ is in $L^2$, and its norm is at most $C\,D_R(F)^{1/2}$. So for almost all $\tau$ and $R$ the integral over $c$ and $k$ in \eqref{eq:nceta} converges to the one in the lemma, with the majorant $C_\delta\,\psi_R\,(m\,D_R(F))^{1/2}$, which is integrable with respect to $\nu(\dd R)\dd\tau$. On the left side $f^\eta\to f_\delta$, these functions have a common bound and bounded energies, and so their entropies converge.
\end{proof}
By Proposition~\ref{prop:onehard} the integral over $c$ and $k$ in Lemma~\ref{lem:deriv} is at most $C\,D_R(F)$ for all $\delta$. So
\begin{equation}\label{eq:ncscale}
|H(f_\delta(t))-H(f_\delta(s))|\le C\int_s^tD(f)\dd\tau\qquad\text{for all }0<\delta\le1,
\end{equation}
and for $\delta\to0$ we get as in Section~\ref{sec:Hparticles}
\begin{equation}\label{eq:ncG}
H(f(t))+\int_s^tD(f)\dd\tau=H(f(s))\qquad\text{for }0<s<t\text{ in }G,
\end{equation}
for $\gamma=0$ also for $s=0$. In particular the entropies are bounded for $t\ge s$, and so $\mu(t)$ has a density $f(t)$ for all $t>0$. Lemma~\ref{lem:deriv} and \eqref{eq:ncG} hold for all $0<s<t$.

\emph{The time $0$.} We do not know yet if \eqref{eq:ncG} holds for $s=0$, if $\gamma>0$. But $f(s)\dd v\to f_0\dd v$ weakly for $s\to0$, and the entropy is lower semicontinuous. So
\begin{equation}\label{eq:right}
H(f_0)\le H(f(t))+\int_0^tD(f)\dd\tau\qquad\text{for all }t>0\text{ and $\Theta$-almost every }f .
\end{equation}
\emph{This is exactly the direction that we need in \eqref{eq:end}.}

\subsection{Proof of Theorem~\ref{thm:nocut}}
\emph{(a)} We use \eqref{eq:right} in the first line of \eqref{eq:end}, with $\le$ in place of the equality sign. Then the whole chain begins and ends with $H(f_0)$, and so everywhere there is equality. In particular there is equality in \eqref{eq:right} for almost every $f$, and with \eqref{eq:ncG} this is \eqref{eq:nceq}. So $f\in\mathcal S(f_0)$ almost surely, and as in Section~\ref{sec:proofs} $H_N(t)\to\E\,H(f(t))$ for each $t$ and $D_N\to\E\,D(f)$ in $L^1(0,t)$. For the uniform convergence for all $t\ge0$ we need only $\E\,H(f(t))\to H(M)$ for $t\to\infty$, and this follows from the proof of (b).

\emph{(b) for $\gamma>0$.} The constants $C$ depend only on $B$ and on bounds for the energy and the entropy of $f_0$. For almost every $f$ and all $t$ we have $H(f(t))\le H(f_0)$ by \eqref{eq:nceq}. So $\int f(t)|\log f(t)|\dd v\le C$ and $H(f(t)|M)\le C$. By \eqref{eq:ncmom} $\E\int|v|^3f(t)\dd v\le C$ for $t\ge1$, and by \eqref{eq:nceq} $\E\int_1^\infty D(f)\dd t\le C$. Let $\varepsilon>0$ and $A<\infty$. The proof of Proposition~\ref{prop:uniformT} gives a $\delta>0$ that depends only on $\varepsilon$, $A$, $B$ and the bounds, such that $H(f(t)|M)\le\varepsilon$ if $\int|v|^3f(t)\dd v\le A$ and $D(f(t))\le\delta$. For each $T>1$ there is a $\tau\in[1,T]$ with $\E\,D(f(\tau))\le\frac C{T-1}$. So
\[
\E\,H(f(\tau)\,|\,M)\le\varepsilon+C\,\Bigl(\frac CA+\frac C{\delta\,(T-1)}\Bigr).
\]
We choose first $A$ and then $T$ large, and get at most $2\varepsilon$. Since $H(f(t)|M)$ does not increase, $\E\,H(f(t)|M)\le2\varepsilon$ for all $t\ge T$. \emph{This $T$ does not depend on the subsequence and on the law of the random function $f$.} Now the argument by contradiction in the proof of Theorem~\ref{thm:relax} gives (b).

\emph{(c), and (b) for $\gamma=0$.} The proof of Theorem~\ref{thm:chaos} does not change. \emph{For $\gamma>0$} Heydecker \cite[Theorem~2]{HeA} proved under the hypotheses on $b$ in Theorem~\ref{thm:nocut}(c) (the kernel there is $|k|^\gamma\beta(\theta)/\sin\theta$, where $\beta$ is a convex function of $\cos\theta$) that there is only one weak solution with a constant energy, if $f_0$ has a finite moment of a sufficiently high order. (There the momentum is $0$ and the energy is $1$. By a translation and a scaling of the velocities, and with another unit of time, this is no restriction.) The functions in $\mathcal S(f_0)$ are such solutions: since $\int b\,\theta\dd\sigma<\infty$ and $1+\gamma\le2$, the integral of $B\,\theta\,|k|\,F$ is finite, and so we can undo the exchange in \eqref{eq:curve}, also for Lipschitz continuous test functions. \emph{For $\gamma=0$ there is only one solution} with the initial state $f_0$. This is due to Toscani and Villani \cite{ToV}, and here is their argument. Let $f$ and $g$ be two solutions, with the Fourier transforms $\hat f$ and $\hat g$. With the test function $\mathrm e^{-\mathrm iv\cdot\xi}$ we get Bobylev's equation
\[
\partial_t\hat f(\xi)=\int_{\Sph}b\,\bigl(\hat f(\xi^+)\hat f(\xi^-)-\hat f(\xi)\bigr)\dd\sigma,\qquad\xi^\pm=\tfrac12(\xi\pm|\xi|\sigma),
\]
where the angle $\theta$ is the one between $\xi$ and $\sigma$, and first we take the mean over the $\sigma$ with the same angle. Then the integrand is at most $C\,b\,\theta^2|\xi|^2$. Let $h=|\xi|^{-2}(\hat f-\hat g)$. This function is bounded, because $f$ and $g$ have the same mass and momentum and a finite energy. We have $|\xi^+|^2+|\xi^-|^2=|\xi|^2$, and so $|\hat f(\xi^+)\hat f(\xi^-)-\hat g(\xi^+)\hat g(\xi^-)|\le|\xi|^2\sup|h|$. For $b_n=\min\{b,n\}$ it follows that
\[
\partial_th+h\int b_n\dd\sigma=J_n,\qquad|J_n|\le\sup_\xi|h|\int b_n\dd\sigma+C\int(b-b_n)\,\theta^2\dd\sigma .
\]
So $\sup_\xi|h(t)|\le\sup_\xi|h(0)|+C\,t\int(b-b_n)\,\theta^2\dd\sigma$, and for $n\to\infty$ we get $h=0$.

So for $\gamma=0$ the limit is not random. By Proposition~\ref{prop:tight}, whose proof holds for $\gamma=0$, no energy escapes to infinity for $t\to\infty$, and with \eqref{eq:ncscale} the proof of Proposition~\ref{prop:hardequi} gives $H(f(t))\to H(M)$. (There we have used that $Q(f)$ is bounded in $L^1$ to compare $f(t_n)$ and $f(s_n)$. Here we use \eqref{eq:curve} with a fixed test function.) Let $T$ be a time with $H(f(T))\le H(M)+\frac\varepsilon2$. As in Section~\ref{sec:hard} this gives (b).\qed

\emph{No cut-off for the particles.} As at the end of Section~\ref{sec:proofs} we can also take $n_N=\infty$. Lemma~\ref{lem:fixedN} and its proof hold here too, first on the sets $\{|V|\le R\}$, which the collisions do not leave and on which the operators $A_n$ are bounded, and then for $R\to\infty$. The rest of the argument there does not change, with \eqref{eq:ncder} in place of \eqref{eq:CS}. The functions $F_N$ solve \eqref{eq:weakmaster}. For the kernels in Theorem~\ref{thm:nocut}(c) with $\gamma>0$ Heydecker \cite[Propositions~3.2 and~3.3]{HeA} constructed the process itself, and showed that its law is unique.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}